\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,longtable,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={An effective form of the Chudnovsky–Fischler–Rivoal theorem on values of E-functions},
  pdfauthor={Christopher D. Long},
  pdfsubject={Effective linear independence and irrationality measures for E-function values},
  pdfkeywords={E-functions, linear independence measures, effectivity, differential modules}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\W}{\mathcal W}
\newcommand{\deltaop}{\mathscr D}
\newcommand{\euler}{\mathrm e}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{Span}}
\newcommand{\ord}{\operatorname{ord}}

\title{An effective form of the Chudnovsky--Fischler--Rivoal theorem on values of $E$-functions}
\author{Christopher D. Long}
\date{December 2, 2026}
\begin{document}
\maketitle
\begin{abstract}
We make the constant in the sharp selected-value linear independence
measure of Chudnovsky--Fischler--Rivoal effective for certified strict
rational $E$-data. Given differential equations, sufficient initial
coefficients, geometric coefficient and common-denominator bounds, and
rational $\varepsilon>0$, we compute a rational $c>0$ such that
$|h_0+\sum_{i=1}^n h_i g_i(1)|\geq cH^{-n-\varepsilon}$, where
$H=\max_i|h_i|$, whenever the selected values together with $1$ are
rationally independent and $h\ne0$ is integral.
The selected functions need not form a differential system.
For a monic polynomial of degree $d$ with certified rational $E$-values
as coefficients, we compute a constant for rational approximation to
every real irrational root with exponent $dt+\varepsilon$, where $t$
is the rational rank of the coefficients including the leading $1$.
For a strict $E$-function $F$ over a number field $K$ and a nonzero
algebraic $\alpha$, certified bounds on conjugates and denominators give a
computable constant with exponent $\delta(\delta+1)+\varepsilon$ for a real
irrational $F(\alpha)$, where $\delta=[K(\alpha):\Q]$.
The proof computes the unique largest maximal-slope differential module
using bounded algebraic charts, value-relation algorithms, and Galois
descent. A slope--fibre inequality supplies the required target rank
while allowing nonzero obstruction rank. We specify a one-point
multiplicity constant, sharpen it using denominator orders and local
spectra, and give exact numerical thresholds covering every height.
The multiplicity and numerical endgame routines are implemented with
checkable certificates; the full module-selection algorithm is not.
Worked exponential examples include an explicit all-height bound for
$(1,e+e^2,e^3)$. An appendix tracks parameter dependence and distinguishes
pointwise effectivity from the additional uniform estimate needed for
gamma--zeta limits. No complexity bound is asserted.
\end{abstract}

\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 11J82; Secondary 11J91, 34M15.

\smallskip
\noindent\textbf{Keywords.}
$E$-functions, effective linear independence measures, differential
modules, multiplicity estimates, exact certificates.

\tableofcontents

\section{Statement, input model, and proof organization}
\label{sec:statement}

Chudnovsky, Fischler, and Rivoal \cite{CFR} establish the sharp
linear independence exponent for an arbitrary selected tuple of rational
$E$-values. Their result allows the selected functions to occupy a small
part of a differential system of much larger rank and permits algebraic
relations among the ambient functions. Chudnovsky announced the
selected-value bound in 1984 \cite{Chudnovsky1984}. For one selected
value, Fischler and Rivoal prove the sharp exponent and explicitly state
that their constant is effective \cite[Theorem~1 and p.~5]{FRapprox}.
Brownawell obtained effective algebraic independence measures for
systems satisfying additional hypotheses \cite[p.~232]{Brownawell}.
Here we compute the constant for an arbitrary selected tuple from
certified arithmetic bounds and differential equations. We also compute
the constants in the irrationality measures of \cite[Proposition~3 and
Corollaries~4--5]{CFR}, including at algebraic arguments and for
coefficients in a number field.

The new step is to make the differential-module selection compatible
with both exact computation and the rank argument. The smallest-rank
maximal-slope module in \cite{CFR} is replaced by the unique largest
maximal-slope module. Uniqueness permits descent to $\Q$, while a
slope--fibre inequality removes the need to force the obstruction rank
of each auxiliary polynomial to vanish. The final constant therefore
depends on finitely computed data from one fixed rational module.

\begin{definition}[Certified strict rational $E$-data]
\label{def:certified-input}
An input consists of a rational differential equation and enough rational
Taylor coefficients to determine an entire function
$g(z)=\sum_{m\ge0}a_mz^m/m!$, together with positive integers $C,D$ and
a certificate or a mathematical guarantee that, for every $m\ge0$,
\[
 |a_m|\le C^{m+1},\qquad
 \operatorname{den}(a_0,\ldots,a_m)\le D^{m+1}.
\]
Here $\operatorname{den}$ is the least positive common denominator.
The procedure is an algorithm on valid inputs; it does not purport to
decide whether an arbitrary differential equation defines an $E$-function
or whether proposed arithmetic certificates are valid.
\end{definition}

\begin{theorem}[Effective selected-value measure]
\label{thm:main}
Let $g_1,\ldots,g_n$ be given by certified strict rational $E$-data, and
let $\varepsilon>0$ be rational. Suppose
$\theta=(1,g_1(1),\ldots,g_n(1))$ is linearly independent over $\Q$.
There is an algorithm returning a positive rational number $c$ such that
\[
 \left|\sum_{i=0}^n h_i\theta_i\right|
 \ge c H^{-n-\varepsilon},\qquad
 H=\max_i|h_i|,\quad h\in\Z^{n+1}\setminus\{0\}.
\]
The output can instead be a dyadic rational $2^{-B}$ with a computed
integer $B\ge0$. No hypothesis of algebraic independence, or of closure
of the selected functions under differentiation, is imposed.
\end{theorem}

The rational independence hypothesis is itself decidable by the value
relation algorithm in \cite[Theorem 4]{FRalg}. A valid quantitative
input requires the additional arithmetic bounds in
Definition~\ref{def:certified-input}; the existence of a qualitative
relation algorithm does not supply these bounds automatically.
The same result holds at a nonzero rational argument by replacing
$g_i(z)$ with $g_i(\alpha z)$, transforming the differential system,
and updating $C,D$ as detailed in Appendix~\ref{sec:parameters}.

\paragraph{Source inputs.}
The proof uses (i) effective desingularization of rational $E$-systems;
(ii) local formal solution theory and an explicit lower-order bound
for rational systems;
(iii) an effective degree bound for all monic right factors of a fixed
rational differential operator; (iv) algorithms for algebraic relations
of $E$-values; and (v) linear disjointness of the algebra of rational
$E$-values from $\Qbar$. The exact sources are
\cite[Proposition 2]{FRapprox},
\cite[\S3.1]{Fischler2018}, \cite[\S3]{BCY},
\cite[Theorem 1]{BRS}, \cite[Theorem 4 and Proposition 1]{FRalg}, and
\cite[Theorem 2]{FRvalues}. The graded auxiliary-polynomial construction
and its height estimates are the ones in \cite[Sections 3--7]{CFR}.
We prove the selection and rank arguments, and give an explicit
one-point replacement for the multiplicity input
\cite[Theorem A and Remark 1]{FRapprox} in
Subsection~\ref{subsec:explicit-multiplicity}.

\paragraph{Contributions and organization.}
Section~\ref{sec:structural} proves ordinary-point fibre exactness,
the canonical slope selection, the slope--fibre inequality, and the
rank transfer with nonzero obstruction. Section~\ref{sec:algorithm}
computes the required orbit modules and canonical submodule using
bounded charts and rational constructible rank strata.
Section~\ref{sec:effectivity} propagates the arithmetic input, specifies
the multiplicity routine, and proves the numerical endgame.
Section~\ref{sec:completion} assembles the terminating algorithm and
deduces polynomial measures. Section~\ref{sec:root-measures} treats
irrational roots, algebraic arguments and number-field coefficients.
Section~\ref{sec:examples} gives worked
examples, including the explicit bound
\[
 |h_0+h_1(e+e^2)+h_2e^3|
 \geq 2^{-(2+177492\cdot2^{86686})}H^{-5/2}
 >2^{-2^{86704}}H^{-5/2}
\]
for every nonzero integer triple.
Subsection~\ref{sec:bessel-example} gives a rank-five Bessel input and
a separate finite-height certificate for three selected values.
Appendix~\ref{sec:parameters} records parameter dependence,
a polyexponential test family, and the precise additional estimate
needed to transfer these measures to limiting gamma--zeta quantities.
The implemented routines and the unimplemented upstream stages are
distinguished in the reproducibility statement at the end of the paper.

\paragraph{Notation.}
The following symbols distinguish the main roles throughout the proof.
\begin{center}
\begin{tabular}{ll}
\toprule
Symbols & Roles\\
\midrule
$\deltaop$, $\delta$ & Module derivation; positive exponent tolerance\\
$\mathsf h(j)$, $H$ & Hilbert function; coefficient height\\
$\mathcal C_i$, $C_0,C_1$ & Polynomial basis elements; numerical constants\\
$B$, $B_{\mathrm{fac}}$, $B_*$ & Connection matrix; factor and chart degree bounds\\
$N_{\min}$ & Qualitative minimal-rank slope maximizer\\
$\mathscr L_i$, $\ell$, $\ell_0$ & Linear forms; target dimension; nonzero-minor bound\\
$e=e(N)$, $\euler=\exp(1)$ & Remainder rank; base of natural logarithms\\
\bottomrule
\end{tabular}
\end{center}

\section{The finite graded datum}
\label{sec:datum}

Effective desingularization, treated in detail in
Section~\ref{sec:effectivity}, supplies rational $E$-functions
$f=(f_0,\ldots,f_m)^{\mathsf t}$, an integer $i_0\ge0$, a polynomial
matrix $S_0$, and rational rows $c_i$, such that
\[
 z^{i_0}f'=S_0f,\qquad \theta_i=c_if(1),\qquad f_0=1.
\]
The connection has only a possible finite singularity at $0$, which is
regular singular. Put $\xi=f(1)$ and let $\phi$ be the adjoint
fundamental matrix normalized by
\[
 \phi'=-\phi z^{-i_0}S_0,\qquad \phi(1)=I.
\]
Its Taylor coefficients at $1$ are rational. All its entries have
Nilsson expansions at $0$ on the disc $\mathbb D=\{z:|z-1|<1\}$.

Let $t$ comprise $n$ rows of $m+1$ indeterminates and let
$\mathcal P_j=\Q[z][t]_j$ denote the homogeneous degree-$j$ part.
The derivation along the adjoint flow, multiplied by $z^{i_0}$, is
\[
 \deltaop=z^{i_0}\partial_z-
 \sum_{i=1}^{n}\sum_{\ell,j=0}^{m}(S_0)_{\ell j}
 t^{(i)}_\ell\partial_{t^{(i)}_j}.
\]
Define the saturated invariant modules
\[
 \mathcal O_j=\{G\in\mathcal P_j:G(z;c\phi(z))=0\},\qquad
 \mathsf h(j)=\rank_{\Q[z]}(\mathcal P_j/\mathcal O_j).
\]
Their direct sum is a homogeneous ideal, so its generic graded quotient
has a Hilbert function. Since $c\ne0$, every $\mathsf h(j)$ is positive and
\begin{equation}\label{eq:hilbert-ratio}
 \frac{\mathsf h(D-1)}{\mathsf h(D)}\longrightarrow1.
\end{equation}
This follows from the eventual Hilbert polynomial, including the
constant-polynomial case. Only individual graded pieces will be computed.

For a fixed $D\ge2$, put
\[
 \W=\mathcal P_D\oplus\mathcal P_{D-1}^{\,n},\qquad
 \T=\mathcal O_D\oplus\mathcal O_{D-1}^{\,n},\qquad
 M_D=\W/\T.
\]
The target pairings are
$\beta_\kappa(P)(z)=P_\kappa(z;c\phi(z))$ for $0\le\kappa\le n$.
For arbitrary complex rows $\rho$ let
\[
 Y_\rho(P)=P_0(z;\rho\phi(z))+
 \sum_{i=1}^n(\rho_i\xi)P_i(z;\rho\phi(z)).
\]
Let $\F$ be the intersection of $\Span_\C\{Y_\rho\}$ with the
annihilator of $\T$. In particular
\[
 Y_c=\sum_{\kappa=0}^n\theta_\kappa\beta_\kappa\in\F.
\]

We use the preimage convention for modules: $N$ is saturated and
invariant with $\T\subseteq N\subseteq\W$, and its zero object is
$N=\T$. Put $r(N)=\rank(N/\T)$, and let $e(N)$ be the dimension of
the restriction of $\F$ to $N$. The algorithm also uses the quotient
subspace $U=N/\T\subseteq M_D$, with the same rank and remainder rank.
When $N$ is rational, define its target fiber
\[
 V(N)=\Span_\Q\{(\beta_0(P)(1),\ldots,\beta_n(P)(1)):P\in N\}
 \subset\Q^{n+1}.
\]
The pairings vanish on $\T$, so these values depend only on the
quotient classes. Ordinary-point fibers are used throughout at $z=1$.
Section~\ref{sec:structural} proves their exactness for invariant
submodules and identifies these modules with the admissible annihilator
modules of the graded construction.

At the fiber $z=1$, the map
\begin{equation}\label{eq:psi-main}
 \Psi_\xi(P)=
 \left[P_0+\sum_i P_i(t^{(i)}\cdot\xi)\right]
 \in (\mathcal P_D/\mathcal O_D)_1\otimes_\Q\C
\end{equation}
is well defined. Its entries are rational-linear combinations of the
$E$-values $\xi_j$, its rank on $N_1$ is $e(N)$, and it is surjective
on $M_{D,1}$ because of the first component. These facts are proved
algorithmically below. Thus
\begin{equation}\label{eq:ambient-slope}
 \frac{r(\W)}{e(\W)}
 =1+n\frac{\mathsf h(D-1)}{\mathsf h(D)}.
\end{equation}

\section{A canonical module and the target fibre}
\label{sec:structural}

This section proves the structural replacement for the maximal-slope,
minimal-rank choice in \cite[\S3]{CFR}.  The replacement is the \emph{largest}
module of maximal slope.  Its existence alone does not assert that it can be
computed; the bounded parameterization and the algorithm are separate
questions.  The purpose of the arguments below is to show that this canonical
choice supports the same quantitative construction, even when an auxiliary
vector has a nontrivial space of zero remainders.  The largest-rank
tie-break is used for uniqueness, descent, and computation; the rank
argument itself requires only maximal slope among a module's own
nonzero submodules.

Fix $n\geq1$ and the concrete datum of degree $D$ of \cite[\S4]{CFR}.  Thus
$\mathcal W$ is a finite free $\mathbb Q[z]$-module, $\mathcal T$ is its
saturated orbit-annihilator submodule, and $\deltaop$ satisfies
\[
 \deltaop(pa)=z^{i_0}p'a+p\deltaop(a),\qquad i_0\in\mathbb Z_{\geq0}.
\]
Both $\mathcal W$ and $\mathcal T$ are $\deltaop$-stable.  Put
$\mathcal M=\mathcal W/\mathcal T$.  The induced connection is ordinary at
$z=1$.  A module $N$ in this section is a saturated $\deltaop$-stable
$\mathbb Q[z]$-submodule with
$\mathcal T\subseteq N\subseteq\mathcal W$; the zero object is
$N=\mathcal T$.  When a field extension is specified, the same convention is
used after extension of scalars.

Write $N_1$ for the fibre at $1$ of $N/\mathcal T$, considered as a subspace
of $\mathcal M_1$.  Let $\mathcal F$ be the space of pairings in the CFR
datum, restricted to $\mathcal W$, and let $\mathcal F_1$ be their space of
initial functionals on $\mathcal M_1\otimes\mathbb C$.  We use
\[
 r(N)=\operatorname{rank}_{\mathbb Q[z]}(N/\mathcal T),\qquad
 e(N)=\dim_{\mathbb C}\mathcal F_1-
       \dim_{\mathbb C}(\mathcal F_1\cap N_1^{\perp}).
\]
These are the numbers in \cite[Definition 3.5 and Lemma 3.7]{CFR}.
In particular, $e(N)$ is the rank of the fixed linear map
$\mathcal M_1\otimes\mathbb C\longrightarrow\mathcal F_1^*$ on $N_1$.
The good-datum hypothesis says that $e(N)>0$ for $N\ne\mathcal T$.
We set $r(\mathcal T)=e(\mathcal T)=0$.

Let $\beta_0,\ldots,\beta_n$ be the distinguished pairings, and put
\[
 \theta=(\theta_0,\ldots,\theta_n)=(1,g_1(1),\ldots,g_n(1)),
 \qquad Y_c=\sum_{\kappa=0}^n\theta_\kappa\beta_\kappa.
\]
The entries of $\theta$ are assumed linearly independent over $\mathbb Q$.
Since the orbit starts at the rational point $c$ and $\phi(1)=I$, the map
\[
 b\colon\mathcal M_1\longrightarrow\mathbb Q^{n+1},\qquad
 [a]\longmapsto(\beta_0(a)(1),\ldots,\beta_n(a)(1))
\]
is rational.  Our target-fibre space is
\begin{equation}
 V(N)=b(N_1)\subseteq\mathbb Q^{n+1}.
 \label{eq:target-fibre-definition}
\end{equation}

\subsection{Saturation and the ordinary fibre}

\begin{lemma}[Exactness at the ordinary point]
\label{lem:ordinary-fibre}
Let $K$ be a field of characteristic zero, let
$R=K[z]_{(z-1)}$, and let $E$ be a finite free $R$-module with a connection
$\nabla$ satisfying
$\nabla(fv)=f'v+f\nabla(v)$.  If $L_1,L_2\subseteq E$ are saturated
$\nabla$-stable submodules, then $L_1+L_2$ is saturated.  Taking the fibre
at $1$ preserves their sum and intersection.

Consequently, for saturated differential submodules of $\mathcal M$, let
$N\vee N'$ denote the saturation of their sum, with the notation lifted
back to $\mathcal W$.  Then
\begin{align}
 r(N)+r(N')&=r(N\vee N')+r(N\cap N'),
 \label{eq:rank-modular}\\
 e(N)+e(N')&\geq e(N\vee N')+e(N\cap N').
 \label{eq:remainder-rank-submodular}
\end{align}
These assertions hold over both $\mathbb Q$ and $\overline{\mathbb Q}$.
\end{lemma}

\begin{proof}
Put $S=L_1+L_2$ and
$S^{\mathrm{sat}}=(K(z)S)\cap E$.  The saturation is stable under
$\nabla$, since both $K(z)S$ and $E$ are stable.  The quotient
$U=S^{\mathrm{sat}}/S$ is a finite torsion $R$-module with an induced
connection.  Its annihilator ideal $I$ is nonzero.  If $f\in I$, then
for every $u\in U$ the Leibniz rule gives
\[
 0=\nabla(fu)=f'u+f\nabla(u)=f'u;
\]
thus $f'\in I$.  Every nonzero ideal of the discrete valuation ring $R$
has the form $((z-1)^m)$.  In characteristic zero such an ideal is stable
under differentiation only when $m=0$.  Hence $I=R$ and $U=0$.

The intersection $L_1\cap L_2$ is saturated as well: if
$fv\in L_1\cap L_2$ for $f\ne0$ and $v\in E$, saturation in each
$L_i$ gives $v\in L_1\cap L_2$. The modules in
\[
 0\longrightarrow L_1\cap L_2\longrightarrow L_1\oplus L_2
 \longrightarrow L_1+L_2\longrightarrow0
\]
are free over $R$, and the last one is saturated in $E$.  Tensoring this
sequence with $R/(z-1)$ is therefore exact, and all its fibres inject in
the appropriate ambient fibres.  This proves the assertions about sums
and intersections.

Apply this to the localization of $\mathcal M$ at $1$, with
$\nabla=z^{-i_0}\deltaop$.  Global saturation can change a polynomial sum,
but the preceding argument shows that it does not change its localization
at $1$.  Formula \eqref{eq:rank-modular} is the dimension formula over
$K(z)$.  If $L$ denotes the fixed map to $\mathcal F_1^*$, then
\[
 L(N_1+N'_1)=L(N_1)+L(N'_1),\qquad
 L(N_1\cap N'_1)\subseteq L(N_1)\cap L(N'_1).
\]
The ordinary dimension formula for the two image spaces proves
\eqref{eq:remainder-rank-submodular}.
\end{proof}

\begin{lemma}[Pairings and the ordinary fibre]
\label{lem:fibre-pairings}
Let $K=\mathbb Q$ or $\overline{\mathbb Q}$, and put
$\mathcal W_K=\mathcal W\otimes_{\mathbb Q}K$,
$\mathcal T_K=\mathcal T\otimes_{\mathbb Q}K$, and
$\mathcal M_K=\mathcal W_K/\mathcal T_K$.  Let $\mathcal R$ be
the complex span, restricted to $\mathcal W_K$, of the basic pairings
\[
 R_{\kappa,\rho}(a)(z)=a_\kappa(z;\rho\phi(z)).
\]
Here $0\leq\kappa\leq n$ and $\rho$ ranges over all complex initial
rows in the graded construction.  They take values in the holomorphic functions on
$\mathbb D=\{z:|z-1|<1\}$ and satisfy
\begin{equation}
 Y(pa)=pY(a),\qquad
 Y(\deltaop a)=z^{i_0}\bigl(Y(a)\bigr)'
 \quad(p\in K[z],\ a\in\mathcal W_K).
 \label{eq:pairing-differential-compatibility}
\end{equation}
Their initial-value map is an isomorphism
\[
 \operatorname{ev}_1:\mathcal R
 \xrightarrow{\ \sim\ }
       (\mathcal W_{K,1}\otimes_K\mathbb C)^*.
\]
For a $\deltaop$-stable submodule $L\subseteq\mathcal W_K$, let
$\operatorname{fib}_1(L)$ be its image in $\mathcal W_{K,1}$, and set
\[
 \mathcal R(L)=\{Y\in\mathcal R:Y(a)\equiv0\text{ for every }a\in L\}.
\]
Then a pairing vanishes identically on $L$ if and only if its initial
functional vanishes on $\operatorname{fib}_1(L)$, and
\begin{equation}
 \operatorname{ev}_1\mathcal R(L)
       =\bigl(\operatorname{fib}_1(L)\otimes_K\mathbb C\bigr)^\perp.
 \label{eq:pairing-annihilator-fibre}
\end{equation}
In particular, initial values identify $\mathcal R(\mathcal T_K)$ with
$(\mathcal M_{K,1}\otimes_K\mathbb C)^*$.  Under this identification,
for $\mathcal T_K\subseteq N\subseteq\mathcal W_K$ stable and saturated,
the subspace $\mathcal R(N)$ is exactly $N_1^\perp$.
\end{lemma}

\begin{proof}
The chain rule and $\phi'=-\phi z^{-i_0}S_0$ give
\eqref{eq:pairing-differential-compatibility} for each basic pairing,
and hence for its complex linear span.  At $1$, these pairings are
ordinary polynomial evaluations, since $\phi(1)=I$.  Such evaluations
separate every homogeneous polynomial in every component: a polynomial
vanishing at all complex points is zero.  Their initial functionals
therefore span the full finite-dimensional fibre dual.

Every submodule $L$ is finite free over $K[z]$.  Choose a basis
$a_1,\ldots,a_q$ and write
$\deltaop a_i=\sum_j D_{ij}(z)a_j$ with $D_{ij}\in K[z]$.
For $Y\in\mathcal R$, the column $y=(Y(a_i))_i$ satisfies
\[
 y'=z^{-i_0}D(z)y.
\]
This system is ordinary at $1$ and holomorphic on $\mathbb D$.
If the initial functional of $Y$ vanishes on
$\operatorname{fib}_1(L)$, then $y(1)=0$, so uniqueness gives
$y\equiv0$ on $\mathbb D$.  The converse is immediate.
Applying this also with $L=\mathcal W_K$ proves injectivity of the
initial-value map, whose surjectivity was just established.  For any
functional annihilating $\operatorname{fib}_1(L)$, its unique pairing
thus lies in $\mathcal R(L)$, proving
\eqref{eq:pairing-annihilator-fibre}.  The quotient assertions follow
by taking $L=\mathcal T_K$ and then restricting the full quotient dual
to $N_1$.  Saturation ensures the indicated fibres embed in their
ambient fibres.
\end{proof}

\begin{lemma}[The admissible class]
\label{lem:admissible-stable}
In the concrete CFR datum, the nonzero saturated differential submodules
used above are exactly the admissible annihilator modules of
\cite[Definition 3.5]{CFR}.  The same assertion holds after extending
the coefficient field to $\overline{\mathbb Q}$.
\end{lemma}

\begin{proof}
Let $N$ be saturated and differential.
By Lemma~\ref{lem:fibre-pairings}, every functional on
$\mathcal M_1\otimes\mathbb C$ is represented by a pairing in
$\mathcal R(\mathcal T)$, and the pairings in $\mathcal R(N)$ have
initial functionals exactly $N_1^\perp$.  Their common annihilator $N'$ in
$\mathcal W$ is saturated and differential, contains $N$, and has fibre
contained in $N_1$, because all functionals in the annihilator of $N_1$
have been used.  Saturation makes the fibres of $N/\mathcal T$ and
$N'/\mathcal T$ inject in $\mathcal M_1$, with dimensions their ranks.
Thus $N'$ and $N$ have the same rank.  Their rational-function spans are
equal, and saturation gives $N'=N$.

Conversely, a common annihilator of pairings is stable by differentiation
and saturated: a nonzero polynomial cannot annihilate a nonzero analytic
remainder.  Stability uses
\eqref{eq:pairing-differential-compatibility}.  This is the argument of
\cite[Lemma 3.3]{CFR}, with the complete-fibre property of
\cite[Lemma 4.2(a)]{CFR}.  The proof uses
only characteristic zero and the complete complex fibre dual, so it also
works over $\overline{\mathbb Q}$.
\end{proof}

\subsection{The largest module of maximal slope}

\begin{proposition}[Canonical maximal-slope module]
\label{prop:canonical-maximal-slope}
Suppose that $e(N)>0$ for every nonzero saturated differential submodule.
There is a unique largest module $N_+$ among the modules of maximal slope
$r(N)/e(N)$.  Equivalently, it is the unique module obtained by first
maximizing the slope and then maximizing the rank.  No minimal-rank
choice is involved.
\end{proposition}

\begin{proof}
The possible pairs $(r,e)$ form a finite set of integer pairs with
$1\leq e\leq r\leq\operatorname{rank}\mathcal M$, so the maximal slope
$\lambda$ is attained.  Define $f(N)=r(N)-\lambda e(N)$, including
$f(\mathcal T)=0$.  We have $f(N)\leq0$ for every $N$.  By
\eqref{eq:rank-modular} and \eqref{eq:remainder-rank-submodular},
\[
 f(N\vee N')+f(N\cap N')\geq f(N)+f(N').
\]
If both $N$ and $N'$ have slope $\lambda$, the right side is zero and
both terms on the left are nonpositive.  Both terms are therefore zero.
In particular their saturated sum also has maximal slope.

Choose a maximal-slope module $N_+$ of largest rank.  Its saturated sum
with any other maximal-slope module has the same slope and cannot have
larger rank.  Saturation then makes that sum equal to $N_+$.  Thus $N_+$
contains every maximal-slope module, proving both assertions.
\end{proof}

\begin{remark}[The role of the canonical choice]
\label{rem:canonical-choice-role}
The largest-rank tie-break supplies a unique module, which is what the
descent proof and bounded-chart computation use.  Propositions
\ref{prop:maximal-slope-rank} and \ref{prop:effective-forms-interface}
need only a rational module $N$ satisfying
$r(A)/e(A)\leq r(N)/e(N)$ for its own nonzero admissible submodules
$A\subseteq N$.  They do not require that $N$ have largest rank, or
even that it maximize slope among modules not contained in $N$.
The sum argument resembles the maximal-slope step in a
Harder--Narasimhan construction; no full filtration or corresponding
filtration theorem is asserted here.
\end{remark}

\begin{corollary}[Descent of the canonical module]
\label{cor:canonical-descent}
For the rational CFR datum, maximal slope may first be optimized over
$\overline{\mathbb Q}(z)$.  The resulting largest maximal-slope module is
defined over $\mathbb Q(z)$, and its saturated polynomial lattice is
defined over $\mathbb Q[z]$.  In particular the maximal slopes over
$\mathbb Q(z)$ and $\overline{\mathbb Q}(z)$ agree.
\end{corollary}

\begin{proof}
We record both positivity and invariance, since uniqueness alone would
not prove descent.  Let $\mathcal E_{\mathbb Q}$ be the ring of values at
$1$ of rational E-functions.  By \cite[Theorem 2]{FRvalues}, a finite
family in this ring is linearly independent over $\mathbb Q$ if and only
if it is linearly independent over $\overline{\mathbb Q}$.  Equivalently,
$\mathcal E_{\mathbb Q}$, and hence its fraction field, is linearly
disjoint from $\overline{\mathbb Q}$ over $\mathbb Q$.

First the good-datum condition persists after this extension of scalars.
Indeed, suppose $Y_c(a)\equiv0$ for an algebraic-coefficient polynomial
vector $a$.  By \eqref{eq:pairing-differential-compatibility},
$Y_c(\deltaop^j a)\equiv0$ for all $j\geq0$.  At $1$,
the numbers $\beta_\kappa(\deltaop^j a)(1)$ are algebraic, so the
$\overline{\mathbb Q}$-linear independence of $\theta$ gives
\[
 \beta_\kappa(\deltaop^j a)(1)=0
 \quad(0\leq\kappa\leq n,\ j\geq0).
\]
Their $\overline{\mathbb Q}[z]$-span is finitely generated because
$\mathcal W_{\overline{\mathbb Q}}$ is Noetherian, and it is
$\deltaop$-stable by the Leibniz rule.  Each $\beta_\kappa$ has zero
initial functional on this module.  Lemma~\ref{lem:fibre-pairings}
therefore gives $\beta_\kappa(a)\equiv0$ for every $\kappa$.
The Taylor coefficients at $1$ of the normalized orbit pairings are
rational.  Expanding the finitely many coefficients of $a$ in a
$\mathbb Q$-basis of a number field consequently shows that their common
kernel over $\overline{\mathbb Q}[z]$ is precisely
$\mathcal T\otimes\overline{\mathbb Q}$.  Thus $e(N)>0$ for every
nonzero algebraic-coefficient differential submodule.

For invariance, put
$N_0=\operatorname{Ann}_{\mathcal W}(\beta_1,\ldots,\beta_n)$ and choose
a rational polynomial basis of $N_0/\mathcal T$.  The coordinate formula
of \cite[Lemma 5.1]{CFR}, evaluated at $1$, gives a matrix for the fixed
map to $\mathcal F_1^*$ whose entries are rational linear combinations
of the numbers $f_\ell(1)$ in the system input.  For every $N$, its rank
on $N_1$ is $e(N)$.  Thus this matrix has coefficients in
$\mathcal E_{\mathbb Q}$.

Each automorphism of $\overline{\mathbb Q}/\mathbb Q$ extends to its
compositum with the fraction field of $\mathcal E_{\mathbb Q}$ while
fixing that fraction field.  It preserves the ranks of the preceding
matrices.  It also preserves differential stability and $r(N)$, because
the ambient connection is rational.  Proposition
\ref{prop:canonical-maximal-slope} therefore implies that it fixes the
unique largest maximal-slope module over $\overline{\mathbb Q}(z)$.
The reduced row-echelon matrix of that rational-function subspace is
unique; its entries are fixed by all these automorphisms and hence lie
in $\mathbb Q(z)$.  Intersecting with the rational polynomial module
gives the asserted saturated lattice.  This rational module attains the
algebraic-coefficient maximum, proving the last assertion.
\end{proof}

\subsection{A quantitative input valid for every admissible module}

We isolate exactly which part of the CFR construction does not require
any slope hypothesis.  All constants in the next lemma are attached to
one fixed rational module $N$ and one fixed polynomial basis of
$N/\mathcal T$.

\begin{lemma}[Auxiliary polynomials before the rank argument]
\label{lem:module-pade-package}
Let $N\ne\mathcal T$ be rational and admissible, let
$\mathcal C_1,\ldots,\mathcal C_r$ be a polynomial basis modulo $\mathcal T$, and write
\[
 \deltaop \mathcal C_i\equiv\sum_j B_{ij}\mathcal C_j\pmod{\mathcal T},
 \qquad B\in M_r(\mathbb Q[z]),\qquad e=e(N).
\]
There are fixed constants
\[
 c_2\in\mathbb Z_{\geq0},\quad
 d_B,d_\beta,C_0,C_1\in\mathbb Z_{\geq1},\quad
 0<r_0<1,\quad A_1,A_2\geq1
\]
with the following properties.  Whenever positive integers $M,K,Q$
satisfy
\begin{equation}
 eKQ+eM\leq rMQ,
 \label{eq:structural-siegel-condition}
\end{equation}
there is a nonzero vector
\[
 p_i(z)=\sum_{\nu=0}^{M-1}\pi_{i,\nu}\frac{z^\nu}{\nu!},
 \qquad \pi_{i,\nu}\in\mathbb Z,
 \qquad |\pi_{i,\nu}|\leq C_0^{MQ},
\]
such that, for $P=\sum_i p_i\mathcal C_i$, every $Y(P)$ with $Y\in\mathcal F$
has Nilsson order at least $K-c_2$ at $0$.

For every integer $L\geq1$ put
\[
 d_L=(M-1)!d_B^L d_\beta,
 \qquad b_k=d_L\bigl(\beta_\kappa(P)^{(k)}(1)\bigr)_{\kappa=0}^{n}
 \quad(0\leq k<L).
\]
These are integer vectors.  They satisfy
\begin{align}
 \|b_k\|_\infty&\leq
 d_L L! A_1 C_0^{MQ}r_0^{-L}=:\mathcal H_L,
 \label{eq:structural-height-bound}\\
 |\theta\cdot b_k|&\leq
 d_L L! A_2 M C_0^{MQ}\frac{C_1^K}{K!}r_0^{-L}
 =:\mathcal E_L.
 \label{eq:structural-error-bound}
\end{align}
No assertion about the rank of the $b_k$ is made in this lemma.
\end{lemma}

\begin{proof}
We give the dependency argument, since applying a result stated for
$N^*$ without checking it would conceal the point needed below.
The polynomial quotient basis of $N_0/\mathcal T$ in
\cite[Lemma 5.1]{CFR} gives rational E-functions $\chi_b(\mathcal C_i)$ for every
$\mathcal C_i\in N$.  The restrictions of $\mathcal F$ to $N$ have dimension
$e$.  Taking a basis of these restrictions and applying
Lemma~\ref{lem:fibre-pairings}
is exactly the argument of \cite[Lemma 5.3]{CFR}; it does not use a slope
condition.  The rank reduction of \cite[Lemma 5.2 and Proposition 5.4]{CFR}
therefore supplies $e$ columns $E_{i,j}$ of this matrix of E-functions,
a determinant $\delta_0$ with $\delta_0(1)\ne0$, and an identity
\[
 \delta_0(z)Y(P)(z)
 =\sum_{j=1}^{e}\left(\sum_i p_i(z)E_{i,j}(z)\right)
       \sum_{s=1}^{e}\alpha_{j,s}(z)Y(\mathcal C_{I(s)})(z).
\]
Here the $\alpha_{j,s}$ are entire cofactors.  This identity is first
obtained where the chosen minor is invertible near $1$, and then extends
to the connected domain by the identity theorem.

The $eK$ vanishing conditions on the series
$\sum_i p_iE_{i,j}$ are rational linear equations in the $rM$ integers
$\pi_{i,\nu}$.  The E-function coefficient and common-denominator bounds,
followed by Siegel's lemma, give the asserted bound $C_0^{MQ}$ under
\eqref{eq:structural-siegel-condition}; this is
\cite[Lemma 5.5]{CFR}.  Its proof uses only the displayed E-functions
and $rM-eK\geq eM/Q$.

The fixed order of $\delta_0$ at $0$ and fixed lower Nilsson-order bounds
for a basis of the restricted pairings give $c_2$.  On a sufficiently
small closed disc about $1$, $\delta_0$ is bounded away from zero.  The
same identity and the factorial tail estimate for the $e$ auxiliary
series give the bound used in \cite[Lemma 5.6]{CFR} for $Y_c(P)$.
Each $\beta_\kappa(P)$ has a bound of the form
$O(C_0^{MQ})$ on that disc, because its finitely many basis pairings are
fixed.  Cauchy's inequalities give the two displayed estimates.

Finally, choose $d_B$ so that $d_BB$ is integral and $d_\beta$ so that
all $\beta_\kappa(\mathcal C_i)(1)$ have denominator dividing $d_\beta$.
The derivative recursion of \cite[\S2.3 and Lemma 6.2]{CFR} shows that
$(M-1)!d_B^k$ clears its polynomial coefficients at stage $k$.
Multiplication by $d_L$ therefore makes every $b_k$ integral.  None of
these steps uses maximality or minimality of $N$.
\end{proof}

\subsection{The zero estimate with zero remainders retained}

The multiplicity estimate used here is precisely input (A2) of
\cite{CFR}, obtained from \cite[Theorem A]{FRapprox}.  For the fixed
system $y'=z^{-i_0}By$, enlarge its constant, if necessary, to an integer
$c_1\geq2$.  For polynomial coefficients of degree at most $M-1$, let
$\rho$ be the dimension of the space of solutions having identically
zero remainder.  If $e'$ independent remainders have order at least
$\kappa$, its two consequences needed below are
\begin{align}
 e'\kappa&<M(r-\rho)+c_1+1,
 \label{eq:structural-A2-first}\\
 \operatorname{rank}\bigl(p_i^{[k]}(1)\bigr)_{0\leq k<\tau+c_1-1}
 &\geq r-\rho
 \quad\hbox{if }M(r-\rho)-\tau\leq e'\kappa,
 \quad0\leq\tau\leq M-1-c_1.
 \label{eq:structural-A2-second}
\end{align}
The first follows by testing (A2)(i) with $\tau=-c_1-1$.
The system is regular at $0$ by the complete-pairing and Nilsson
properties of the concrete datum, as in \cite[Lemma 3.7]{CFR}.

For the quantitative construction, choose $c_1\geq2$ satisfying the
rank interface of Lemma~\ref{lem:effective-multiplicity-input} and the
integer-budget property \eqref{eq:optimized-integer-budget}.  The
baseline constant of that lemma and the optimized constants of
Propositions~\ref{prop:optimized-multiplicity-basic}
and~\ref{prop:optimized-multiplicity-spectral} have these properties.
They give the sharper functional estimate, for integer $\kappa$,
\begin{equation}
 e'\kappa\leq(M-1)(r-\rho)+c_1-1,
 \label{eq:structural-improved-order-bound}
\end{equation}
by \eqref{eq:mult-budget} or \eqref{eq:optimized-integer-budget}.
The rank conclusion also holds for every
$\tau\geq0$, without the upper restriction in
\eqref{eq:structural-A2-second}.  The qualitative equality-of-slopes
argument below remains valid with its stated stronger hypotheses.  The
quantitative forms package at the end of this section will use the
sharper estimate directly.
Here $e'\kappa$ is an integer in the applications below.  If a refined
multiplicity calculation uses a real budget $B$ and returns
$c_1\geq\lfloor B\rfloor+1$, the same conclusion follows from
$e'\kappa\leq S\leq(M-1)(r-\rho)+B$ by taking the integer part.
No rounded upper bound for an arbitrary real sum $S$ is asserted.

\begin{proposition}[Rank inside the cyclic module]
\label{prop:maximal-slope-rank}
Let $N$ be a rational admissible module which has maximal slope among
its own nonzero admissible submodules.  Put $r=r(N)$ and $e=e(N)$, and
fix its basis and the constant $c_1$ above.  Let $s$ be any fixed integer
bounding $e(A)$ for all admissible $A\subseteq N$; the number of
monomial generators of $\mathcal W$ is one such choice.

Let $p\in\Q[z]^r\setminus\{0\}$ have degree at most $M-1$, put $P=\sum_i p_i\mathcal C_i$, and
suppose that every $Y(P)$, $Y\in\mathcal F$, has order at least
$\kappa$ at $0$.  Assume
\begin{equation}
 M(rs-1)+(c_1+1)es\leq es\kappa.
 \label{eq:structural-slope-gap-condition}
\end{equation}
Define
\[
 N_P=\operatorname{Ann}_{\mathcal W}
 \{R\in\mathcal R(\mathcal T):R(P)\equiv0\},
 \qquad r'=r(N_P),\quad e'=e(N_P),
\]
where $\mathcal R(\mathcal T)$ is the pairing space of
Lemma~\ref{lem:fibre-pairings}.  Then $N_P$ is rational and
\begin{equation}
 N_P\subseteq N,\qquad r'=r-\rho(p),\qquad
 \frac{r'}{e'}=\frac re.
 \label{eq:structural-equal-cyclic-slope}
\end{equation}
If an integer $\tau$ satisfies
\begin{equation}
 Mr-\tau\leq e\kappa,\qquad 0\leq\tau\leq M-1-c_1,
 \label{eq:structural-rank-budget}
\end{equation}
the rows $p^{[k]}(1)$, $0\leq k<\tau+c_1-1$, span exactly the fibre
$(N_P)_1$ inside $N_1$.  Their projections by $b$ span $V(N_P)$.
There is no assertion that $\rho(p)=0$.
\end{proposition}

\begin{proof}
To make rationality explicit, let $C_P$ be the saturation in
$\mathcal W$ of the rational module
\[
 \mathcal T+\sum_{j\geq0}\mathbb Q[z]\deltaop^jP.
\]
This span is finitely generated by Noetherianity and stable by the
Leibniz rule.  Its saturation is stable as well, since it is the
intersection of its invariant rational-function span with $\mathcal W$.
It contains $P\notin\mathcal T$ and is contained in $N$.
By \eqref{eq:pairing-differential-compatibility}, a pairing in
$\mathcal R(\mathcal T)$ kills $P$ identically if and only if it
annihilates $C_P$: it then kills every iterate, and saturation does not
change this because $Y(fa)=fY(a)$ for nonzero $f\in\mathbb Q[z]$.
The double-annihilator conclusion of Lemma~\ref{lem:admissible-stable}
gives $N_P=C_P$.  In particular $N_P$ is rational, saturated,
differential, admissible, and contained in $N$; this description is not
used to compute a new zero-estimate constant.

Restriction identifies $\mathcal R(\mathcal T)/\mathcal R(N)$ with
the full solution space of $y'=z^{-i_0}By$: arbitrary initial vectors
are available by Lemma~\ref{lem:fibre-pairings}, and uniqueness
identifies the corresponding solutions.  The subspace with zero
remainder is $\mathcal R(N_P)/\mathcal R(N)$.  By
\eqref{eq:pairing-annihilator-fibre}, its dimension is
$r(N)-r(N_P)$, proving $r'=r-\rho(p)$ as in
\cite[Lemma 3.7(c)]{CFR}.  Choose $e'$ pairings in $\mathcal F$ whose restrictions to
$N_P$ are independent.  Their remainders on $P$ are independent: a
linear combination killing $P$ belongs to the annihilator of $N_P$.
We may therefore apply \eqref{eq:structural-A2-first} to obtain
\[
 e'\kappa<Mr'+c_1+1.
\]

If $r'e<re'$, integrality gives $r'e\leq re'-1$, so
\[
 ee'\kappa<Mer'+e(c_1+1)
       \leq M(re'-1)+e(c_1+1).
\]
On the other hand, \eqref{eq:structural-slope-gap-condition}, multiplied
by $e'/s$, gives
\[
 ee'\kappa
 \geq M\left(re'-\frac{e'}s\right)+(c_1+1)ee'
 \geq M(re'-1)+e(c_1+1),
\]
because $1\leq e'\leq s$.  This is a contradiction.  The assumed
maximality of the slope inside $N$ gives the reverse inequality
$r'e\leq re'$, proving equality.

Put $a=r'/r=e'/e$, so $0<a\leq1$.  From
\eqref{eq:structural-rank-budget} and $\tau\geq0$ we obtain
\[
 Mr'-e'\kappa=a(Mr-e\kappa)\leq a\tau\leq\tau.
\]
Apply \eqref{eq:structural-A2-second} to the \emph{same ambient system}
on $N$, with its same constant $c_1$.  The resulting row rank is at least
$r'$; no basis or zero-estimate constant for $N_P$ is introduced.

For completeness, define $Q_0=P$ and
\[
 Q_{k+1}=\deltaop Q_k-k i_0z^{i_0-1}Q_k,
\]
where the second term is zero when $i_0=0$.  These elements all lie in
$N_P$, and their coordinate vectors modulo $\mathcal T$ are
$p^{[k]}$.  Induction using
\eqref{eq:pairing-differential-compatibility} also gives
\[
 Y(Q_k)=z^{ki_0}\bigl(Y(P)\bigr)^{(k)},\qquad
 \beta_\kappa(Q_k)(1)=\beta_\kappa(P)^{(k)}(1).
\]
Thus the displayed rows lie in $(N_P)_1$, and their $b$-projections
are the derivative vectors used in the auxiliary-polynomial package.
The quotient $N/N_P$ is torsion-free, since $N_P$ is saturated in
$\mathcal W$.  Specialization therefore embeds $(N_P)_1$ in $N_1$
with dimension $r'$.  The lower rank bound proves equality with this
fibre.  The row entries are rational, so their complex and rational
ranks agree.  Applying the rational map $b$ proves the last assertion.
\end{proof}

\subsection{Slope is bounded by the target-fibre dimension}

\begin{proposition}[Slope--fibre inequality]
\label{prop:slope-fibre}
For every nonzero rational admissible module $A$ in the concrete datum,
\begin{equation}
 \frac{r(A)}{e(A)}\leq\dim_{\mathbb Q}V(A).
 \label{eq:slope-fibre-inequality}
\end{equation}
This statement is qualitative.  Its proof neither invokes the main
linear-independence measure of \cite{CFR} nor supplies constants needed
by the later algorithm.
\end{proposition}

\begin{proof}
Among the nonzero admissible submodules of $A$, choose $N_{\min}$ of maximal
slope and then of minimal rank.  Such a choice exists because only
finitely many pairs $(r,e)$ occur.  Fix it for this proof, and write
\[
 r=r(N_{\min}),\qquad e=e(N_{\min}),\qquad\lambda=r/e,\qquad
 \ell=\dim_{\mathbb Q}V(N_{\min}).
\]
Here $\ell\geq1$.  Otherwise all $\beta_\kappa$ would vanish at $1$ on
$N_{\min}$, and Lemma~\ref{lem:fibre-pairings} would make them vanish
identically on $N_{\min}$, implying $N_{\min}\subseteq\mathcal T$ by the definition
of the orbit-annihilator module.

Fix $s=\operatorname{rank}\mathcal M$, which bounds the remainder rank
of every admissible submodule.  Choose an integer $Q>es$, to be
increased below, and put
\[
 K_M=\left\lfloor\left(\lambda-\frac1Q\right)M\right\rfloor.
\]
For all sufficiently large $M$ this is positive, it satisfies
\eqref{eq:structural-siegel-condition}, and it satisfies
\begin{align}
 Mrs+(c_1+1)es+esc_2&\leq esK_M+M,
 \label{eq:structural-package-first}\\
 Mr+ec_2+c_1+1&\leq eK_M+M.
 \label{eq:structural-package-second}
\end{align}
Indeed, substituting the lower bound
$K_M\geq(\lambda-1/Q)M-1$ leaves positive coefficients
$1-es/Q$ and $1-e/Q$ multiplying $M$.

Apply Lemma \ref{lem:module-pade-package} in $N_{\min}$, set
$\kappa=K_M-c_2$, and put
\[
 \tau_M=Mr-eK_M+ec_2,\qquad L_M=\tau_M+c_1-1.
\]
Equations \eqref{eq:structural-package-first} and
\eqref{eq:structural-package-second} are exactly the hypotheses of
Proposition \ref{prop:maximal-slope-rank}; the first gives
\eqref{eq:structural-slope-gap-condition}, and the second gives the
upper bound on $\tau_M$.  That proposition says that $N_P$ has the
same slope as $N_{\min}$.  Since $N_P\subseteq N_{\min}\subseteq A$, the minimal-rank
choice of $N_{\min}$ gives $r(N_{\min})\leq r(N_P)$.  The reverse inequality is
automatic.  Saturation gives $N_P=N_{\min}$, so the integer vectors in the
auxiliary package span the fixed space $V(N_{\min})$.

All constants attached to $N_{\min}$ are now fixed.  For this fixed $Q$,
\[
 K_M=\left(\lambda-\frac1Q\right)M+O(1),\qquad
 L_M=\frac eQ M+O(1).
\]
The factorials in \eqref{eq:structural-height-bound} and
\eqref{eq:structural-error-bound} consequently give
\begin{align*}
 \log\mathcal H_{L_M}
 &\leq\left(1+\frac eQ+o(1)\right)M\log M,\\
 \log\mathcal E_{L_M}
 &\leq\left(1-\lambda+\frac{e+1}{Q}+o(1)\right)M\log M.
\end{align*}
For example, $C_0^{MQ}$ contributes $O(M)$ because $Q$ was fixed before
letting $M$ grow.  The other fixed exponential factors have the same
property.

Choose $\ell$ coordinate positions for which coordinate projection
$\pi\colon V(N_{\min})\longrightarrow\mathbb Q^\ell$ is an isomorphism.
Projection preserves integrality and does not increase coordinate
height.  The functional $v\mapsto\theta\cdot v$ on $V(N_{\min})$ becomes a
fixed functional $x\mapsto\theta'\cdot x$ on $\mathbb Q^\ell$.
It is nonzero: the inverse image of a nonzero rational coordinate vector
is a nonzero rational vector, and the entries of $\theta$ are
$\mathbb Q$-linearly independent.

Select $\ell$ independent projected integer vectors.  Cramer's rule and
the fact that their nonzero integer determinant has modulus at least
$1$ give
\[
 0<c\leq \mathcal E_{L_M}\mathcal H_{L_M}^{\ell-1},
 \qquad
 c=\frac{\max_i|\theta'_i|}{\ell!}>0.
\]
This is precisely the elementary determinant estimate of
\cite[Lemma 7.1]{CFR}, in dimension $\ell$.
If $\lambda>\ell$, choose $Q$ so large that
\[
 \ell-\lambda+\frac{e\ell+1}{Q}<0.
\]
The two logarithmic bounds show that the right side tends to zero,
a contradiction.  Hence $\lambda\leq\ell$.

Finally, maximality inside $A$ gives
$r(A)/e(A)\leq\lambda$, and $N_{\min}\subseteq A$ gives
$V(N_{\min})\subseteq V(A)$.  These two inequalities prove
\eqref{eq:slope-fibre-inequality}.
\end{proof}

\begin{remark}[Why the qualitative choice is harmless]
The module $N_{\min}$, the constant $c$, and the auxiliary constants used in the
preceding contradiction are not computed and are not passed to the
effective construction.  The conclusion used later is the finite
dimensional inequality \eqref{eq:slope-fibre-inequality}, valid for every
rational admissible module.  Thus this proof does not replace one
uncomputed quantitative constant by another.
\end{remark}

\subsection{The full-rank interface for the effective construction}

\begin{proposition}[The fixed-module forms package]
\label{prop:effective-forms-interface}
\label{cor:maximal-slope-forms}
Fix a rational admissible module $N$ which has maximal slope among its
nonzero admissible submodules, and suppose
\[
 \frac{r(N)}{e(N)}>n.
\]
Use the fixed basis, constants and notation of
Lemma \ref{lem:module-pade-package} and
Proposition \ref{prop:maximal-slope-rank}, with $r=r(N)$ and $e=e(N)$.
Take $c_1$ satisfying the explicit rank and integer-budget interfaces
specified above; the optimized constants are allowed without enlarging
them to the baseline value.
For every triple of positive integers $M,K,Q$ satisfying
\eqref{eq:structural-siegel-condition} and
\begin{equation}
 K\geq n(M-1)+c_2+c_1,
 \label{eq:effective-forms-threshold-one}
\end{equation}
put
\[
 \tau=Mr-eK+ec_2,\qquad k_0=\tau+c_1-1,\qquad
 d_{k_0}=(M-1)!d_B^{k_0}d_\beta.
\]
There are integer vectors $b_0,\ldots,b_{k_0-1}$ spanning
$\mathbb Q^{n+1}$, with
\begin{align*}
 \|b_k\|_\infty
 &\leq d_{k_0}k_0! A_1 C_0^{MQ}r_0^{-k_0},\\
 |\theta\cdot b_k|
 &\leq d_{k_0}k_0! A_2 M C_0^{MQ}
          \frac{C_1^K}{K!}r_0^{-k_0}.
\end{align*}
Moreover $k_0+eK\leq Mr+ec_2+c_1$.

All constants here belong to the one fixed ambient module $N$.
The assertion holds for \emph{every} $M,K,Q$ satisfying the displayed
conditions, even if $N_P$ is proper and $\rho(p)>0$.
Neither equality of the slopes of $N_P$ and $N$ nor a bound involving
the auxiliary rank $s$ is needed for this quantitative assertion.
\end{proposition}

\begin{proof}
Use Lemma \ref{lem:module-pade-package} and put $\kappa=K-c_2$.
Define $N_P$ as in Proposition~\ref{prop:maximal-slope-rank}, and write
$r'=r(N_P)$ and $e'=e(N_P)$.  The first part of its proof, which does
not use the slope-gap condition, shows that $N_P$ is rational and
admissible, $N_P\subseteq N$, $r'=r-\rho(p)$, and $e'$ independent
restrictions of pairings give independent remainders on $P$.
In particular $1\leq e'\leq e$ and
\[
 e'\kappa\leq(M-1)r'+c_1-1
\]
by \eqref{eq:structural-improved-order-bound}.
If $r'/e'\leq n$, the new threshold would give
\[
 n e'(M-1)+e'c_1
 \leq e'\kappa
 \leq n e'(M-1)+c_1-1,
\]
which is impossible.  Therefore
\[
 \frac{r'}{e'}>n.
\]
The Siegel condition gives $\tau=Mr-e\kappa\geq0$.
Maximality of the slope of $N$ among its own submodules gives
$r'/e'\leq r/e$, so
\[
 Mr'-e'\kappa
 \leq\frac{e'}e(Mr-e\kappa)
 =\frac{e'}e\tau\leq\tau.
\]
The unrestricted ordinary-point rank statement of
Lemma~\ref{lem:effective-multiplicity-input}, applied to the same fixed
ambient system, therefore gives rank $r'$ through the derivative indices
$0\leq k<\tau+c_1-1$.  As in the final paragraph of the proof of
Proposition~\ref{prop:maximal-slope-rank}, the derivative rows lie in
$(N_P)_1$, whose dimension is $r'$.  Thus they span that fibre.
By Proposition \ref{prop:slope-fibre},
\[
 \dim_{\mathbb Q}V(N_P)\geq\frac{r(N_P)}{e(N_P)}>n.
\]
Since $V(N_P)\subseteq\mathbb Q^{n+1}$, it is the whole target space.
Thus the integer rows already have full target rank.  Their denominator,
height and error bounds are exactly those of
Lemma \ref{lem:module-pade-package} with $L=k_0$.
The last bound follows directly from the definition of $k_0$.
\end{proof}

\begin{remark}[The changes to the CFR argument]
The canonical module $N_+$ has the hypothesis of Proposition
\ref{prop:effective-forms-interface}.  Choosing the slow-growth parameter
with $\varepsilon_0<1/n$ gives
$r(N_+)/e(N_+)\geq1+n(1-\varepsilon_0)>n$.
The original proof of \cite[Proposition 3.8]{CFR} uses minimal rank after
proving equality of slopes in order to conclude $\rho=0$.
The qualitative argument above retains equality of slopes.  The sharper
quantitative package only needs to exclude cyclic modules of slope at
most $n$: the explicit multiplicity bound is applied to the fixed
ambient system with $\rho$ unchanged, and Proposition
\ref{prop:slope-fibre} supplies full target rank.
In particular, the qualitative cutoff coming
from \cite[Lemma 7.2]{CFR} is not used.  The numerical estimates from
\cite[Proposition 6.4]{CFR} and the subsequent determinant endgame retain
the same fixed-module constants.
\end{remark}

\section{Effective selection of the canonical module}
\label{sec:algorithm}

This section supplies an algorithm for the module selection used in the
structural argument.  All optimization is over differential submodules with
coefficients in $\Qbar(z)$, not over arbitrary complex coefficients.  The
algorithm first describes these submodules by finitely many algebraic
parameter spaces, computes the relevant rank strata, and then uses uniqueness
to descend the selected module to $\Q(z)$.  In particular, it does not require
an algorithm for finding rational points on arbitrary varieties.

\subsection{Bounded charts for differential submodules}

We use the convention that a connection on column vectors is
\[
 \nabla v=v'+A(z)v,
 \qquad A(z)\in\operatorname{Mat}_{d}(\Q(z)).
\]
To relate this to the CFR basis convention, if
$\deltaop(\mathcal C_i)=\sum_j B_{ij}\mathcal C_j$, then a column $v$ of coefficients represents
$\sum_i v_i\mathcal C_i$ and has
\[
 \deltaop v=z^{i_0}v'+B^{\mathsf t}v,
 \qquad \nabla=z^{-i_0}\deltaop,
 \qquad A=z^{-i_0}B^{\mathsf t}.
\]
A solution pairing is represented by a row $b(z)$ satisfying $b'=bA$;
therefore $(bv)'=b\nabla v$, consistently with
Lemma~\ref{lem:fibre-pairings}.
The point $z=1$ is assumed ordinary.  A submodule below means a
$\Qbar(z)$-linear subspace invariant under $\nabla$.  Its fibre at $1$ is the
fibre of its intersection with the regular local lattice.  The exactness
properties of this fibre are given by Lemma~\ref{lem:ordinary-fibre}.

\begin{lemma}[Effective bounded graph charts]
\label{lem:alg-bounded-charts}
From $A$ one can compute an integer $B_*$ with the following property.
Every invariant subspace $U\subseteq\Qbar(z)^d$ of dimension $r$ has a basis
matrix $C(z)$ for which, for some set $I$ of $r$ row indices,
\[
 C_I(z)=I_r,\qquad
 C_{I^c}(z)=\frac{P(z)}{D(z)},\qquad
 \deg P_{ij},\deg D\le B_*,\qquad D(1)=1.
\]
For each fixed $r,I$, invariance of such a matrix is expressed by finitely
many polynomial equations over $\Q$ in the coefficients of $P$ and $D$.
Consequently, finitely many explicitly computable algebraic parameter spaces
cover all invariant $\Qbar(z)$-subspaces, in every rank.
\end{lemma}

\begin{proof}
We give a degree bound as well as a construction.  A cyclic vector can be
chosen without extending the constant field or conducting an unbounded
search.  Recursively prescribe the jets of a polynomial vector $v(z)$ of
degree less than $d$ so that
\[
 \nabla^jv(1)=e_{j+1}\qquad(0\le j<d).
\]
Indeed, the coefficient of $v^{(j)}(1)$ in $\nabla^jv(1)$ is the identity,
and all remaining terms involve previously prescribed jets and derivatives
of $A$ at $1$.  These data are rational and computable.  The resulting
cyclic gauge
\[
 G(z)=\bigl(v,\nabla v,\ldots,\nabla^{d-1}v\bigr)
\]
satisfies $G(1)=I_d$.  Expressing $\nabla^dv$ in this basis gives a monic
operator $L\in\Q(z)[\partial]$ of order $d$ with $Lv=0$.  Thus the module
is identified with
\[
 \Qbar(z)[\partial]\big/\Qbar(z)[\partial]L.
\]
Here and below multiplication in this operator ring satisfies
$\partial a=a\partial+a'$.

Clear denominators in $L$, obtaining a polynomial-coefficient operator
$\widetilde L$ of order $d$.  Theorem~1 of Bostan--Rivoal--Salvy
\cite{BRS} gives an explicit degree bound for every monic right factor of
$\widetilde L$ over $\C(z)$, hence also over $\Qbar(z)$.  Here their degree
uses one simultaneous denominator: for a monic operator of order $m$,
\[
 M=\sum_{j=0}^{m}\frac{U_j(z)}{D_0(z)}\partial^j,
 \qquad U_m=D_0,\qquad
 \deg_z M=\max\bigl(\deg D_0,\deg U_0,\ldots,\deg U_{m-1}\bigr),
\]
where $D_0$ has the least possible degree.  This is the definition in
\cite[\S1, p.~1; \S2, equation~(5), p.~5]{BRS}; in particular the bound
already controls all numerators after taking a common denominator.
It depends on $\widetilde L$, not on the degree or the height of the
constant field of the factor.  Their equation~(3) makes it effective from
rational input coefficients.  For example, let $q=\deg_z\widetilde L$,
and let $\mathcal E$ be the explicit
upper bound from that equation for the moduli of its generalized local
exponents.  A safe common bound is
\[
 B_{\mathrm{fac}}=1+\left\lceil
 d^2(q+1)\mathcal E+d(d+q+1)q+d(d+q)
       +d^3(q+1)(d+q+1)
 \right\rceil.
\]
This follows from their Theorem~1 using $S\le q$, $N\le d+q$, and
discarding the negative term in its last summand.  It is deliberately
larger than necessary.

Let $U$ have rank $r$.  The inverse image of $U$ in the operator ring is a
principal left ideal.  Therefore
\[
 U=\Qbar(z)[\partial]M\big/\Qbar(z)[\partial]L,
 \qquad L=QM,
\]
where $M$ is monic of order $d-r$.  It is also a right factor of
$\widetilde L$, so its coefficients have a common denominator $D_0$ and
numerators of degree at most $B_{\mathrm{fac}}$.  A basis of $U$ in the cyclic model is
\[
 M,\partial M,\ldots,\partial^{r-1}M.
\]
All these operators have order less than $d$; thus no reduction modulo $L$
is needed.  The coefficients of $\partial^kM$ have common denominator
$D_0^{k+1}$ and numerators of degree at most $(k+1)B_{\mathrm{fac}}$.  Indeed,
$(U_j/D_0)^{(\ell)}$ has denominator $D_0^{\ell+1}$ and a numerator of
degree at most $(\ell+1)B_{\mathrm{fac}}-\ell$.  The operator Leibniz rule gives
\[
 \partial^k\left(\frac{U_j}{D_0}\partial^j\right)
  =\sum_{\ell=0}^k\binom{k}{\ell}
       \left(\frac{U_j}{D_0}\right)^{(\ell)}
       \partial^{j+k-\ell}.
\]
Multiplying each numerator by $D_0^{k-\ell}$ supplies the asserted common
denominator and degree bound, including the leading coefficient $1$.

Choose a common denominator for the entries of $G$, and let $g$ bound the
degrees of that denominator and of all resulting numerators.  After applying
$G$, the $k$th basis column of $U$ can therefore be written with polynomial
numerators and a common denominator, each of degree at most
$g+(k+1)B_{\mathrm{fac}}$.  Clearing denominators separately in the $r$ columns gives
polynomial Pl\"ucker coordinates of degrees at most
\[
 rg+\frac{r(r+1)}2 B_{\mathrm{fac}}
       \le dg+d^2B_{\mathrm{fac}}=:B_*.
\]
Divide these coordinates by their common polynomial factor.  The resulting
primitive coordinates still satisfy the same degree bound and do not all
vanish at $1$.  Choose a coordinate indexed by $I$ which is nonzero at $1$.
On that Grassmann chart the basis with $C_I=I_r$ has entries which are signed
ratios of primitive Pl\"ucker coordinates.  Dividing their common numerator
and denominator by the value of the denominator at $1$ gives the stated
normalization $D(1)=1$.  This matrix represents the saturated local lattice:
if $Ca$ is regular at $1$, its pivot coordinates are $a$, so $a$ is regular
at $1$ as well.

Finally, invariance is equivalent to
\begin{equation}
 \label{eq:alg-chart-invariance}
 C'+AC=C(AC)_I.
\end{equation}
Indeed, the pivot rows of $C$ are constant and equal to $I_r$.  Multiplying
\eqref{eq:alg-chart-invariance} by $D^2$ and by a fixed common denominator
of $A$, and then equating coefficients of $z$, gives finitely many
polynomial equations over $\Q$.  The additional equation $D(1)=1$ prevents
a zero denominator and ensures regularity at the evaluation point.  Rank
$0$ and the full module may also be included directly.
\end{proof}

\begin{remark}
The use of primitive Pl\"ucker coordinates is essential.  A particular
right-factor basis, or a matrix obtained by clearing its denominators, may
have a vanishing maximal minor at $1$ for reasons unrelated to the fibre of
the saturated submodule.  The chart in Lemma~\ref{lem:alg-bounded-charts}
represents the actual fibre and avoids this problem.
\end{remark}

\subsection{Computing the orbit annihilators}

The preceding charts can compute the orbit relations needed in the CFR
construction.  This avoids making the orbit calculation depend on an
unspecified functional-relation algorithm.

\begin{lemma}[Effective common annihilator]
\label{lem:alg-annihilator}
Let a rational connection be ordinary at $1$, and let finitely many germs
of solution pairings at $1$ be specified by rational initial rows
$b_1,\ldots,b_t$.
There is an algorithm computing their largest common invariant annihilator
over $\Q(z)$.  Its extension to $\Qbar(z)$ is the largest common invariant
annihilator over $\Qbar(z)$.
\end{lemma}

\begin{proof}
In each chart of Lemma~\ref{lem:alg-bounded-charts}, impose
\[
 b_jC(1)=0\qquad(1\le j\le t).
\]
These are polynomial equations over $\Q$, since $D(1)=1$.  For an invariant
submodule, vanishing of a solution pairing on its fibre at an ordinary point
is equivalent to vanishing on the submodule by
the local argument of Lemma~\ref{lem:fibre-pairings}: restrict the pairing
to the induced connection and use uniqueness for the initial-value
problem on a neighbourhood of $1$. Identical vanishing then persists
under analytic continuation; no hypothesis on other finite poles is
needed for this lemma.

By Lemma~\ref{lem:ordinary-fibre}, the sum of two invariant annihilators is
again an invariant annihilator, with the expected fibre.  Hence a
maximal-rank annihilator is unique.  Test the finitely many ranks and charts
for nonemptiness over $\Qbar$, and obtain a point in a chart of maximal
rank.  All defining equations are rational, so every Galois conjugate of
the resulting submodule is another maximal-rank annihilator.  Uniqueness
makes it Galois invariant.  The normalized graph matrix $C_I=I_r$ is unique
for a given subspace in that chart, so all its entries belong to $\Q(z)$.
Reducing these rational functions gives the desired rational submodule.

For completeness, all algebraic decisions just invoked are terminating
procedures.  The emptiness of a polynomial system over $\Qbar$ is decided
by a Gr\"obner basis and the Nullstellensatz.  A nonvanishing condition
$g\ne0$ can be replaced by $ug-1=0$.  Once nonemptiness is known, an exact
algebraic point can be produced by standard algebraic elimination; even an
enumeration of tuples of algebraic numbers with exact testing is a
terminating alternative.  Thus no a priori height bound for that point is
required.
\end{proof}

Apply this lemma to the finite module of homogeneous polynomials of degree
$j$ in the auxiliary variables of CFR.  Its connection is explicitly
obtained from the adjoint system.  The initial row of the orbit pairing is
evaluation at the rational point $c$.  Its invariant annihilator is exactly
$\mathcal O_j$.  In particular, $\mathcal O_D$ and $\mathcal O_{D-1}$ are
computable, as are
\[
 \T=\mathcal O_D\oplus\mathcal O_{D-1}^{\oplus n},\qquad \W/\T.
\]
Intersections with the polynomial lattice, saturated bases, and quotient
bases can be computed by polynomial matrix normal forms over the PID
$\Q[z]$.  Because $\T$ is saturated, this quotient is free and carries an
explicit rational connection ordinary at $1$.

There is also a direct check of the constant-field extension in this
application.  The adjoint fundamental matrix normalized by $\phi(1)=I$ has
rational Taylor coefficients at $1$.  Clear the denominators in an orbit
relation over $\Qbar(z)$ and expand its algebraic coefficients in a basis
of their number field over $\Q$.  Comparing the components of the resulting
Taylor identity expresses it as a finite sum of rational orbit relations.
Thus extending the constants creates no new orbit relations except scalar
extensions of the old ones.

\subsection{A computable matrix for the space of small remainders}

Let $\mathcal P_{j,1}$ denote the fibre at $1$ of the module $\mathcal P_j$
of homogeneous polynomials of degree $j$ in the auxiliary variables.  Write
$\mathcal O_{j,1}\subseteq\mathcal P_{j,1}$ for the fibre computed above.  Put
$\xi_\ell=f_\ell(1)$, where the $f_\ell$ are the rational-coefficient
$E$-functions in the CFR system, and set
\[
 \mathscr L_i(t)=\sum_\ell \xi_\ell t^{(i)}_\ell.
\]
On the finite-dimensional fibres, consider the map
\[
 \Phi_\xi(P_0;P_1,\ldots,P_n)
       =P_0+\sum_{i=1}^nP_i\mathscr L_i.
\]

\begin{lemma}[Matrix description of $\F$]
\label{lem:alg-f-matrix}
The map $\Phi_\xi$ induces a surjective map
\[
 \Psi_\xi:(\W/\T)_1\otimes_\Q\C
       \longrightarrow(\mathcal P_{D,1}/\mathcal O_{D,1})\otimes_\Q\C.
\]
In computable rational bases its entries are rational affine-linear
combinations of the values $\xi_\ell$.  The space $\F$ in the CFR datum is
the row space of $\Psi_\xi$.  In particular, for an invariant submodule
$U$ with a graph basis regular at $1$,
\begin{equation}
 \label{eq:alg-e-rank}
 e(U)=\operatorname{rank}_{\C}\bigl(\Psi_\xi C_U(1)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The orbit relations form a homogeneous ideal.  Consequently multiplication
by any $\mathscr L_i$ sends $\mathcal O_{D-1,1}$ into
$\mathcal O_{D,1}\otimes_\Q\C$.  Moreover,
the $P_0$ component already maps $\mathcal O_{D,1}$ onto itself.  Hence
\[
 \Phi_\xi(\T_1\otimes_\Q\C)=\mathcal O_{D,1}\otimes_\Q\C.
\]
The induced map exists and is surjective, again because of its $P_0$
component.  Its matrix is obtained by ordinary rational quotient linear
algebra followed by multiplication by the displayed linear forms $\mathscr L_i$.

Evaluation at arbitrary points spans the dual of the space of homogeneous
polynomials.  The initial rows of the pairings $Y_\rho$ in CFR are precisely
these evaluations composed with $\Phi_\xi$.  Intersecting their span with
the annihilator of $\T_1$ therefore gives the image of the dual of
$\Psi_\xi$.  Lemma~\ref{lem:fibre-pairings} identifies annihilation of
$\T_1$ with identical annihilation of $\T$, so this is exactly the
definition of $\F$.  Restriction to the fibre of $U$ yields
\eqref{eq:alg-e-rank}.
\end{proof}

\subsection{Rank strata over the algebraic numbers}

Let $E_\Q$ denote the ring of values at $1$ of $E$-functions with rational
Taylor coefficients.  We use two published effective or algebraic inputs:
the algorithm for ideals of relations between $E$-values
\cite[Theorem~4]{FRalg}, and the linear disjointness of $E_\Q$ and $\Qbar$
over $\Q$ \cite[Theorem~2]{FRvalues}.

\begin{lemma}[Effective rational equations for rank strata]
\label{lem:alg-rank-strata}
Let $\Psi$ be a fixed matrix with entries in $E_\Q$, each represented by a
rational-coefficient $E$-function.  On every bounded graph chart of
Lemma~\ref{lem:alg-bounded-charts}, and for every integer $a$, the condition
\[
 \operatorname{rank}_{\C}(\Psi C(1))=a
\]
on algebraic parameter points is an effectively computable constructible
condition defined over $\Q$.
\end{lemma}

\begin{proof}
Expand all minors that occur.  Since $D(1)=1$, a minor has the form
\[
 \sum_{\nu} q_\nu(x)\eta_\nu,
 \qquad q_\nu\in\Q[x],\quad \eta_\nu\in E_\Q,
\]
where $x$ is the finite tuple of chart parameters.  The values $\eta_\nu$
are products of finitely many fixed entries of $\Psi$.  They are again
values of explicitly describable rational-coefficient $E$-functions.

One can compute a $\Q$-basis $\eta_1',\ldots,\eta_s'$ of the span of this
finite list and rational coordinates for every $\eta_\nu$.  To be precise,
apply \cite[Theorem~4]{FRalg} to the list of $E$-functions representing the
$\eta_\nu$.  The algorithm supplies an ideal over $\Qbar$; we do not
assume that it directly supplies rational generators.  Reduce the coordinate
variables modulo a Gr\"obner basis of that ideal.  Gaussian elimination on
their finite lists of normal-form coefficients computes all linear
relations over $\Qbar$, and selects a basis consisting of some of the
original values.  By \cite[Theorem~2]{FRvalues}, the $\Q$-rank of the
original list equals its $\Qbar$-rank.  Hence the selected subset is also a
$\Q$-basis of its $\Q$-span, and the unique coordinates of every other
value are rational.  Equivalently, the relation kernel over $\Qbar$ is the
scalar extension of its rational kernel, so its canonical reduced row
echelon matrix is rational.  Exact algebraic-number arithmetic recognizes
and recovers these rational coefficients.

After this change of basis, each minor is
\[
 \sum_{j=1}^s p_j(x)\eta_j',\qquad p_j\in\Q[x].
\]
For an algebraic parameter point $x$, linear disjointness gives the exact
equivalence
\begin{equation}
 \label{eq:alg-minor-zero}
 \sum_{j=1}^s p_j(x)\eta_j'=0
       \quad\Longleftrightarrow\quad
 p_1(x)=\cdots=p_s(x)=0.
\end{equation}
Thus vanishing of a minor is a rational algebraic condition, while
nonvanishing is a finite disjunction of rational nonvanishing conditions.
Applying these tests to minors of sizes $a$ and $a+1$ gives the required
constructible rank stratum.
\end{proof}

\begin{remark}
\label{rem:alg-algebraic-parameters}
The restriction to algebraic parameters in
\eqref{eq:alg-minor-zero} is indispensable.  For example, for the trivial
rank-two connection and $\Psi=(1,\euler)$, the complex invariant line generated
by $(-\euler,1)$ is in the kernel of $\Psi$, whereas no nonzero invariant line
with algebraic constant coordinates is in that kernel.  Our construction
does not optimize over such complex submodules.  It optimizes over
$\Qbar(z)$ and then descends its canonical output to $\Q(z)$.
\end{remark}

\begin{lemma}[Positivity after extending the constants]
\label{lem:alg-positive-e}
In the CFR datum, assume that $1,\theta_1,\ldots,\theta_n$ are linearly
independent over $\Q$.  Then every nonzero invariant
$\Qbar(z)$-submodule of $\W/\T$ has $e(U)>0$.
\end{lemma}

\begin{proof}
The values $1,\theta_1,\ldots,\theta_n$ belong to $E_\Q$, so they are
linearly independent over $\Qbar$ by \cite[Theorem~2]{FRvalues}.  Suppose
$e(U)=0$, and let $N$ be its saturated inverse image in $\W$ after
extending the constants.  Because $Y_c\in\F$, the restriction of $Y_c$ to
$N$ has zero initial value at $1$, and hence is identically zero by
Lemma~\ref{lem:fibre-pairings}.  For a polynomial vector
$P\in N$, evaluation at $1$ gives
\[
 0=Y_c(P)(1)=\sum_{\kappa=0}^n\theta_\kappa\beta_\kappa(P)(1),
 \qquad \beta_\kappa(P)(1)\in\Qbar.
\]
Each $\beta_\kappa$ therefore vanishes on the fibre of $N$.  Restricting
these solution pairings to the invariant module $N$ and applying uniqueness
again, as in Lemma~\ref{lem:fibre-pairings}, shows that they annihilate $N$
identically.  By the definition and
constant-field compatibility of the orbit annihilator, $N\subseteq\T$.
Thus $U=0$, a contradiction.
\end{proof}

\subsection{The terminating selection algorithm}

\begin{proposition}[Effective selection and rational descent]
\label{prop:alg-selection}
For a fixed degree $D$ in the CFR construction, one can compute the
canonical submodule of maximal rank among the submodules of maximal slope,
together with a rational polynomial basis modulo $\T$ and its connection
matrix.  The resulting module maximizes the slope both over $\Qbar(z)$
and over $\Q(z)$.
\end{proposition}

\begin{proof}
Compute $\mathcal O_D,\mathcal O_{D-1}$, the quotient $V=\W/\T$, and
$\Psi_\xi$ as above.
For each possible rank $r$ and each possible positive value $a$ of $e(U)$,
form the finitely many invariant graph charts and impose the rank stratum
\[
 \operatorname{rank}_{\C}(\Psi_\xi C(1))=a.
\]
Lemma~\ref{lem:alg-rank-strata} expresses this as a finite constructible
system over $\Q$.  Decide which pairs $(r,a)$ occur by testing
nonemptiness over $\Qbar$.  Lemma~\ref{lem:alg-positive-e} excludes a
nonzero module with $a=0$.  There are only finitely many pairs to consider.

Select the largest rational number $r/a$ that occurs, and among its pairs
select the largest $r$.  Obtain one algebraic point in a nonempty chart of
this type.  Proposition~\ref{prop:canonical-maximal-slope}, applied over
$\Qbar$, proves that all points selected in this way represent the same
submodule $N_+$.  Here the modularity of rank and submodularity of $e$ use
ordinary-point fibre exactness; this is not an assertion about arbitrary
saturated submodules without a connection.

All rank strata and invariance equations are defined over $\Q$.
Consequently every $\sigma\in\operatorname{Gal}(\Qbar/\Q)$ sends $N_+$
to another module with the same maximizing pair.  By uniqueness it fixes
$N_+$.  Equivalently, Corollary~\ref{cor:canonical-descent} applies.
In the chosen graph chart the matrix with pivot rows $I_r$ is unique, so
its rational-function entries are fixed by every such $\sigma$.  They
therefore belong to $\Q(z)$.  Reducing each entry to a quotient with monic
denominator makes this descent effective: its coefficients, initially
represented as exact algebraic numbers, are rational and can be extracted
as such.

Intersecting the resulting rational subspace with the polynomial quotient
lattice, computing a saturated polynomial basis, and lifting to $\W$ are
effective polynomial-matrix operations over $\Q[z]$.  In that basis the
induced connection matrix is obtained by exact rational linear algebra.
Since the module is stable under the original polynomial operator
$\deltaop$, its matrix for that operator is polynomial.  These are the
module and basis data required in the subsequent Pad\'e construction.

Finally, every rational submodule was included in the algebraic search,
while the algebraic maximizer just obtained is itself rational.  Hence
the maxima over $\Q(z)$ and over $\Qbar(z)$ agree.
\end{proof}

\begin{remark}[What this algorithm does and does not require]
The procedure needs degree bounds for rational functions, but no bounds
for the heights or field degrees of all submodules.  It uses algebraic
nonemptiness, not rational-point decision procedures, and it performs no
numerical tests for equality of transcendental values.  Its complexity may
be extremely large.  Also, it selects the maximal-rank slope maximizer;
it does not justify retaining the assertion $\rho=0$ from the original
minimal-rank selection.  The replacement rank argument is
Proposition~\ref{prop:maximal-slope-rank}.
\end{remark}

\section{Arithmetic input and effective quantitative constants}
\label{sec:effectivity}

This section makes the computational input precise and supplies all the
quantitative constants after the rational maximal-slope module has been
computed.  The structural input is
Proposition~\ref{prop:effective-forms-interface}: it retains the coefficient
and remainder estimates of \cite[Proposition~6.4]{CFR}, and its coefficient
vectors have full rank in the target space.  In particular, the quantitative
argument below does not require a computable basis of a space of pairings
with transcendental coefficients, a computation of the module generated by
an individual auxiliary polynomial, or a search through exceptional small
heights.

\subsection{The input model}

We use \emph{certified strict rational $E$-data}.  For each input function
\[
 g_i(z)=\sum_{\nu\geq 0}a_{i,\nu}\frac{z^\nu}{\nu!}\in\Q[[z]],
\]
the data comprise a nonzero annihilating differential operator over $\Q(z)$,
enough rational Taylor coefficients to specify the solution and compute all
its coefficients, and integers $C_i,D_i\geq 1$ for which
\begin{equation}
\label{eq:certified-E-bounds}
 |a_{i,\nu}|\leq C_i^{\nu+1},\qquad
 \operatorname{den}(a_{i,0},\ldots,a_{i,\nu})\leq D_i^{\nu+1}
 \quad(\nu\geq 0).
\end{equation}
Here $\operatorname{den}$ is the least positive common denominator.  The
inequalities are hypotheses certified for the input family; we do not claim
an algorithm deciding their validity for an arbitrary recurrence.  The
additional input is a positive rational number $\varepsilon$.

The intended target is
\[
 \theta_0=1,\qquad \theta_i=g_i(1)\quad(1\leq i\leq n),
\]
with $1,\theta_1,\ldots,\theta_n$ linearly independent over $\Q$.
Independence can be supplied as a proved hypothesis.  Alternatively, the
value-relation algorithm of \cite[Theorem~4(ii)]{FRalg}, applied to
$1,g_1,\ldots,g_n$, decides it and produces a relation when it fails.

The arithmetic data in \eqref{eq:certified-E-bounds} are a substantive part
of this formulation.  The input convention in \cite[\S2.1]{AR} consists of
a differential equation, sufficient initial coefficients, and a guarantee
that the solution is an $E$-function.  That convention is sufficient for
the qualitative relation algorithms.  It does not itself provide the
explicit arithmetic bounds needed in the quantitative construction here.
We assert effectivity for the stronger, specified input model above.

Finite rational linear combinations, derivatives, and products preserve
effective arithmetic bounds.  For example, the $j$th derivative has bounds
$C_i^{j+1}$ and $D_i^{j+1}$ in place of $C_i,D_i$.  If $f,g$ have growth
bounds $C_f,C_g$, the divided-power coefficients of their product are
\[
 [z^\nu/\nu!](fg)=
 \sum_{j=0}^{\nu}\binom{\nu}{j}a_j(f)a_{\nu-j}(g),
\]
and hence are bounded by
$C_fC_g(C_f+C_g)^\nu$.  The product of the two denominator bounds is a
valid denominator bound.  Sums are treated by multiplying the finitely
many common denominators and enlarging the growth constant.  Consequently
all these operations, including multiplication by rational polynomials,
have explicit bounds.  For a finite collection of functions, we always
enlarge the denominator constant so that it clears the coefficients of
\emph{the entire collection} simultaneously.

\begin{lemma}[Division at apparent singularities]
\label{lem:entire-division-bounds}
Let $g=\sum_{\nu\geq 0}a_\nu z^\nu/\nu!$ satisfy
\eqref{eq:certified-E-bounds} with integers $C,D\geq 1$.  Let
$p(z)=\sum_{j=0}^d p_jz^j\in\Z[z]$ with $p_0\ne 0$, and suppose that
$h=g/p$ is entire.  Write $h=\sum_{\nu\geq 0}b_\nu z^\nu/\nu!$.
Choose an integer $R_0\geq 2$ at least twice an upper bound for the moduli
of the roots of $p$.  Then valid arithmetic bounds for $h$ are
\[
 C_h=C\,3^{C R_0},\qquad D_h=D|p_0|.
\]
For a constant polynomial $p$, the root condition is empty.
\end{lemma}

\begin{proof}
Coefficient comparison gives
\[
 p_0 b_\nu=a_\nu-
 \sum_{j=1}^{\min(d,\nu)}p_j\frac{\nu!}{(\nu-j)!}b_{\nu-j}.
\]
If $\Delta_\nu$ clears $a_0,\ldots,a_\nu$, induction shows that
$\Delta_\nu p_0^{\nu+1}$ clears $b_0,\ldots,b_\nu$.  This proves the
denominator assertion.

For $R\geq R_0$, every $z$ with $|z|=R$ satisfies
$|p(z)|\geq |p_d|(R/2)^d\geq 1$.  Thus
$|h(z)|\leq C\exp(CR)$ on that circle.  Cauchy's coefficient estimate,
valid because $h$ is entire, gives
\[
 |b_\nu|\leq \nu!\,C\exp(CR)R^{-\nu}.
\]
For $\nu\geq C R_0$, take $R=\nu/C$ and use
$\nu!\leq\nu^\nu$ and $\exp(1)<3$ to obtain
$|b_\nu|\leq C(3C)^\nu$.  For $\nu<C R_0$, take $R=R_0$ to obtain
$|b_\nu|\leq C\,3^{C R_0}C^\nu$, with the same conclusion when
$\nu=0$.  Since $C R_0\geq 2$, both bounds are at most
$C_h^{\nu+1}$.
\end{proof}

\begin{proposition}[Effective construction of the system]
\label{prop:certified-a1}
From certified strict rational $E$-data one can compute the data of
\cite[(A1)]{CFR}, including explicit arithmetic bounds for every function
in the resulting system.  More precisely, one can compute rational
$E$-functions $f_0=1,f_1,\ldots,f_m$, integers $i_0\geq 0$, a matrix
$S_0\in\operatorname{Mat}_{m+1}(\Q[z])$, and rational numbers $c_{i\ell}$
such that
\[
 f'=z^{-i_0}S_0 f,\qquad
 \theta_i=\sum_{\ell=0}^m c_{i\ell}f_\ell(1).
\]
The system has no nonzero finite singularity and is regular singular or
ordinary at zero.  Its normalized adjoint fundamental matrix $\varphi$ is
specified by
\[
 \varphi'=-\varphi z^{-i_0}S_0,
 \qquad \varphi(1)=I.
\]
\end{proposition}

\begin{proof}
First, $1,g_1,\ldots,g_n$ are independent over $\Q(z)$.  Otherwise a
polynomial relation with coprime rational polynomial coefficients would,
on evaluation at $1$, force every coefficient to vanish there, contrary
to coprimality.  Use the functional-relation algorithm in
\cite[Lemma~1]{FRalg} to extend these functions to a basis of the
finite-dimensional $\Q(z)$-space generated by $1$ and the derivatives
of the $g_i$.  This computes its rational differential matrix.  The
chosen functions are $1$ and derivatives of the inputs, so their arithmetic
bounds are explicit.  Their $\Q(z)$-independence also implies
$\C(z)$-independence: after fixing the degrees of a putative polynomial
relation, its coefficient equations form a rational matrix with finitely
many columns, whose rank is unchanged by extension of constants.
The regular-singularity assertion at zero follows
from the $E$-operator input in \cite[(A1) and Appendix~A.3]{CFR}; regular
singularity passes to the differential subquotient under consideration.

Apply the effective Beukers desingularization used in
\cite[Proposition~1 and its proof]{FRalg}.  The version
\cite[Proposition~2, \S2.2]{FRapprox} preserves $1$, the coefficient field,
and regular singularity at zero. Its elementary steps take linear
combinations with coefficients in $\Q[z]$ and divide by the minimal
polynomial of a nonzero
apparent singularity.  The latter polynomial has nonzero constant term,
and the quotient is entire.  After clearing the polynomial's rational
denominators, Lemma~\ref{lem:entire-division-bounds} applies to every such
step.  The algorithm has finitely many steps; it therefore gives both
the rational gauge and explicit arithmetic bounds for all the resulting
$f_\ell$.  Evaluating the polynomial gauge at $1$ gives the $c_{i\ell}$.
The adjoint equation, with its rational initial matrix at the ordinary
point $1$, specifies $\varphi$ effectively.  No entries of a connection
matrix between $0$ and $1$ have to be computed.
\end{proof}

One may instead take this desingularized system, its arithmetic bounds,
and the rational coefficients $c_{i\ell}$ as the input.  This is an
equivalent starting point for all the steps below; it is particularly
convenient when an explicit period construction already supplies the
system.

\subsection{An explicit multiplicity routine}
\label{subsec:explicit-multiplicity}

We now specify the map $A\mapsto c_{\mathrm{mult}}(A)$, including
the local bounds on which it depends. The one-point statement needed
here admits a direct proof using minors. In particular, it does not
require the computation of a differential Galois group, a factor of an
auxiliary operator depending on $p$, or a transcendental connection
matrix. The remaining local input is an explicit bound from
Bertrand--Chirskii--Yebbou, with elementary alternatives at a regular
singularity.

Let $A\in\operatorname{Mat}_q(\Q(z))$, $q\geq1$. Let $D\in\Q[z]$
be the monic least common denominator of its reduced entries, and put
$P=DA$. Define
\begin{equation}\label{eq:mult-degree-data}
 d=\max\bigl(0,\deg D-1,\max_{i,j}\deg P_{ij}\bigr),\qquad
 C=\max\left(0,\left\lceil\operatorname{res}_{z=0}
                         \operatorname{tr}A\right\rceil\right).
\end{equation}
Degrees of zero polynomials are omitted. Choose integers $R,\kappa\geq0$
such that every component of every local formal solution at zero has
generalized order at least $-R$ and exponential slope at most $\kappa$.
Here the local expressions are finite sums of
$\exp(Q(z^{-1/s}))z^\lambda(\log z)^j$ times power series in $z^{1/s}$;
the generalized order is the least real part of a power exponent.
The computation of $R,\kappa$ is specified below. Set
\begin{equation}\label{eq:explicit-c-mult}
 K=qR+C+(d+\kappa+1)\binom q2,\qquad
 \boxed{\ c_{\mathrm{mult}}(A)=\max(2,K+1)\ }.
\end{equation}

\begin{lemma}[Explicit multiplicity and ordinary-point rank]
\label{lem:effective-multiplicity-input}
Let $p_1,\ldots,p_q\in\C[z]$ have degree at most $m\geq0$.
For solutions of $Y'=AY$, write $R_p(Y)=\sum_i p_i y_i$ and let
$\rho$ be the dimension of the full space of solutions whose remainder
vanishes identically. Put $\mu=q-\rho$. Let
$R_p(Y_1),\ldots,R_p(Y_e)$ be linearly independent nonzero remainders
in the Nilsson class at zero. If
\[
 S:=\sum_{j=1}^{e}\ord_0R_p(Y_j)\geq(m+1)\mu-\tau,
 \qquad \tau\in\Z,
\]
then $\tau\geq-c_{\mathrm{mult}}(A)$. If additionally $\tau\geq0$,
then for every ordinary point $\alpha\neq0$,
the matrix with columns
\[
 p^{[k]}(\alpha),\quad 0\leq k<\tau+c_{\mathrm{mult}}(A)-1,
 \qquad
 p^{[0]}=(p_1,\ldots,p_q)^{\mathsf t},\quad
 p^{[k+1]}=(\partial_z+A^{\mathsf t})p^{[k]},
\]
has rank exactly $\mu$.
Equivalently, its one-based column indices satisfy
$1\leq k<\tau+c_{\mathrm{mult}}(A)$.
The constant is uniform over $m,p$, the remainder family, and $\rho$.
In this one-point formulation with the full zero-remainder space,
no additional upper restriction on $\tau$ is needed.
\end{lemma}

\begin{proof}
If $\mu=0$, the nonzero remainder family is empty, $S=0$, the
hypothesis forces $\tau\geq0$, and the conclusions are immediate.
Suppose $\mu>0$.

\paragraph{The cyclic rank and formal lifts.}
The first dependence in the sequence $p^{[0]},p^{[1]},\ldots$
makes its rational-function span stable under
$\partial_z+A^{\mathsf t}$. If its dimension is $r$, its first $r$
columns are independent and give a scalar equation of order $r$
annihilating every remainder. At an ordinary point where these
columns have rank $r$, a solution has zero remainder precisely when
its first $r$ remainder derivatives vanish. Thus its zero-remainder
space has dimension $q-r$, so $r=\mu$. In particular
\[
 M=(p^{[0]},\ldots,p^{[\mu-1]})
\]
has rational-function rank $\mu$.

Work in a common full local formal solution extension with constant
field $\C$. The scalar cyclic equation has a $\mu$-dimensional
solution space there. The common rational kernel
of the first $\mu$ rows $(p^{[j]})^{\mathsf t}$ is an invariant
submodule of the solution connection of rank $q-\mu$: differentiating
the defining equations preserves them because the row span is stable.
Its formal solution space therefore has dimension $q-\mu$.
The remainder map from the $q$-dimensional formal solution space of $A$
has precisely this kernel and hence maps onto the scalar solution space.
The given convergent Nilsson remainders solve the scalar equation;
their formal expansions remain linearly independent, since these
expansions are convergent. Thus each has a formal lift. They can be completed
with $\rho$ independent zero-remainder solutions and $\mu-e$ further
solutions to a formal fundamental matrix $F$ for $A$.
This is the local Picard--Vessiot transfer used in
\cite[\S3.1]{Fischler2018}; it does not assert that every analytic
solution of an irregular equation has a convergent power series.

\paragraph{Orders of all maximal minors.}
Arrange the first $\rho$ columns of $F$ to have zero remainder,
and the next $e$ to give the specified remainders. Then $F^{\mathsf t}M$
has $\rho$ zero rows and a square $\mu$-row block $W$ of nonzero
remainder derivatives. Differentiation lowers generalized order by
at most $\kappa+1$; for a Nilsson remainder it lowers it by at most
one. Each term of the determinant expansion therefore gives
\[
 \ord_0\det W\geq
 S-(\mu-e)R-(\kappa+1)\binom{\mu}{2}.
\]
Sums or cancellations can only increase this lower bound.

By the determinant equation,
$\det F$ has generalized order
$c=\operatorname{res}_0\operatorname{tr}A$:
it is a nonzero constant times
$z^c\exp(Q(z^{-1}))$ times a formal unit.
For every $\mu$-element row set $I$, Cauchy--Binet and Jacobi's
complementary-minor identity give
\[
 \det M_I
 =\det\bigl((F^{-\mathsf t})_{I,J}\bigr)\det W,\qquad
 \det\bigl((F^{-\mathsf t})_{I,J}\bigr)
 =\pm\frac{\det F_{I^c,J^c}}{\det F},
 \quad J=\{\rho+1,\ldots,q\}.
\]
The complementary minor has size $\rho$ and order at least $-\rho R$.
Since $c\leq C$, every nonzero maximal minor $\Delta=\det M_I$
therefore satisfies
\begin{equation}\label{eq:mult-minor-order}
 \ord_0\Delta
 \geq S-(q-e)R-C-(\kappa+1)\binom{\mu}{2}
 \geq S-qR-C-(\kappa+1)\binom{\mu}{2}.
\end{equation}
The order on the left is the usual integer valuation of a rational
function. This argument retains all $\rho$ zero-remainder solutions.

\paragraph{Polynomial degree accounting.}
Writing $p^{[k]}=v_k/D^k$ gives
\[
 v_{k+1}=Dv_k'-kD'v_k+P^{\mathsf t}v_k,
 \qquad \deg(v_k)\leq m+kd.
\]
Thus, with $b_\mu=\binom{\mu}{2}$,
$N_I=D^{b_\mu}\Delta$ is a nonzero polynomial of degree at most
$\mu m+db_\mu$. Its order at zero is at least the right side of
\eqref{eq:mult-minor-order}, since $\ord_0D\geq0$.
Consequently
\begin{equation}\label{eq:mult-budget}
 S\leq\mu m+qR+C+(d+\kappa+1)b_\mu\leq\mu m+K.
\end{equation}
Combining this with the hypothesis gives
$\tau\geq\mu-K\geq-c_{\mathrm{mult}}(A)$.

If $\alpha\neq0$ is ordinary, minimality of $D$ gives $D(\alpha)\neq0$.
The distinct zeros at zero and $\alpha$ of $N_I$ then imply
\[
 \ord_\alpha\Delta
 \leq\deg N_I-\ord_0N_I
 \leq\mu m-S+K
 \leq\tau-\mu+K.
\]
In particular, the minimum $t$ of the orders of the nonzero maximal
minors of $M$ at $\alpha$ satisfies the same bound.

\paragraph{From a minor to derivative rank.}
Choose an analytic fundamental matrix $F_\alpha$ with
$F_\alpha(\alpha)=I_q$ and put $u=F_\alpha^{\mathsf t}p$.
Then $u^{(k)}=F_\alpha^{\mathsf t}p^{[k]}$.
The analytic exterior product
$u\wedge u'\wedge\cdots\wedge u^{(\mu-1)}$ has order exactly $t$.
Its $t$th derivative at $\alpha$ is nonzero. By Leibniz's rule it is
a sum of exterior products of vectors $u^{(j)}(\alpha)$ with
$0\leq j\leq\mu-1+t$; these vectors therefore span dimension at least
$\mu$. At $\alpha$ they equal $p^{[j]}(\alpha)$, and
\[
 \mu-1+t\leq\tau+K-1
 <\tau+c_{\mathrm{mult}}(A)-1.
\]
All larger minors vanish identically by the rational-function rank,
so the numerical rank is exactly $\mu$. This proves the stated
strict column-index convention.
\end{proof}

\paragraph{A finite computation of the local data.}
The following branches are taken in order, using exact rational
polynomial and matrix arithmetic.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $A$ is holomorphic at zero, take $R=\kappa=0$.
\item If $A$ has at most a simple pole at zero, form the rational
residue matrix $A_{-1}$. Take
\[
 \kappa=0,\qquad
 R=\left\lceil\max_i\sum_j|(A_{-1})_{ij}|\right\rceil.
\]
The leading exponents of local solutions are eigenvalues of the
residue; the displayed row norm bounds their moduli. Frobenius
expansions, including logarithms and resonances, give the claimed
lower order for every component.
\item Otherwise construct a cyclic scalar equation as follows.
Choose the first integer $b$ in $\{1,\ldots,\deg D+1\}$ with
$D(b)\neq0$. Construct a polynomial row $\ell$ of degree at most
$q-1$ such that
\[
 \ell^{[j]}(b)=e_{j+1}^{\mathsf t}\quad(0\leq j<q),\qquad
 \ell^{[j+1]}=(\ell^{[j]})'+\ell^{[j]}A.
\]
Starting with $\ell=0$, at stage $j$ add
$(z-b)^j(e_{j+1}^{\mathsf t}-\ell^{[j]}(b))/j!$.
This fixes the $j$th condition without changing the earlier ones.
The matrix $G$ with rows $\ell^{[0]},\ldots,\ell^{[q-1]}$ has
$G(b)=I_q$. Compute the rational coefficients $a_j$ in
\[
 \ell^{[q]}+\sum_{j=0}^{q-1}a_j\ell^{[j]}=0,\qquad
 L=\partial_z^q+\sum_{j=0}^{q-1}a_j\partial_z^j.
\]
For $y=\ell Y$ one has
$Y=G^{-1}(y,y',\ldots,y^{(q-1)})^{\mathsf t}$.

If $\ord_0a_j\geq j-q$ for every nonzero $a_j$, the scalar equation
is regular singular at zero. Form its monic indicial polynomial
\[
 I(X)=(X)_{\underline q}+
 \sum_{j=0}^{q-1}
       \left.(z^{q-j}a_j)\right|_{z=0}(X)_{\underline j}
 =X^q+\sum_{j<q}b_jX^j.
\]
Let
\[
 B=\left\lceil1+\max_{j<q}|b_j|\right\rceil,\qquad
 g=\max\bigl(0,\max_{i,j}(-\ord_0(G^{-1})_{ij})\bigr),
\]
omitting zero entries in the second maximum.
Cauchy's root bound and Frobenius theory give
\[
 R=B+q-1+g,\qquad \kappa=0.
\]
In particular this branch always succeeds if the original connection
is regular singular at zero, even when its displayed matrix has
higher-order poles.
\item If the scalar Fuchs test fails, use the following universal
bound. Put
\[
 d_{\rm B}=\max\bigl(\deg D,\max_{i,j}\deg P_{ij}\bigr).
\]
Let $\delta$ be the least common denominator of all rational
coefficients of $D$ and $P$, and set
\[
 H_{\rm B}=\max\left(1,\delta,
       \left\lceil\max|\text{coefficients of }D,P|\right\rceil\right),
 \qquad a=2(d_{\rm B}+1)q.
\]
An explicit safe consequence of
\cite[Remark 1.5, p.~246; \S3, pp.~252--259]{BCY} is
\begin{equation}\label{eq:mult-bcy-fallback}
 R=(2H_{\rm B})^{\,a^{\,a^{8q}}}+5(d_{\rm B}+1)q^2.
\end{equation}
Their height is the maximum of the common coefficient denominator
and the largest coefficient modulus, with the monic least common
polynomial denominator; it is not a projective height.
Their bound for the intermediate scalar exponent uses $7q$ in the
innermost exponent on p.~259, so the $8q$ in
\eqref{eq:mult-bcy-fallback} is an enlargement.
The additive term accounts for the cyclic gauge and for derivatives.
The bound controls every solution coordinate, rather than only the
scalar exponents.

If $p_0$ is the maximal pole order of the entries of $A$ at zero,
take $\kappa=\max(0,p_0-1)$. Indeed, in a formal solution block with
exponential slope $s>0$ and least component order $r$, differentiation
has leading vector order $r-s-1$, whereas multiplication by $A$
has order at least $r-p_0$. Thus $s+1\leq p_0$.
\end{enumerate}

\paragraph{Termination and verification.}
The degree, residue, order, denominator, norm, and height calculations
use only finite rational arithmetic. The ordinary point
search has at most $\deg D+1$ trials; the cyclic row construction has
exactly $q$ stages. Invertibility is certified by $G(b)=I_q$, and the
scalar equation, Fuchs inequalities, indicial polynomial, and inverse
gauge are checked by rational identities. The fallback uses a fixed
expression involving only positive integer powers and additions;
it makes no search through prospective multiplicity constants.
Thus every rational matrix input terminates.

The program \path{multiplicity/constant.py} returns the intermediate
data and \eqref{eq:explicit-c-mult}. Its cyclic-vector convention stores
the transpose of the row matrix $G$ above, and its inverse-gauge field
stores $G^{-1}$. For the universal
fallback it retains the enormous integer as an exact arithmetic
expression; this is a finite exact representation, not a floating-point
approximation. Expanding the expression into an integer also terminates
mathematically, but can be infeasible. A separate verifier checks the
certificate's rational identities and recomputes its stated bounds.
This routine supplies the multiplicity input; it does not implement
the other algebraic and analytic stages of the full selected-value
algorithm.

\paragraph{Checked baseline instances.}
In the original derivative-coordinate Bessel system
\eqref{eq:bessel-system}, the data are
$q=5$, $D=z$, $d=1$, $R=1$, $C=0$, and $\kappa=0$.
Thus the routine returns $c_{\mathrm{mult}}=26$.
For the seven-function polyexponential system of
Appendix~\ref{sec:parameters}, $D=z$, $d=1$, $R=2$, $C=\kappa=0$,
so it returns $57$ for every nonzero rational rescaling parameter.
For the constant system $\operatorname{diag}(0,1,2)$ it returns $4$.
These constants concern the specified differential systems, not the
final Diophantine measures.

A higher-pole gauge tests the necessary inverse-gauge correction:
\[
 A=\begin{pmatrix}0&z^3\\z^{-5}&-3/z\end{pmatrix},
 \qquad
 G=\operatorname{diag}(1,z^3),\qquad
 L=\partial_z^2-z^{-2}.
\]
Here the scalar indicial polynomial is $X^2-X-1$, its integer
Cauchy bound is $B=2$, the inverse-gauge pole order is $g=3$,
and $R=6$. With $d=8$, $C=\kappa=0$, the returned constant is $22$.
Omitting $g$ would be incorrect: one solution has a component of
order $(-7-\sqrt5)/2<-4$.

The recorded tests also include positive zero-remainder rank,
strict derivative-index boundaries, genuinely irregular systems,
common coefficient denominators, and rejection of altered
certificates. They test the implementation and finite symbolic
identities; the uniform theorem is established by the proof above.

\subsection{Sharper multiplicity constants}
\label{subsec:multiplicity-optimization}

The preceding routine is a deliberately coarse baseline. We now retain
the denominator's order at zero and the signed trace residue, and use
exterior powers when the local system is explicit. All constants below
satisfy the same multiplicity and strict derivative-rank interface as
Lemma~\ref{lem:effective-multiplicity-input}. The baseline implementation
and its certificates are retained for reproducible comparisons.

Put
\[
 v=\ord_0D,\qquad c_{\rm tr}=\operatorname{res}_0\operatorname{tr}A,
 \qquad h_j=\binom j2,\qquad h=h_q.
\]
Unlike $C$ in \eqref{eq:mult-degree-data}, $c_{\rm tr}$ keeps its sign.

\begin{proposition}[Retaining local orders and integer budgets]
\label{prop:optimized-multiplicity-basic}
For any certified $R,\kappa$ as above, put
\begin{equation}\label{eq:optimized-multiplicity-basic}
 K_0=dh,\qquad
 B_1=(q-1)R+c_{\rm tr}+(d+\kappa+1-v)h,
 \qquad
 c_{\rm ret}=\max\{2,1+K_0,1+\lfloor B_1\rfloor\}.
\end{equation}
Then $c_{\rm ret}$ is permissible in
Lemma~\ref{lem:effective-multiplicity-input}. It also has the following
integer-budget property: if $L$ is an integer and
\[
 L\leq S=\sum_{j=1}^e\ord_0R_p(Y_j),
\]
then
\begin{equation}\label{eq:optimized-integer-budget}
 L\leq m\mu+c_{\rm ret}-1.
\end{equation}
\end{proposition}

\begin{proof}
For $e\geq1$, retain the first inequality of
\eqref{eq:mult-minor-order}, the exact trace residue, and the order
$vh_\mu$ of $D^{h_\mu}$. Every nonzero polynomial numerator
$N_I=D^{h_\mu}\Delta_I$ then satisfies
\[
 \ord_0N_I\geq
 S-(q-e)R-c_{\rm tr}-(\kappa+1-v)h_\mu,\qquad
 \deg N_I\leq\mu m+dh_\mu.
\]
The coefficient $d+\kappa+1-v$ is nonnegative, since
$d\geq\deg D-1\geq v-1$. Therefore
\[
 S\leq\mu m+B_1,\qquad
 t\leq\mu m-S+B_1,
\]
where $t$ is the minimum ordinary-point order of the nonzero maximal
minors. The quantities $L-\mu m$, $\mu-\tau$, and
$t-\tau+\mu$ to which this is applied are integers. Thus their upper
bound $B_1$ can be replaced by $\lfloor B_1\rfloor$.
The exterior-product argument in the preceding lemma gives the same
strict derivative cutoff.

If $e=0$, then $S=0$ and the hypothesis of that lemma gives
$\tau\geq(m+1)\mu$. The raw numerator-degree bound gives
$t\leq\mu m+dh_\mu$, so the required derivative index is at most
$\mu-1+t\leq\tau-1+K_0$. This explains the separate $K_0$ term,
which also makes \eqref{eq:optimized-integer-budget} immediate for
the empty family. The case $\mu=0$ is as before.
\end{proof}

The floor in this proposition concerns an \emph{integer lower bound}
on the sum of orders. It does not assert $S\leq m\mu+c_{\rm ret}-1$
when $S$ is nonintegral. This distinction matters in the spectral
optimization below and in the improved quantitative rank argument.

\paragraph{Improved regular-singular local data.}
For the cyclic scalar equation of the previous subsection, let
$\underline\lambda$ be a certified rational lower bound for the real
parts of all roots of its indicial polynomial. Set
\[
 H=G^{-1}\operatorname{diag}(1,z^{-1},\ldots,z^{-(q-1)}),
 \qquad
 u_H=\min_{H_{ij}\neq0}\ord_0H_{ij}.
\]
Then a permissible bound is
\begin{equation}\label{eq:optimized-local-R}
 R_{\rm wt}=
 \max\{0,\lceil-\underline\lambda-u_H\rceil\},
 \qquad \kappa=0.
\end{equation}
Indeed, the coordinates of
$(y,zy',\ldots,z^{q-1}y^{(q-1)})^{\mathsf t}$ all have order at
least $\underline\lambda$, including logarithmic terms; multiplication
by $H$ proves the assertion. This keeps the actual column powers
instead of charging the largest inverse-gauge pole and $q-1$
derivatives separately. One may take the smaller of this bound and
the preceding certified bound.

\begin{proposition}[A spectral bound at a simple pole]
\label{prop:optimized-multiplicity-spectral}
Suppose that $A$ has at most a simple pole at zero, and that zero is
not ordinary. Let $\lambda_1,\ldots,\lambda_q$ be the residue
eigenvalues, with multiplicities, and put
\[
 V=\sum_{i=1}^q\max(0,\Re\lambda_i).
\]
For any rational upper bound $\overline V\geq V$, the constant
\begin{equation}\label{eq:optimized-multiplicity-spectral}
 c_{\rm sp}=
 \max\{2,\,1+dh+\lfloor\overline V\rfloor\}
\end{equation}
satisfies both the interface of
Lemma~\ref{lem:effective-multiplicity-input} and the integer-budget
property \eqref{eq:optimized-integer-budget}.
\end{proposition}

\begin{proof}
Order the real parts of the residue eigenvalues decreasingly, and
write $\sigma_e$ for the sum of the first $e$, with $\sigma_0=0$.
The $e$th exterior power of the dual system has residue eigenvalues
equal to the negatives of the $e$-term sums. Its formal solution
coordinates consequently have order at least $-\sigma_e$.
This follows directly by comparing the lowest power and highest
logarithmic term in a Frobenius expansion: its leading coefficient
is an eigenvector of the residue.

Here is the determinant argument that avoids charging every
solution coordinate separately. Take an adapted fundamental matrix
$F$ as in the preceding proof and let $X$ consist of the $e$ columns
of $F^{-\mathsf t}$ dual to the selected remainder solutions.
The columns of $X$ lie in the $\mu$-dimensional span of the recursion
columns. If $r_j$ is the column of selected remainder derivatives of
order $j$, write
\[
 p^{[j]}=Xr_j+z_j.
\]
The vectors $z_j$ lie in a space of dimension $\mu-e$. Expanding
the $\mu$-fold exterior product therefore leaves exactly $e$ factors
from $X$. Replacing the other $z_j$ by $p^{[j]}$ changes nothing,
because the extra terms would contain more than $e$ factors from $X$.
Every maximal minor is thus a sum of products of:
an $e$-remainder derivative determinant, an $e$-minor of $X$, and
a minor of the remaining recursion columns.

For a simple pole, $\ord_0p^{[j]}\geq-j$. In a term indexed by
$J\subseteq\{0,\ldots,\mu-1\}$ of size $e$, the three order losses
are at most
\[
 \sum_{j\in J}j,\qquad \sigma_e,\qquad
 \sum_{j\notin J}j.
\]
It follows that
\[
 \ord_0\Delta_I\geq S-h_\mu-\sigma_e.
\]
Since $v=1$, multiplication by $D^{h_\mu}$ cancels the $h_\mu$
loss exactly. Comparing with the numerator degree gives
\[
 S\leq\mu m+dh_\mu+\sigma_e,\qquad
 t\leq\mu m-S+dh_\mu+\sigma_e.
\]
Use $\sigma_e\leq V\leq\overline V$ and $h_\mu\leq h$.
The same integer rounding and exterior-product argument finish the
proof. The empty family is covered by $\sigma_0=0$ and the raw
degree bound.
\end{proof}

\paragraph{Exact spectral certificates.}
Rational isolating intervals and rectangles for the characteristic
polynomial give rational lower and upper bounds on each real part.
A fixed positive enclosure width suffices: sum the positive parts
of the upper endpoints, with multiplicities, to obtain $\overline V$.
There is no need to decide whether the true sum is an integer.
Rational roots can be recorded exactly. The floor is taken
\emph{after} summing: for residues $3/5,7/10,4/5$ the sum is
$21/10$, and the permissible spectral output is $3$. Flooring
the three residues separately would incorrectly give $2$.
For $p=(1,1,1)^{\mathsf t}$, $m=0$, and the three power remainders,
$S=21/10$, $\mu=3$, and $\tau=1$; three derivative columns are needed.

\paragraph{Diagonal and scalar irregular systems.}
If $A$ is diagonal, its formal fundamental matrix is diagonal with
entries $z^{a_i}\exp(Q_i(z^{-1}))$ times formal units, where
$a_i=\operatorname{res}_0A_{ii}$. Thus
$R=\max(0,\lceil-\min_i a_i\rceil)$ is a direct local bound,
even at an irregular singularity. No BCY bound is required for this
case. More precisely, if $v\geq1$, the same exterior expansion gives
the real budget
\[
 dh_\mu+\sigma_e-(v-1)h_e,
\]
where $\sigma_e$ is the sum of the $e$ largest diagonal residues.
Indeed the remaining recursion columns now have order at least
$-vj$, while the selected Nilsson derivatives lose only $j$.
The largest loss occurs when their $e$ indices are $0,\ldots,e-1$.
Let $r_0^{\rm diag}$ be the number of diagonal entries with pole order
at most one. Formal terms with different exponential principal parts
are independent, and cancellation within one nonzero exponential
part can only remove that part. Thus the Nilsson remainder space is
contained in the span of the $r_0^{\rm diag}$ regular coordinate
remainders, and $e\leq r_0^{\rm diag}$. Consequently a valid diagonal
constant is
\[
 \max\left\{2,\,
 1+dh+\left\lfloor
       \max_{0\leq e\leq r_0^{\rm diag}}
            \bigl(\sigma_e-(v-1)h_e\bigr)
                   \right\rfloor\right\}.
\]

For a scalar system with a pole of order at least two, the
nonzero exponential principal part prevents every nonzero polynomial
remainder from being Nilsson at zero. Only the empty family is
possible, so $c_{\mathrm{mult}}=2$ suffices. For a scalar system with
pole order at most one, the output
\[
 c_{\mathrm{mult}}=\max\{2,\,1+\lfloor\operatorname{res}_0A\rfloor\}
\]
is optimal under the convention $c_{\mathrm{mult}}\geq2$.
For necessity, if $n=\lfloor\operatorname{res}_0A\rfloor\geq1$,
take $p=(z-\alpha)^{n-1}$ at an ordinary nonzero point and $\tau=0$.
The remainder order at zero is at least $n=m+1$, while the first
nonzero recursion column at $\alpha$ has zero-based index $n-1$.
The strict cutoff forces $c_{\mathrm{mult}}\geq n+1$.

\paragraph{Selection and audit scope.}
Every displayed candidate is separately certified. Taking their
minimum, including the baseline candidate, preserves both conclusions
and the integer-budget property. Denote the selected integer by
$c_{\mathrm{mult}}^{\rm opt}(A)$.
The implementation \path{multiplicity/optimized.py} records the
candidate data and the chosen bound; it retains exact arithmetic
expressions for a genuinely irregular non-diagonal fallback.
The checks in \path{multiplicity/optimization_tests.py} include the
fractional spectral rounding example, positive and negative scalar
residues, complex residue eigenvalues, hidden regular singularities,
and rejection of altered certificates.

For the derivative-coordinate Bessel system, the residue spectrum
is $0,0,0,-1,-1$, so $V=0$, $d=1$, and the output decreases from
$26$ to $11$. For the seven-function polyexponential packet the
residue is nilpotent, and the output decreases from $57$ to $22$,
uniformly for nonzero rational $T$. The two triangular higher-pole
fixtures decrease from $9,12$ to $2,3$, and the inverse-gauge fixture
decreases from $22$ to $9$. The constant system
$\operatorname{diag}(0,1,2)$ remains at $4$; that value is optimal,
as the remainders $1,e^z-1,(e^z-1)^2$ with $p=(1,1,1)^{\mathsf t}$
and $m=\tau=0$ require three columns.

\subsection{Effective constants for a computed module}

Fix a degree $D$ and a computed rational maximal-slope module $N$ in the
CFR construction.  Write
\[
 r=\operatorname{rank}_{\Q[z]}(N/\T),\qquad e=e(N),
 \qquad s=\operatorname{rank}_{\Q[z]}(\W/\T).
\]
Choose polynomial representatives $\mathcal C_1,\ldots,\mathcal C_r$ of a free quotient
basis.  Let $B\in\operatorname{Mat}_r(\Q[z])$ be the matrix giving the
associated system $y'=z^{-i_0}By$.  Saturation and polynomial module
linear algebra compute these data.  We use the notation $\beta_\kappa$
and $Y_c=\sum_{\kappa=0}^n\theta_\kappa\beta_\kappa$ of the
construction.  The numbers
\[
 m_{\kappa i}=\beta_\kappa(\mathcal C_i)(1)
\]
are rational and explicitly known.

\begin{proposition}[All constants in the forms interface are effective]
\label{prop:effective-analytic-constants}
For the computed module $N$, one can compute integers
\[
 c_1\geq 2,\quad c_2\geq 0,\qquad
 d_B,d_\beta,C_0,C_1,A_1,A_2\geq 1,
\]
and a rational number $0<r_0\leq 1/2$ with the properties required in
Proposition~\ref{prop:effective-forms-interface}.  Their computation uses
the effective multiplicity input of
Lemma~\ref{lem:effective-multiplicity-input}, the specified $E$-function
arithmetic bounds, exact finite algebraic operations, and terminating
certified approximations of known nonzero $E$-values.
\end{proposition}

\begin{proof}
We detail each possible source of ineffectivity.

\paragraph{The multiplicity constant.}
Set $c_1=c_{\mathrm{mult}}^{\rm opt}(z^{-i_0}B)$ using
Subsection~\ref{subsec:multiplicity-optimization}. This satisfies
Lemma~\ref{lem:effective-multiplicity-input} and its stronger
integer-budget interface. It is computed once from
the fixed ambient module, before choosing $M$ or the auxiliary vector.
Taking $m=M-1$ in that lemma and converting its derivative index $k$ to
the zero-based index $k-1$ gives precisely the consequences
\eqref{eq:structural-A2-first}--\eqref{eq:structural-A2-second}.
The rank conclusion allows $\rho>0$ and is $r-\rho$. No system depending
on the generated submodule $N_P$ enters this computation. Formula
\eqref{eq:explicit-c-mult}, its certified refinements, and the local-data
routine replace the earlier
invocation of an unspecified implementation of
\cite[Theorem A and Remark 1]{FRapprox}.

\paragraph{The reduction matrix and its minor.}
Use the quotient coordinates of \cite[Lemma~5.1]{CFR} to form
\[
 \Psi_{i b}(z)=\chi_b(\mathcal C_i)(z),\qquad
 \chi_b(P)=x_b(P_0)+
 \sum_{i=1}^n\sum_{\ell=0}^m
 f_\ell(z)x_b(t^{(i)}_\ell P_i).
\]
The $x_b$ are explicitly computed polynomial quotient coordinates.  Thus
the entries of $\Psi$ are rational polynomial combinations of the
$f_\ell$, with effective arithmetic bounds.  Their rank at $1$ is $e$.
Exact value-relation computations select sets of rows $I$ and columns
$J$, both of size $e$, such that
\[
 \delta_0(z)=\det\Psi_{I,J}(z),\qquad \delta_0(1)\ne 0.
\]
Put $E_{ij}=\Psi_{i,J(j)}$ and let $\alpha_{js}$ be the entries of
$\operatorname{adj}\Psi_{I,J}$.  All these are explicitly specified
rational $E$-functions with computable arithmetic bounds.  The identity
\begin{equation}
\label{eq:effective-reduction}
 \delta_0(z)Y(P)(z)=
 \sum_{j=1}^e\psi_j(z)
 \sum_{s'=1}^e\alpha_{js'}(z)Y(\mathcal C_{I(s')})(z),
 \qquad
 \psi_j=\sum_{i=1}^r p_i E_{ij},
\end{equation}
holds for every $Y\in\mathcal F$ and $P=\sum_i p_i\mathcal C_i$.  This is the
rank reduction of \cite[Proposition~5.4]{CFR}.  Its effective ingredients
are $\Psi$, the nonzero minor, and its adjugate; a transcendental basis
of $\mathcal F$ is not an input to their computation.

\paragraph{Orders at zero.}
Compute an integer $\mu\leq 0$ which is a lower bound for the generalized
orders of every entry of $\varphi$ at zero.  For completeness, this can
be done without computing local connection constants.  Apply a cyclic
vector construction to the rational dual system, obtaining a scalar
equation and the rational inverse gauge expressing every coordinate as
a combination of its first $m+1$ derivatives.  This scalar equation is
regular singular at zero.  Its indicial polynomial gives an effective
lower bound $\mu_0$ for the real parts of all exponents; a Cauchy bound
for its roots suffices.  If the inverse gauge is $(q_{ij})$, the integer
\[
 \min\left(0,\mu_0-m+
       \min_{q_{ij}\ne 0}\operatorname{ord}_0 q_{ij}\right)
\]
is a permissible $\mu$, after rounding downward when necessary.
The Frobenius description at a regular singular point justifies this
bound, including logarithmic terms.

Compute $a=\operatorname{ord}_0\delta_0$ by expanding its rational Taylor
series until a nonzero coefficient appears.  This process terminates
because $\delta_0(1)\ne 0$.  Every $\mathcal C_i$ is polynomial in $z$ and has
degree at most $D$ in the adjoint variables.  Thus every $Y(\mathcal C_i)$,
$Y\in\mathcal F$, has generalized order at least $D\mu$.  Since the
$\alpha_{js'}$ are entire, \eqref{eq:effective-reduction} proves
\[
 \operatorname{ord}_0Y(P)\geq K-c_2,
 \qquad c_2=a-D\mu\geq 0,
\]
whenever every $\psi_j$ vanishes to order at least $K$.

\paragraph{An explicit nonvanishing disk.}
Let $C_\delta\geq 1$ be an integer growth bound for the divided-power
coefficients of $\delta_0$. At $1$, truncation through degree $N$ has error
at most
\[
 2\frac{C_\delta^{N+2}}{(N+1)!}
 \quad\hbox{if }N+2\geq 2C_\delta.
\]
Increasing $N$ eventually gives a positive rational number $\ell_0$ with
$|\delta_0(1)|\geq\ell_0$.  Indeed, $\delta_0(1)$ is known to be nonzero.
On $|z-1|\leq 1/2$ one has
\[
 |\delta_0'(z)|\leq
 C_\delta^2\exp(3C_\delta/2)
 \leq B_\delta,
 \qquad
 B_\delta=C_\delta^2 3^{\lceil 3C_\delta/2\rceil}.
\]
Take
\begin{equation}
\label{eq:effective-radius}
 r_0=\min\left(\frac12,\frac{\ell_0}{2B_\delta}\right).
\end{equation}
Integration along straight segments gives
$|\delta_0(z)|\geq\ell_0/2$ on this closed disk.

\paragraph{Analytic norms at one.}
An explicit rational upper bound for
$\|z^{-i_0}S_0(z)\|_\infty$ on $|z-1|\leq 1/2$ follows by using
$|z|\leq 3/2$ and $|z|^{-1}\leq 2$ in its finitely many coefficients.
The integral equation for the normalized matrix $\varphi$ then bounds
its norm by the exponential of this upper bound.  Replacing each
exponential by an appropriate integer power of $3$ gives rational upper
bounds.  Polynomial evaluation now gives an integer $B_C\geq 1$ with
\[
 |\beta_\kappa(\mathcal C_i)(z)|\leq B_C
 \quad(0\leq\kappa\leq n,\ 1\leq i\leq r,
             \ |z-1|\leq r_0).
\]
The arithmetic bounds on $f_\ell$ give rational upper bounds for the
$|\theta_\kappa|$, so we likewise obtain $B_Y\geq 1$ with
$|Y_c(\mathcal C_i)(z)|\leq B_Y$.  From the effective $E$-bounds for the
adjugate entries obtain $B_\alpha\geq 1$ with
$|\alpha_{js'}(z)|\leq B_\alpha$ on the same disk.

Choose one integer $C\geq 1$ which is a growth bound and a simultaneous
common-denominator bound for all $E_{ij}$.  Define
\[
 C_0=(4C^2)^{r^2},\qquad C_1=4C,
\]
and take integer upper bounds
\begin{equation}
\label{eq:explicit-A-constants}
 A_1\geq 9rB_C,
 \qquad
 A_2\geq \frac{2e^2}{\ell_0}B_\alpha B_Y rC\,3^{4C}.
\end{equation}
To verify these choices, put
$p_i=\sum_{\nu<M}\pi_{i,\nu}z^\nu/\nu!$ with
$|\pi_{i,\nu}|\leq U$.  For $|z|\leq 2$,
$|p_i(z)|\leq U\exp(2)<9U$.  Also the elementary tail estimate used in
\cite[Lemma~5.5]{CFR} gives
\[
 |\psi_j(z)|\leq rMUC\frac{(4C)^K}{K!}\exp(4C)
 \quad (|z|\leq 2)
\]
when its first $K$ coefficients vanish.  Applying
\eqref{eq:effective-reduction}, \eqref{eq:effective-radius}, and
\eqref{eq:explicit-A-constants} yields
\[
 |\beta_\kappa(P)(z)|\leq A_1U,
 \qquad
 |Y_c(P)(z)|\leq A_2MU\frac{C_1^K}{K!}
 \quad(|z-1|\leq r_0).
\]
Cauchy's derivative estimates give the required factors
$k!r_0^{-k}$.

\paragraph{Denominators and the auxiliary polynomial.}
Take $d_B$ to clear the coefficients of $B$ and $d_\beta$ to clear the
finitely many $m_{\kappa i}$.  Both are exact rational computations.
For integers $M,K,Q\geq 1$ satisfying
\begin{equation}
\label{eq:effective-siegel-condition}
 eKQ+eM\leq rMQ,
\end{equation}
the finite integer linear system imposing the $eK$ vanishing conditions
has a nonzero solution with $|\pi_{i,\nu}|\leq C_0^{MQ}$, by the
explicit Siegel estimate of \cite[Lemma~5.5]{CFR}.  Such a solution can
be found by finite enumeration within this bound, or by integer linear
algebra.  Its existence and the algorithm require no independence
assumption on the equations of this linear system.  The common
denominator
\[
 D_{k_0}=(M-1)!\,d_B^{k_0}d_\beta
\]
makes all the derivative forms integral.  These are precisely the
constants and operations used by the forms interface.
\end{proof}

\subsection{An a priori parameter threshold}

The sharper forms interface removes the auxiliary rank $s$ from this
calculation. We also retain the actual slope $r/e$, separate the height
and error constants, and use their available exponent margins exactly.

\begin{proposition}[Explicit numerical threshold]
\label{prop:explicit-parameter-threshold}
Let $n,r,e\geq1$ and let the constants in
Proposition~\ref{prop:effective-analytic-constants} be fixed. Suppose
$0<\delta\leq1/2$ is rational and $r/e\geq n+1-\delta$.
Put $\lambda=r/e$ and $c=ec_2+c_1$. Choose a positive integer $Q$
for which both rational margins below are positive:
\begin{align*}
 \alpha&=\lambda-\frac1Q,&
 t&=\frac eQ+\frac\delta8,&
 \nu&=\alpha-\frac\delta8,\\
 \sigma_H&=\delta-t,&
 \sigma_E&=\nu-1-t-n+2\delta.
\end{align*}
The choice $Q=\lceil2(e+1)/\delta\rceil$ always works, but other
admissible integers may give smaller thresholds. Let $v$ be the
positive denominator of $\alpha$ in lowest terms and put $f=1-1/v$.
Define $R_B=d_B/r_0$ and
\begin{align*}
 G_H&=d_\beta A_1R_BC_0^Q,&
 G_E&=d_\beta A_2R_BC_0^Q(3C_1)^r.
\end{align*}
Put
\[
 M_{\mathrm{lin}}=\max\left\{
 2,\ \left\lceil\frac{c_1+c_2-n}{\alpha-n}\right\rceil,\
 \left\lceil\frac{8(c-1+ef)}\delta\right\rceil\right\}.
\]
The denominator $\alpha-n$ is positive. Set
\begin{equation}\label{eq:explicit-M-one}
 M_1=\min\{M\in\mathbb Z:\ M\geq M_{\mathrm{lin}},\quad
                  M^{\sigma_H}\geq G_H,\quad
                  M^{\sigma_E}\geq G_E\}.
\end{equation}
This integer is computable by monotone doubling and bisection with
exact rational comparisons.
For every integer $M\geq M_1$, set
\[
 K=\lfloor\alpha M\rfloor,\qquad k_0=Mr-eK+c-1.
\]
Then $K\geq1$, \eqref{eq:effective-siegel-condition} holds, and
$K\geq n(M-1)+c_2+c_1$, as required by
Proposition~\ref{prop:effective-forms-interface}. The quantities
\begin{align*}
 \mathcal H&=(M-1)!d_B^{k_0}d_\beta k_0!
             A_1C_0^{MQ}r_0^{-k_0},\\
 \mathcal E&=(M-1)!d_B^{k_0}d_\beta k_0!
             A_2MC_0^{MQ}\frac{C_1^K}{K!}r_0^{-k_0}
\end{align*}
satisfy
\begin{equation}\label{eq:normalized-effective-forms}
 \mathcal H\leq(M^M)^{1+\delta},\qquad
 \mathcal E\leq(M^M)^{-(n-2\delta)}.
\end{equation}
\end{proposition}

\begin{proof}
Positivity of the margins implies $0<t<\delta\leq1/2$ and
$\nu=n+1+t-2\delta+\sigma_E>n\geq1$, hence $\alpha>n$.
For the asserted canonical choice of $Q$, direct substitution gives
$\sigma_H\geq3\delta/8$ and $\sigma_E\geq\delta/4$.

For every integer $M$, the fractional part $f_M=\{\alpha M\}$ satisfies
$0\leq f_M\leq f$. Consequently,
\[
 K=\alpha M-f_M,\qquad k_0=\frac eQ M+ef_M+c-1.
\]
The last term defining $M_{\mathrm{lin}}$ yields
\[
 k_0\leq tM<M,\qquad K\geq\nu M\geq M,
\]
because $c-1+ef\geq f$. Also $K\leq rM$, and its defining upper
bound gives the Siegel condition exactly. For the rank condition use
\[
 K-n(M-1)=\lfloor(\alpha-n)M\rfloor+n.
\]
Since $c_1+c_2-n$ is an integer, the middle term defining
$M_{\mathrm{lin}}$ ensures $K\geq n(M-1)+c_1+c_2$.

Using $(M-1)!\leq M^M$, $k_0!\leq M^{k_0}$, $k_0<M$,
and the definition of $G_H$, we obtain
\[
 \mathcal H\leq(M^M)^{1+t}G_H^M.
\]
For the error use $M(M-1)!=M!\leq M^M$,
$K!\geq(K/\exp(1))^K$, $\exp(1)<3$,
$K\geq\nu M\geq M$, and $K\leq rM$.
They give
\[
 \mathcal E\leq(M^M)^{1+t-\nu}G_E^M.
\]
The comparisons defining $M_1$ remain true for every later $M$ and imply
\[
 G_H^M\leq(M^M)^{\sigma_H},\qquad
 G_E^M\leq(M^M)^{\sigma_E}.
\]
The identities $1+t+\sigma_H=1+\delta$ and
$1+t-\nu+\sigma_E=-n+2\delta$ prove
\eqref{eq:normalized-effective-forms}.

For effectiveness, if $\sigma=u/v>0$ and $G=a/b>0$ are in lowest
terms, $M^\sigma\geq G$ is equivalent to the integer comparison
$M^u b^v\geq a^v$. Both predicates are increasing in $M$ and
eventually true, proving termination of doubling and bisection.
\end{proof}

The earlier bound used $Q=2es+\lceil2(e+1)/\delta\rceil$ and a common
factor $G^{\lceil8/\delta\rceil}$. Formula~\eqref{eq:explicit-M-one}
removes the $s$-dependent restriction and spends each available exponent
margin separately. A finite list of admissible $Q$ can be checked and
the smallest certified threshold retained. This is optimization within
the proved inequalities, not a claim of a globally optimal constant.

\subsection{A rational constant valid at every height}

\begin{proposition}[Effective determinant endgame]
\label{prop:effective-endgame}
Let $d=n+1\geq2$, let $\theta=(1,\theta_1,\ldots,\theta_n)$, and let
$\delta,\varepsilon>0$ be rational with
\begin{equation}\label{eq:effective-delta-conditions}
 0<\delta<\frac{\varepsilon}{n+d(n+\varepsilon)}.
\end{equation}
Suppose that for every integer $M\geq M_1$ there are integer vectors
spanning $\Q^d$, with coordinate magnitudes at most
$(M^M)^{1+\delta}$ and their scalar products with $\theta$ of magnitude
at most $(M^M)^{-(n-2\delta)}$.

Put $a=1-d\delta>0$ and $b=(1+\delta)n$.
Choose a rational $\eta>0$ with
$\gamma=(1+\eta)b/a\leq n+\varepsilon$; such a choice exists by
\eqref{eq:effective-delta-conditions}, for example
$\eta=((n+\varepsilon)a/b-1)/2$.
Let $J_\eta$ be the least integer $J\geq3$ such that
\[
 J^J\leq\bigl((J-1)^{J-1}\bigr)^{1+\eta}.
\]
Define the integer cofactor bound
\[
 J_n=\min\left\{n!,\quad
  2^{n-1}\left\lfloor\frac{\sqrt{n^n}}{2^{n-1}}\right\rfloor
       \right\},
\]
which is positive for $n\geq1$, and put
\[
 M_*=\max\{M_1,2,J_\eta-1\},\qquad D_0=J_n,\qquad D_1=nJ_n.
\]
Define the positive rational number
\begin{equation}\label{eq:explicit-global-constant}
 c_{\mathrm{eff}}=
 \min\left\{
 \frac{1}{2D_0\,M_*^{\lceil M_*b\rceil}},\quad
 \frac{1}{2D_0(2D_1)^{\lceil\gamma\rceil}}
 \right\}.
\end{equation}
Then for every nonzero $h\in\Z^d$, with
$H=\max_i|h_i|\geq1$,
\[
 |h\cdot\theta|\geq c_{\mathrm{eff}}H^{-(n+\varepsilon)}.
\]
\end{proposition}

\begin{proof}
The function
$g(x)=x\log x/((x-1)\log(x-1))$ is strictly decreasing for $x>2$
and tends to $1$. Indeed, the logarithmic derivative of $x\log x$ is
$\psi(x)=1/x+1/(x\log x)$, which is strictly decreasing for $x>1$,
so $(\log g)'(x)=\psi(x)-\psi(x-1)<0$.
Thus $J_\eta$ exists, its defining predicate is increasing in $J$, and
it can be found by doubling and bisection. For $\eta=u/v$ the predicate
is the exact integer comparison
$J^{vJ}\leq(J-1)^{(u+v)(J-1)}$.
Consequently, for every integer $M>M_*$,
\begin{equation}\label{eq:effective-step-growth}
 M^M\leq\big((M-1)^{M-1}\big)^{1+\eta}.
\end{equation}

Fix $h\ne0$ and put $\Lambda=h\cdot\theta$. Choose the least integer
$M\geq M_*$ with
\begin{equation}\label{eq:effective-least-parameter}
 D_1H(M^M)^{-a}\leq\frac12.
\end{equation}
Such an integer exists because $a>0$. Write $L=M^M$. Since the
available integer form vectors span $\Q^d$, choose $n$ of them so
that, together with $h$, they form an integer matrix of nonzero
determinant. Its determinant has magnitude at least $1$.
Replace its zeroth column by the scalar products of its rows with
$\theta$; this preserves the determinant because $\theta_0=1$.
For a real $n\times n$ matrix with entries in $[-1,1]$, the maximum
absolute determinant is attained at a matrix with entries in
$\{-1,1\}$, by maximizing one affine coordinate at a time. Such a
vertex determinant is divisible by $2^{n-1}$: subtract its first row
from the other rows and factor out $2$ from each. Hadamard's bound and
the elementary permutation bound therefore bound every normalized
minor by $J_n$. Expansion in the replaced column has one term
involving $\Lambda$, whose cofactor is bounded by $J_nL^b$. Each
of the other $n$ terms has magnitude at most $J_nH L^{-a}$. Hence
\[
 1\leq D_0|\Lambda|L^b+D_1HL^{-a}.
\]
By \eqref{eq:effective-least-parameter},
\begin{equation}\label{eq:effective-determinant-lower}
 |\Lambda|\geq\frac{1}{2D_0L^b}.
\end{equation}

If $M=M_*$, this lower bound is at least the first quantity in
\eqref{eq:explicit-global-constant}, because
$L^b=M_*^{M_*b}\leq M_*^{\lceil M_*b\rceil}$.
Since $H^{-(n+\varepsilon)}\leq1$, this proves the required estimate
in this case without examining individual small heights.

If $M>M_*$, minimality in \eqref{eq:effective-least-parameter} gives
\[
 \big((M-1)^{M-1}\big)^a<2D_1H.
\]
Using \eqref{eq:effective-step-growth}, we obtain
$L^b<(2D_1H)^\gamma$. Consequently,
\[
 |\Lambda|\geq\frac{H^{-\gamma}}{2D_0(2D_1)^\gamma}
 \geq\frac{H^{-(n+\varepsilon)}}{2D_0(2D_1)^{\lceil\gamma\rceil}},
\]
where the last step uses the choice of $\eta$. This proves the result
at every height.
\end{proof}

The two slack parameters have different roles: $\delta$ normalizes the
auxiliary forms, while $\eta$ controls the spacing of $M^M$. Keeping
them separate replaces the former condition
$n(1+\delta)^2\leq(n+\varepsilon)(1-d\delta)$ by the larger open range
\eqref{eq:effective-delta-conditions}. The ceiling in
\eqref{eq:explicit-global-constant} is applied to $M_*b$ as a whole;
rounding $b$ first would unnecessarily enlarge the exponent by an
amount proportional to $M_*$. The constants $D_0,D_1$ also retain the
separate cofactor counts and the determinant bound on the real cube.

\subsection{Assembly of the quantitative conclusion}

For $n\geq1$, a convenient rational interior choice is
\[
 \delta=\frac{\varepsilon}{2\bigl(n+(n+1)(n+\varepsilon)\bigr)}.
\]
It satisfies $0<\delta\leq1/2$ and
\eqref{eq:effective-delta-conditions}. Select the degree with the
slow-growth tolerance $\delta/n$ and compute the rational maximal-slope
module by the preceding structural and algebraic results. Its slope
satisfies
\[
 \frac re\geq n+1-\delta>n.
\]
Proposition~\ref{prop:effective-forms-interface} therefore supplies
full target rank. Proposition~\ref{prop:effective-analytic-constants}
computes all its constants;
Proposition~\ref{prop:explicit-parameter-threshold} supplies $M_1$; and
Proposition~\ref{prop:effective-endgame} returns the rational number
$c_{\mathrm{eff}}$.

All searches appearing in this calculation have a stated termination
reason. The search in the homogeneous degree terminates by the
slow-growth lemma; the bounded constructible-set computations terminate
by effective algebraic elimination; the first nonzero Taylor coefficient
of $\delta_0$ and a positive numerical lower bound for $|\delta_0(1)|$
are found because this chosen minor is known to be nonzero. The remaining
searches are monotone rational-power comparisons with positive margins.
In particular, there is no ineffective appeal to a minimum over unknown
exceptional heights. For $n=0$, one simply returns $c_{\mathrm{eff}}=1$.

This is a proof of effectivity in the specified input model, not a
complexity bound or an assertion that every algorithm is practical.
The structural arguments and algorithmic refinements in this manuscript
are separate from the formal verification described in \cite{CFR}.

\section{Completion of the algorithm and consequences}
\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The case $n=0$ has $c=1$. Assume $n\ge1$. Choose
\[
 \delta=\frac{\varepsilon}{2\bigl(n+(n+1)(n+\varepsilon)\bigr)}.
\]
Then $0<\delta<\min(1/2,1/(n+1))$ and
$n(1+\delta)/(1-(n+1)\delta)<n+\varepsilon$.
The independent step margin in
Proposition~\ref{prop:effective-endgame} preserves the desired exponent.

Construct the desingularized system and its certified arithmetic bounds.
For $D=2,3,\ldots$, compute the two orbit modules and their ranks by the
bounded-chart annihilator algorithm. Stop when
$\mathsf h(D-1)/\mathsf h(D)\ge1-\delta/n$. This decidable search terminates by
\eqref{eq:hilbert-ratio}. The ambient slope in
\eqref{eq:ambient-slope} is at least $n+1-\delta>n$.

Compute the largest maximal-slope module over $\Qbar(z)$ by the finite
rank-stratum algorithm, and descend its unique normalized graph to
$\Q(z)$. Saturate in $M_D$ and compute a rational polynomial basis.
Its slope $r/e$ is at least the ambient slope. The structural rank
propositions apply to this fixed rational module; they do not require
the obstruction rank to be zero.

Compute the auxiliary $E$-functions, the nonzero minor, its certified
lower bound, a suitable disc, and all arithmetic and analytic constants
as in Proposition~\ref{prop:effective-analytic-constants}.
Proposition~\ref{prop:explicit-parameter-threshold} gives a computable
integer threshold beyond which the integer forms span $\Q^{n+1}$ and
have the required height and error bounds.
Proposition~\ref{prop:effective-endgame} then returns a positive rational
$c$ valid for every height. All searches in this sequence have decidable
tests and a separately established termination argument. Finally choose
an integer $B$ with $2^{-B}\le c$ if a dyadic output is desired.
\end{proof}

\begin{corollary}[Effective polynomial measures]
\label{cor:polynomial}
Let $g_1,\ldots,g_s$ have certified strict rational $E$-data, and fix
integers $d\ge0$ and rational $\varepsilon>0$. Let $t$ be the dimension
over $\Q$ of the values at $1$ of monomials in the $g_i$ of total degree
at most $d$. An algorithm computes $t$ and a positive rational $c$ such
that every $P\in\Z[X_1,\ldots,X_s]$ of degree at most $d$ with
$P(g_1(1),\ldots,g_s(1))\ne0$ satisfies
\[
 |P(g_1(1),\ldots,g_s(1))|\ge c H(P)^{-(t-1)-\varepsilon}.
\]
\end{corollary}
\begin{proof}
Products of the input functions have computable equations and certified
arithmetic bounds. Compute the rational linear relations among the
finite list of monomial values and select a basis containing $1$.
Express every monomial in this basis with rational coefficients, and
clear a fixed common denominator $q$. The resulting integer coefficient
vector $h(P)$ is nonzero exactly when $P(g(1))\ne0$, and its height is
at most $B H(P)$ for an explicitly computed integer $B\ge1$.
Apply Theorem~\ref{thm:main} to the $t$ basis values and divide by $q$.
A rational weakening of the resulting constant is effective. The case
$t=1$ is simply a fixed common-denominator lower bound.
\end{proof}

\paragraph{Coverage and input assumptions.}
Corollary~\ref{cor:polynomial} gives effective forms of
\cite[Theorem~2 and Corollaries~6--7]{CFR}: take $d=1$ for dependent
linear forms and $s=1$ for the univariate statement. For transcendental
$g_1(1)$ the powers through degree $d$ have rank $d+1$.
Theorem~\ref{thm:main} treats independent rational $E$-values.
The number-field result below concerns rational approximation to a
single real value. All constants take certified arithmetic data and
a positive tolerance as input. The algorithms prove termination;
the multiplicity and numerical endgame routines and the example
certificates have executable implementations.

\section{Effective irrationality measures for roots and algebraic arguments}
\label{sec:root-measures}

\subsection{A constant common to all real irrational roots}

In \cite[\S9.3]{CFR}, the estimate for a root of a monic polynomial
uses a bound on a compact interval and the distance to the other roots.
We compute a single rational constant from the coefficients. Factoring
certain polynomials over $\Q$ also improves the exponent when the
coefficients have a common rational polynomial factor in the sense below.

\begin{proposition}[Effective form of Proposition~3 of \cite{CFR}]
\label{prop:effective-roots}
Let $d\ge1$, let $E_0,\ldots,E_{d-1}$ be certified strict rational
$E$-data, and put
\[
 \chi(X)=X^d+\sum_{j<d}E_j(1)X^j,\qquad
 t=\dim_\Q\Span_\Q\{1,E_0(1),\ldots,E_{d-1}(1)\}.
\]
Given rational $\varepsilon>0$, one can compute $t$ and a rational
$c>0$ such that, simultaneously for every real irrational root
$\lambda$ of $\chi$, every $p\in\Z$ and every integer $q\ge1$,
\[
   |\lambda-p/q|\ge c\,q^{-dt-\varepsilon}.
\]
The algorithm requires only the coefficient data, including when
$\chi$ has repeated roots or rational roots.
\end{proposition}

\begin{proof}
Choose a basis $b_1=1,b_2,\ldots,b_t$ from the given values and compute
the rational coordinates of the rest as in
Lemma~\ref{lem:alg-rank-strata}, using \cite[Theorem~4(ii)]{FRalg}
and \cite[Theorem~2]{FRvalues}. Write
\[
  \chi=\sum_{i=1}^t b_i A_i(X),\quad A_i\in\Q[X],\qquad
  G=\gcd(A_1,\ldots,A_t)\ \text{monic},\qquad B_i=A_i/G .
\]
Here $A_1$ is monic of degree $d$ and the other $A_i$ have smaller
degree. Thus $R=\sum_i b_i B_i$ is monic of degree $m=d-\deg G$.
Since $\gcd(B_1,\ldots,B_t)=1$, at each rational $x$ at least one
$B_i(x)$ is nonzero. Their values are rational, so the independence of
the $b_i$ gives $R(x)\ne0$. This removes all exceptional rational
approximants in a single gcd calculation. The coefficients of $R$
span the same rational space as those of $\chi$: division by the
monic rational $G$ expresses each new coefficient as a rational
linear combination of the old ones, and multiplication by $G$ gives
the reverse inclusion. Thus the basis and its rank are reused.

First consider roots of $G$. Factor it over $\Q$, retain each distinct
irreducible factor of degree $h\ge2$ once, and clear denominators to
give a primitive $P=\sum_{j=0}^h a_j X^j\in\Z[X]$. Linear factors
contribute only rational roots. Choose an integer
$S\ge2+\max_{j<h}|a_j/a_h|$ and put
$L_P=\max(1,\sum_{j=1}^h j|a_j|S^{j-1})$.
For a real root $\lambda$ and $|x-\lambda|\le1$, Cauchy's root bound
gives $|x|,|\lambda|\le S$, so $|P(x)|\le L_P|x-\lambda|$. For
$x=p/q$, the integer $q^hP(p/q)$ is nonzero by irreducibility.
Consequently $|\lambda-p/q|\ge L_P^{-1}q^{-h}$; the same bound
holds when $|x-\lambda|>1$. This argument permits repeated factors
of $G$ without any loss in the exponent.

If $m>0$, choose an integer $U\ge1$ bounding the absolute values of
all coefficients of $R$. It is computable from the rational $B_i$
and upper bounds for $|b_i|$: for coefficient bound $C_i$ as in
Definition~\ref{def:certified-input}, one may use $C_i 3^{C_i}$.
Put $S=2+U$, $L_R=U\sum_{j=1}^m j S^{j-1}$. For every real root
of $R$, the same root and derivative bounds give
$|R(x)|\le L_R|x-\lambda|$ when $|x-\lambda|\le1$.
Take a positive common denominator $D_0$ of all coefficients of
the $B_i$ and set
\[
  V=\max\Bigl(1,\max_i\sum_{j=0}^m
                  |[X^j](D_0 B_i)|\,S^j\Bigr),\qquad
  s=t-1+\varepsilon/m .
\]
For $x=p/q$ in this interval, the entries
$v_i=D_0q^m B_i(p/q)$ are integers, have height at most $Vq^m$,
and form a nonzero vector. Compute $c_b$ for the basis tuple by
Theorem~\ref{thm:main} with tolerance $\varepsilon/m$; take $c_b=1$
if $t=1$. Then
\[
 D_0q^m L_R|\lambda-p/q|
 \ \ge\ \Big|\sum_i v_i b_i\Big|
 \ \ge\ c_b(Vq^m)^{-s}.
\]
Thus $c_R=\min(1,c_b/(D_0 L_R V^{\lceil s\rceil}))$ works for
every $p/q$ with exponent $mt+\varepsilon$, including points outside
the interval. If $m=0$, the monic $R$ is $1$ and this step is omitted.

Return the minimum of $1$, the constants $L_P^{-1}$, and $c_R$ when
present. The respective exponents are $h$ and $mt+\varepsilon$;
each is at most $dt+\varepsilon$. This proves the stated uniform
bound, also in the vacuous case where every root is rational. All
factorizations are of polynomials over $\Q$.
\end{proof}

For instance, if $\chi=(X-1)^2(X-\euler)$, the coordinate polynomials
in the basis $(1,\euler)$ have gcd $(X-1)^2$. The remaining factor
gives exponent $2+\varepsilon$ for $\euler$, compared with
$6+\varepsilon$ from $dt+\varepsilon$. When $\chi\in\Q[X]$ the
algorithm uses only rational factorization and derivative bounds.

\subsection{Certified descent from a number field}

Fix exact presentations and embeddings of a number field $K$ and a
nonzero algebraic number $\alpha$, and put $L=K(\alpha)$,
$\delta=[L:\Q]$. For a strict $E$-function
$F(z)=\sum_{k\ge0} a_k z^k/k!$ with $a_k\in K$, the certified input
consists of an annihilating differential equation over $K(z)$,
sufficient exact initial coefficients, and integers $C,D\ge1$ with the
following guarantees. For every embedding $\sigma:K\hookrightarrow\C$,
$|\sigma(a_k)|\le C^{k+1}$. For each $N\ge0$ some positive integer
$\Delta_N\le D^{N+1}$ makes $\Delta_Na_0,\ldots,\Delta_Na_N$
algebraic integers. These are the strict arithmetic conditions in
\cite[\S1]{FRalg} with supplied bounds. The integer $\Delta_N$ may
depend on $N$.

\begin{lemma}[Rational $E$-data for the characteristic polynomial]
\label{lem:number-field-packet}
From these inputs one can construct a monic polynomial
$\Xi(z,X)\in\Q[[z]][X]$ of degree $\delta$ in $X$, with certified
strict rational $E$-data for each coefficient, such that
\[
 \Xi(z,X)=\prod_{\sigma:L\hookrightarrow\C}
       \bigl(X-F^\sigma(\sigma(\alpha)z)\bigr).
\]
Here $F^\sigma$ is obtained by applying $\sigma$ to the Taylor
coefficients; the product counts embeddings with multiplicity even
when some functions agree.
\end{lemma}

\begin{proof}
Use the multiplication representation $M:L\longrightarrow
\operatorname{Mat}_\delta(\Q)$ from \cite[Remark~9.9(b)]{CFR}.
Choose an integral primitive element $\beta$ of $L$ and its power
basis $e_j=\beta^j$, $0\le j<\delta$. Such a generator can be
computed by enumerating rational linear combinations of field
generators until the powers span $L$, then clearing an integer
denominator. Put
\[
 U(z)=\sum_{k\ge0}M(a_k\alpha^k)\frac{z^k}{k!},\qquad
 W=(\sigma(e_j))_{\sigma,j}.
\]
The Vandermonde matrix $W$ is invertible and
$WM(x)W^{-1}=\operatorname{diag}(\sigma(x))_\sigma$ for $x\in L$.
Summing coefficientwise shows that $\Xi=\det(XI-U(z))$ gives the
displayed product.

Here are simultaneous arithmetic bounds for all entries of $U$.
Choose integers $A,H\ge1$ with $A\ge\max_\sigma|\sigma(\alpha)|$ and
$H\ge\|W^{-1}\|_\infty\|W\|_\infty$, using the maximum absolute
row-sum norm. The entries and inverses are algebraic, so rational
upper enclosures give such integers. Diagonalization gives
\[
   |M(a_k\alpha^k)_{ij}|\le H C^{k+1} A^k
                          \le (HCA)^{k+1}.
\]
Choose an integer $b\ge1$ with $b\alpha$ integral. Let
$J=|\det(\operatorname{Tr}_{L/\Q}(e_i e_j))_{i,j}|$, a positive
integer. If $x$ is integral, the coordinates of $x e_j$ in the
power basis have denominator dividing $J$. Indeed their trace
pairings with the $e_i$ are integers, and inversion of the trace
matrix gives the assertion. For $0\le k\le N$ the element
$\Delta_N b^N a_k\alpha^k$ is integral. Hence
$J\Delta_N b^N\le(JDb)^{N+1}$ clears the entries of every coefficient
matrix through $N$ in divided-power normalization. With a computed
integral basis one may set the lattice denominator factor to $1$
because multiplication by an algebraic integer preserves that basis's
integer lattice. Its embedding matrix gives the corresponding norm bound.
For $K=\Q$ the matrix coefficients are simply $a_k M(\alpha)^k$.
Taking $A_0\ge\max(1,\|M(\alpha)\|_\infty)$ integral and $b_0$
a common denominator of the entries of $M(\alpha)$ gives bounds
$CA_0$ and $Db_0$ directly. Indeed $\Delta_N b_0^N$ clears all
coefficients through $N$. This avoids computing embeddings in this case.

For holonomy, dilate the given equation to one for $F(\alpha z)$
by substituting $\alpha z$ and multiplying its $j$th derivative
coefficient by $\alpha^{-j}$. Form the associated companion system
over $L(z)$. Taking the coordinates of its series solution in the
fixed basis gives a rational system: replace each entry of the
connection matrix by its multiplication matrix over $\Q(z)$.
The basis is constant under differentiation. The same system applies
after multiplying the series solution by any $e_j$, so its coordinates
include the entries of every column of $U$. An annihilating scalar
equation for each entry follows by iterating its output row under
differentiation and solving a linear dependence over $\Q(z)$.
If the input is identically zero, its packet is given directly by
$\Xi=X^\delta$. Sums and products in the determinant use direct sums
and tensor products of the computed systems, with the product rule.
The elementary coefficient bounds of Section~\ref{sec:effectivity}
give simultaneous growth and denominator certificates for each
resulting polynomial coefficient. One can also use the symmetric-power
bounds in Appendix~\ref{sec:parameters} for the monomials.
To avoid expanding the determinant, compute the field-series powers
$F(\alpha z)^j$ successively for $1\le j\le\delta$ and take their
field traces coefficientwise. Diagonalization identifies these traces
with the power sums of the displayed conjugate series. Newton's identities
then recover the coefficients of $\Xi$ by finite rational sums and products.
Each field multiplication uses the fixed rational structure constants
of the basis, so the same closure rules certify these operations.

All Taylor coefficients required by these operations are obtained from
the original recurrence and field arithmetic. For a new scalar
equation, substitution of an ordinary Taylor series gives a recurrence
with polynomial coefficients in the index. Beyond the initial shifts
and the nonnegative integer zeros of its leading recurrence
coefficient it determines successive terms. Thus one computes how
many initial terms to supply even if zero is singular in a derived
presentation. The construction evaluates entire series and polynomial
identities, so it also applies when $\alpha$ is a singular point of
the given differential equation.
\end{proof}

\begin{corollary}[Effective forms of Corollaries~4 and 5 of \cite{CFR}]
\label{cor:effective-algebraic-point}
Assume $F(\alpha)$ is real and irrational, for the specified embedding.
Let $t$ be the dimension of the rational span of the coefficients
of $\Xi(1,X)$, including its leading $1$. For every rational
$\varepsilon>0$ one can compute $t$ and a rational $c>0$ for which
\[
 \left|F(\alpha)-\frac pq\right|
 \ge c q^{-\delta t-\varepsilon}
 \ge c q^{-\delta(\delta+1)-\varepsilon}
 \qquad(p\in\Z,\ q\ge1,\ q\in\Z).
\]
For $K=\Q$ and real $\alpha$ of degree $d$, $\delta=d$ and $t$ is
exactly the rank $n_1(F,\alpha)$ of \cite[Corollary~4]{CFR}.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:number-field-packet}, $F(\alpha)$ is a root of
$\Xi(1,X)$ and its coefficients are rational $E$-values with certified
inputs. Proposition~\ref{prop:effective-roots} applies and
$t\le\delta+1$. For $K=\Q$ the coefficients are the signed elementary
symmetric functions of the $F(\alpha_j)$ over the conjugates $\alpha_j$
of $\alpha$, by the product formula. Their rational span therefore has
the claimed dimension. Letting $\varepsilon$ vary gives the original
irrationality-exponent bounds. An earlier effective-in-principle
estimate for values over number fields, with an exponent depending
also on the differential-system size, is given in
\cite[Theorem~1 and the remarks following it]{FRvalues}.
\end{proof}

For an example involving complex embeddings and an argument with a
denominator, take $K=\Q(i)$, $\alpha=i\sqrt2/3$ and $F(z)=-iz/2$.
Then $[K(\alpha):\Q]=4$, $F(\alpha)=\sqrt2/6$ and
$\Xi(1,X)=(X^2-1/18)^2$. The rational-factor step retains only
$18X^2-1$. For $\lambda=\sqrt2/6$ and $|p/q-\lambda|\le1$,
$|p/q+\lambda|\le1+2\lambda<3/2$. The nonzero integer
$18p^2-q^2$ then gives $|\lambda-p/q|>1/(27q^2)$, also valid
outside this interval. The factorization recovers exponent two
despite the repeated eigenvalues in the degree-four representation.

\section{Exact examples and their audit boundaries}
\label{sec:examples}

The programs in \texttt{examples/} use integer and rational arithmetic.
Their finite searches verify exactly the stated finite ranges. They are
not implementations of the general algebraic selection algorithm.

\subsection{A closed three-function system}
For $(1,\euler,\euler^2)$ an elementary Hermite integral construction gives
\begin{equation}\label{eq:closed-example}
 |h_0+h_1\euler+h_2\euler^2|
 \ge\frac{1}{16019107872768}H^{-3}
 \quad(h\in\Z^3\setminus\{0\}).
\end{equation}
Here is the certificate behind the constant. Put
$\Omega(t)=t(t-1)(t-2)$ and
$p_{m,j}(t)=t^j\Omega(t)^m/m!$, $j=0,1,2$. The integers
$Q_{m,j}(a)=\sum_{r\ge0}p_{m,j}^{(r)}(a)$, $a=0,1,2$, form a nonsingular
matrix. Indeed,
\[
 \euler^{-a}Q_{m,j}(a)=\int_a^\infty \euler^{-t}p_{m,j}(t)\,dt.
\]
Consecutive column differences reduce its determinant to a triple
integral on $(0,1)\times(1,2)\times(2,\infty)$ whose integrand is a
nonzero constant-sign factor times the Vandermonde determinant. Also
\[
 |\euler^aQ_{m,j}(0)-Q_{m,j}(a)|\le\frac{64}{2^m m!},\quad a=1,2,
 \qquad |Q_{m,j}(0)|\le\frac{8(3m+2)!}{m!}.
\]
Choose the least $m\ge1$ with $2^m m!\ge256H$; then $m\ge4$. A nonzero
integer row pairing gives
$|h_0+h_1\euler+h_2\euler^2|\ge m!/[16(3m+2)!]$.
The resulting coefficient of $H^{-3}$ is bounded below by the minimum,
over $m\ge4$, of
\[
 c_m=\frac{m![2^{m-1}(m-1)!]^3}{16\,256^3(3m+2)!}.
\]
Its consecutive ratio is
$(2m)^3/[3(3m+4)(3m+5)]$, an increasing function crossing $1$ at $m=6$.
Thus $\min c_m=c_6=151875/20!=1/16019107872768$.
The program \texttt{effective\_e\_triple.py} contains the same proof and
checks its exact arithmetic. This example is a closed differential system;
it alone does not test the selected-value improvement.

\subsection{A genuine selected tuple}
Let $a=\euler+\euler^2$, $b=\euler^3$, and
$\Lambda(h)=h_0+h_1a+h_2b$. The functions $1,\euler^z+\euler^{2z},\euler^{3z}$ have
differential closure of rank $4$, whereas their three values are rationally
independent. The following bound is therefore below the full-system
dimension-minus-one exponent.

\begin{proposition}\label{prop:partial-example}
For every nonzero $h\in\Z^3$, with $H=\max_i|h_i|$,
\[
 |\Lambda(h)|\ge 2^{-2^{10000025}}H^{-5/2}.
\]
\end{proposition}

\begin{proof}
Use seventeen polynomials $A_j,C_j$ ($1\le j\le6$) and $B_j$
($1\le j\le5$), of degree less than $M$, in the factorial normalization
$p(z)=\sum_{\nu<M}\pi_\nu z^\nu/\nu!$. Set $B_0=B_6=0$ and
\[
 R_j=A_j+\euler^zB_j+\euler^{2z}B_{j-1}+\euler^{3z}C_j.
\]
Take $K=\lfloor8497M/3000\rfloor$. The $6K$ equations
$R_j^{(\ell)}(0)=0$ for $\ell<K$ have integer coefficients bounded by
$4^K$ in $17M$ unknowns. They admit a nonzero integer solution with
$|\pi_\nu|\le B=2^{40000M}$. Indeed,
$17M-6K\ge3M/500$ and
$2(17M)2^{6M}+1\le2^{12M}$; pigeonholing the box
$\{0,\ldots,B\}^{17M}$ gives two equal images.

Let $q$ be the dimension of the span of
$A_j\euler^{-jz}, B_j\euler^{-(j-1)z}, C_j\euler^{-(j-3)z}$, and $s$ that of
$\euler^{-jz}R_j$. At weight $w$, the output directions are the available
members of $\{u_w,u_{w+1}+u_{w+2},u_{w+3}\}$. Distinct exponential
weights are independent over $\C(z)$, and the displayed directions at
each weight are independent. Therefore $q$ is the sum of the dimensions
of the coefficient spaces at each weight, and $s$ is the dimension of
their sum. With highest-coordinate echelon pivots, each pivot of that
sum can occur at most three times. Equality $q=3s$ would force its least
pivot $j$ to occur both as $u_j$ and as
$\alpha u_{j-2}+u_{j-1}+u_j$, contradicting minimality after subtraction.
A missing boundary column already prevents equality. Hence $q\le3s-1$.
If $q<17$ and $s\le6$, this implies $q/s\le14/5$.

The Wronskian of $q$ independent component functions is $\euler^{cz}D(z)$,
where $D\ne0$ and $\deg D\le q(M-1)$. Replacing a basis by one whose
first $s$ members are independent normalized remainders gives
$\ord_0D\ge s(K-q+1)$. For $M\ge222000$ the resulting inequality
$sK\le q(M-1)+s(q-1)$ excludes $q/s\le14/5$. Thus $q=17$, $s=6$.
The order of this Wronskian at $1$ is at most its degree minus its order
at $0$. Differentiating through its first nonzero derivative at $1$
shows that the component jets span all seventeen coordinates through
order
\[
 T=17M-6K+289\le\frac{3}{500}M+295.
\]

Define
\[
 \beta_0=\sum_{j=1}^6A_j\euler^{j(1-z)},\quad
 \beta_1=\sum_{j=1}^5B_j\euler^{(j-1)(1-z)},\quad
 \beta_2=\sum_{j=1}^6C_j\euler^{(j-3)(1-z)}.
\]
Then $F=\sum_j \euler^{j(1-z)}R_j=\beta_0+a\beta_1+b\beta_2$.
With $d_M=(M-1)!$, the rows
$b_k=d_M(\beta_0^{(k)}(1),\beta_1^{(k)}(1),\beta_2^{(k)}(1))$
are integral and span $\Q^3$ for $0\le k\le T$.
For each polynomial, $|(\partial-w)^kp(1)|\le eB(1+|w|)^k$ and
$|w|\le6$. Consequently
\[
 \|b_k\|_\infty\le18Bd_M7^k.
\]
The normalized Taylor coefficients of $\euler^{-jz}R_j$ are bounded by
$4B7^\ell$ and vanish for $\ell<K$. If $L=K-k\ge13$, the factorial
tail is bounded by $8B7^K/L!$. Since $8\sum_{j=1}^6 \euler^j<2^{16}$,
\[
 |b_k\cdot(1,a,b)|\le2^{16}B7^K\frac{d_M}{(K-k)!}.
\]
For $M\ge222000$, $K-T\ge113M/40>\euler M$. Thus
\[
 \|b_k\|_\infty\le2^{40008M}M^M,\qquad
 |b_k\cdot(1,a,b)|\le2^{40025M}M^{-73M/40}.
\]
For $M\ge M_0=2^{10000000}$ and $X_M=M^M$ these imply
$A\le X_M^{201/200}$ and $E\le X_M^{-91/50}$.

Given $h\ne0$, two spanning rows complete it to a nonzero integer
determinant, so $1\le6(A^2|\Lambda(h)|+HAE)$. Choose the least
$M\ge M_0$ with $X_M^{163/200}\ge12H$. Then
$|\Lambda(h)|\ge(12X_M^{201/100})^{-1}$.
For $M>M_0$, the inequality $X_M\le X_{M-1}^{201/200}$ and minimality
give exponent $40401/16300<5/2$. For $M=M_0$ use the fixed lower bound.
The constant $c_0=(12X_{M_0}^{201/100})^{-1}$ covers both cases, since
it is smaller than $12^{-7/2}$. Finally
\[
 \log_2(c_0^{-1})=\log_2 12+20100000\cdot2^{10000000}
 <2^{10000025}.
\]
This proves the displayed dyadic weakening for every height.
\end{proof}

\paragraph{A small exact polynomial certificate.}
Take the first three $A$ coordinates to be
$(12z+32,3z+11,3z+5)$, the first two $B$ coordinates to be
$(27z-27,27z+27)$, the first three $C$ coordinates to be
$(3z-5,3z-11,12z-32)$, and all remaining coordinates zero.
The nonzero remainder orders are exactly $(5,7,5)$, with leading
coefficients $(9/10,3/140,9/10)$. The first three coefficient jets at $1$
are
\[
 \begin{pmatrix}66&54&-30\\-78&0&6\\118&0&2\end{pmatrix},
 \qquad\det=46656.
\]
This checks a finite instance of the construction, separately from the
large-parameter proof of Proposition~\ref{prop:partial-example}.

\paragraph{Exact finite-height certificate.}
The program \texttt{partial\_e\_triple\_finite\_scan.py} proves
$|\Lambda(h)|H^{5/2}>73/100$ for $1\le H\le1000$. Its unique scaled
minimizer up to sign is $(0,-2,1)$, with value approximately
$0.7305201139495450804$. It uses the rational enclosure
\[
 \sum_{k=0}^{35}\frac1{k!}<\euler<
 \sum_{k=0}^{35}\frac1{k!}+\frac1{35\cdot35!},
\]
and integer comparisons of $|\Lambda|^2H^5$.
There were $2002000$ certified nearest-integer decisions and no
ambiguous cases. For fixed $(h_1,h_2)$ every non-nearest $h_0$ gives
$|\Lambda|>1/2$; after separately checking height one, this covers the
entire box of $8012006000$ nonzero triples. The JSON output records exact
rational endpoints. The constant $73/100$ is not asserted beyond this
finite range.

\paragraph{Scope of the examples.}
Neither the closed-system example nor the selected exponential example
constitutes an implementation or formal verification of the general
selection algorithm. They check the stated arithmetic constructions.
The general effectivity theorem is established by the preceding
structural and algorithmic proofs.

\subsection{A stronger all-height selected-exponential certificate}
\label{subsec:optimized-selected-example}

The previous selected tuple also permits a direct improvement of its
all-height constant. This computation uses a larger explicit packet
and keeps its height, error, and determinant budgets separate. It does
not require running the general canonical-module algorithm.

\begin{proposition}\label{prop:optimized-partial-example}
Let $\Lambda(h)=h_0+h_1(\euler+\euler^2)+h_2\euler^3$ and
$H=\max_i|h_i|$. For every nonzero $h\in\Z^3$,
\begin{equation}\label{eq:optimized-partial-constant}
 |\Lambda(h)|\geq c_{15}H^{-5/2},\qquad
 c_{15}=2^{-(2+177492\cdot2^{86686})}
       >2^{-2^{86704}}.
\end{equation}
\end{proposition}

\begin{proof}
Take $A_j,C_j$ for $1\leq j\leq15$ and $B_j$ for $1\leq j\leq14$,
all of degree less than $M$, with $B_0=B_{15}=0$. There are $44M$
unknown coefficients in factorial normalization. Set
\[
 R_j=A_j+\euler^zB_j+\euler^{2z}B_{j-1}+\euler^{3z}C_j,\qquad
 K=\left\lfloor\frac{703M}{240}\right\rfloor,\qquad M\geq2^{36}.
\]
The $15K$ vanishing equations have nonnegative integer coefficients.
In the equation of derivative order $\ell<K$, their sum is at most
$1+2^\ell+3^\ell+4^\ell\leq4^{\ell+1}\leq4^K$.
This follows by summing the binomial coefficients of each factorially
normalized polynomial times its exponential; truncating the polynomial
can only decrease that sum. There is a nonzero integer solution with
\[
 |\pi_\nu|\leq\mathcal B_M
   =2^{\lceil8237M/4\rceil}.
\]
Indeed, put $U=44M$ and $N=15K$. Then
\[
 U-N\geq M/16,\qquad N\leq703M/16,
 \qquad \frac{N}{U-N}\leq703.
\]
At order $\ell$ each of the fifteen image coordinates takes at most
$\mathcal B_M 4^{\ell+1}+1\le(\mathcal B_M+1)4^{\ell+1}$ values.
Thus the full image has at most
$(\mathcal B_M+1)^N 2^{15K(K+1)}$ points. The box has
$(\mathcal B_M+1)^U$ points, and
\[
 \log_2\mathcal B_M\ge\frac{8237}{4}M
 >703\left(\frac{703}{240}M+1\right)
 \ge\frac{15K(K+1)}{U-N}.
\]
The strict inequality has margin $11M/240-703>0$ for $M\ge2^{20}$.
Subtracting two equal images gives the claimed
nonzero solution with coefficient magnitudes at most $\mathcal B_M$.

Let $q$ be the dimension of the component-function span and $s$ the
dimension of the normalized remainder span. The pivot argument
of Proposition~\ref{prop:partial-example} applies verbatim with
fifteen output coordinates, giving $q\leq3s-1$ and $s\leq15$.
If $q<44$, then $q/s\leq41/14$: for $s\leq14$ use
$3-1/s\leq41/14$, and for $s=15$ use $q\leq43$.
The coarse Wronskian bound would then give
\[
 K\leq\frac{41}{14}(M-1)+42,
\]
contradicting
$K>703M/240-1$ for $M\geq2^{20}$.
Thus $q=44$ and $s=15$.

The Wronskian is a nonzero exponential times a polynomial
$\mathcal D$ of degree at most $44(M-1)$. Choose its first fifteen
rows to be independent normalized remainders of order at least $K$.
The largest possible sum of their derivative indices is
$29+\cdots+43=540$, and all other entries are holomorphic at zero.
Therefore
\[
 \ord_0\mathcal D\geq15K-540.
\]
The exterior-derivative argument consequently spans all component
coordinates at one through order
\[
 T=44M-15K+539\leq M/16+554.
\]

Define $\beta_0,\beta_1,\beta_2$ as in the preceding example, with
the ranges extended to fifteen, fourteen, and fifteen terms.
Then $\beta_0+(\euler+\euler^2)\beta_1+\euler^3\beta_2
=\sum_{j=1}^{15}\euler^{j(1-z)}R_j$.
The integer rows
\[
 b_k=(M-1)!(\beta_0^{(k)}(1),\beta_1^{(k)}(1),\beta_2^{(k)}(1)),
 \qquad 0\leq k\leq T,
\]
span $\Q^3$. Projecting the full complex component jet span gives complex
rank three: the three coordinate groups are disjoint and nonempty, and
the fixed exponential factors in this projection are nonzero.
The displayed rows have rational entries, so their rational rank equals
their complex rank.
Their coefficient and remainder bounds are
\[
 \|b_k\|_\infty\leq45\mathcal B_M(M-1)!\,16^T,\qquad
 |b_k\cdot(1,\euler+\euler^2,\euler^3)|
 \leq2^{28}\mathcal B_M16^K\frac{(M-1)!}{(K-T)!}.
\]
For the second inequality, each normalized Taylor coefficient is
bounded by $4\mathcal B_M16^\ell$, the first $K$ vanish,
and the factorial tail is at most twice its first term when
$K-T\geq31$. Also
$8\sum_{j=1}^{15}\euler^j<4\cdot3^{16}<2^{28}$.

Since
\[
 K-T\geq\frac{43}{15}M-555
 \geq\left(\frac{43}{15}-\frac1{10^8}\right)M>\euler M,
\]
where $555/2^{36}<10^{-8}$ and $\euler<11/4$, the elementary
inequality $L!\geq(L/\euler)^L$ gives, with $X_M=M^M$,
\begin{equation}\label{eq:optimized-partial-form-bounds}
 \mathcal A_M\leq2^{2060M}M^M,\qquad
 \mathcal E_M\leq2^{2071M}
 M^{-(28/15-10^{-8})M}.
\end{equation}
For completeness, the height exponent uses
\[
 6+\lceil8237M/4\rceil+4T
 \leq\frac{4119}{2}M+2223\leq2060M,
\]
and the error exponent uses
\[
 28+\lceil8237M/4\rceil+4K
 \leq\frac{62129}{30}M+29\leq2071M.
\]
These two absorptions hold already for $M\geq2^{20}$.

Put
\[
 L_0=86686,\quad M_0=2^{L_0},\quad
 u=1+\frac{2060}{L_0},\quad
 w=\frac{28}{15}-\frac1{10^8}-\frac{2071}{L_0},\quad
 \omega=w-u,\quad \eta=\frac1{10^8}.
\]
Then \eqref{eq:optimized-partial-form-bounds} gives
$\mathcal A_M\leq X_M^u$ and $\mathcal E_M\leq X_M^{-w}$
for every $M\geq M_0$. Exact rational arithmetic yields
\[
 \omega=\frac{10649529869971}{13002900000000}>0,\qquad
 \Gamma=\frac{(1+\eta)2u}{\omega}
 =\frac{26623800266238}{10649529869971}<\frac52.
\]
The exact gap is
$5/2-\Gamma=48817379/21299059739942>0$.
For $M\geq3$,
\[
 \frac{M\log M-(M-1)\log(M-1)}{(M-1)\log(M-1)}
 \leq\frac{4}{M-1}.
\]
Indeed, the numerator is at most $\log M+1$, which is at most
$4\log(M-1)$ for $M\geq3$. Thus the successive-parameter estimate gives
$X_M\leq X_{M-1}^{1+\eta}$ for $M\geq1+4/\eta$;
this is smaller than $M_0$.

Choose the least $M\geq M_0$ with $X_M^\omega\geq8H$.
Two of the spanning rows complete $h$ to a nonzero integer
determinant. Its $2$ by $2$ cofactors give
\[
 1\leq2\mathcal A_M^2|\Lambda(h)|
          +4H\mathcal A_M\mathcal E_M,
 \qquad
 |\Lambda(h)|\geq\frac1{4X_M^{2u}}.
\]
If $M=M_0$, the last bound is $c_{15}$, since
$2uL_0=177492$. If $M>M_0$, minimality and the step estimate give
\[
 |\Lambda(h)|>
 \frac1{4(8H)^\Gamma}
 \geq\frac1{4\cdot8^{5/2}}H^{-5/2}
 >2^{-10}H^{-5/2}>c_{15}H^{-5/2}.
\]
Finally $177492+2<2^{18}$ implies
$2+177492\cdot2^{86686}<2^{86704}$, proving the displayed
dyadic weakening.
\end{proof}

The program \path{examples/partial_e_triple_optimized.py} verifies the
finite rational inequalities, all floor residues, and the exponent
comparison in this proof. It stores the all-height constant as an
exact expression. It does not construct the auxiliary polynomials
at the enormous starting parameter, and the finite-height scan is
not used to infer this all-height bound.

\subsection{Selected Bessel values}
\label{sec:bessel-example}

Consider the non-elementary selected tuple
\[
 \theta_{\rm Bes}=(1,J_0(1),J_0(2)),
 \qquad
 \Lambda_{\rm Bes}(h)=h_0+h_1J_0(1)+h_2J_0(2).
\]
Its differential closure has rank five. We give certified arithmetic
input, an elementary proof of functional linear independence, and a
separate exact finite-height test.

\begin{proposition}[Certified Bessel input and selected-value measure]
\label{prop:bessel-input}
Put $u(z)=J_0(z)$, $v(z)=J_0(2z)$, and
$f=(1,u,u',v,v')^{\mathsf t}$. These five functions have simultaneous
strict rational $E$-bounds $C=D=2$, are linearly independent over
$\C(z)$, and satisfy
\begin{equation}\label{eq:bessel-system}
 zf'=
 \begin{pmatrix}
 0&0&0&0&0\\
 0&0&z&0&0\\
 0&-z&-1&0&0\\
 0&0&0&0&z\\
 0&0&0&-4z&-1
 \end{pmatrix}f.
\end{equation}
Consequently their values at $1$ are linearly independent over
$\Qbar$, and the differential closure of $1,u,v$ has exact rank five.
For every rational $\varepsilon>0$, Theorem~\ref{thm:main} supplies an
algorithm returning a positive rational $c_{\rm Bes}(\varepsilon)$ with
\[
 |\Lambda_{\rm Bes}(h)|
 \ge c_{\rm Bes}(\varepsilon)H^{-2-\varepsilon},
 \qquad
 H=\max_i|h_i|,\quad h\in\Z^3\setminus\{0\}.
\]
No numerical output of this all-height algorithm is computed in this
subsection.
\end{proposition}
\begin{proof}
The defining series and differential equation are
\cite[\S10.2, Eqs.~10.2.1--2]{DLMFbessel}
\[
 J_0(z)=\sum_{m\ge0}\frac{(-1)^mz^{2m}}{4^m(m!)^2},
 \qquad
 J_0''(z)+z^{-1}J_0'(z)+J_0(z)=0.
\]
They prove \eqref{eq:bessel-system}. If
$u(z)=\sum_{n\ge0}a_nz^n/n!$, then
\[
 a_{2m}=(-1)^m4^{-m}\binom{2m}{m},
 \qquad a_{2m+1}=0.
\]
Thus $|a_n|\le1$ and the denominator of $a_n$ divides $2^n$.
The divided-power coefficient sequences of $f$ are
\[
 \mathbf1_{\{n=0\}},\quad a_n,\quad a_{n+1},
 \quad 2^na_n,\quad 2^{n+1}a_{n+1}.
\]
The last two sequences are integral. Through every index $N$, the
single integer $2^{N+1}$ clears all five sequences simultaneously, and
each coefficient of index $n$ has modulus at most $2^{n+1}$. This
proves the claimed certificate. The series, or their coefficient
recurrences with $u(0)=v(0)=1$ and $u'(0)=v'(0)=0$, specify the
functions exactly.

For functional independence it is convenient to use
$\vartheta=z\,d/dz$. Write $f_a(z)=J_0(az)$ for $a=1,2$ and
$(n)_{\underline{k}}=n(n-1)\cdots(n-k+1)$, with
$(n)_{\underline0}=1$. For $n\ge k$, dividing the coefficient of
$z^{2n}$ in $z^{2k}f_a$ by
$(-1)^na^{2n}/(4^n(n!)^2)$ gives the polynomial
\[
 p_{a,k}(n)=(-4/a^2)^k(n)_{\underline{k}}^2.
\]
For $z^{2k}\vartheta f_a$, it gives
$2(n-k)p_{a,k}(n)$. The respective degrees $2k$ and $2k+1$
are all distinct, with nonzero leading coefficients.

Suppose there is a rational-function relation among
$1,f_1,\vartheta f_1,f_2,\vartheta f_2$, and clear its denominators.
Split its polynomial coefficients into even and odd parts. In either
parity, beyond the degree of the coefficient of $1$, coefficient
comparison has the form
\[
 A(n)+4^nB(n)=0
 \qquad\hbox{for all sufficiently large integers }n,
\]
where $A,B\in\C[n]$ arise from the scale-one and scale-two blocks.
An exponential cannot equal a nonzero rational function of $n$ for
all large $n$, so $A=B=0$. Within either block, the distinct degrees
just displayed force all its polynomial coefficients to vanish.
The same calculation for the odd part uses coefficients of
$z^{2n+1}$ in $z^{2k+1}f_a$ and
$z^{2k+1}\vartheta f_a$. Finally the coefficient of $1$ is zero.
This proves independence. Replacing $\vartheta f_a$ by $f_a'$ is an
invertible change over $\C(z)$.

Writing \eqref{eq:bessel-system} as $f'=(S(z)/z)f$, the common
denominator of $S(z)/z$ is $z$, so $1$ is an ordinary nonzero
algebraic point. Beukers's linear specialization theorem
\cite[Corollary~1.4]{Beukers} proves independence of the five values
over $\Qbar$. The selected differential closure contains all five
functions and is contained in their span, proving its exact rank.
The last assertion is now Theorem~\ref{thm:main} applied to $u,v$.
\end{proof}

\begin{remark}[What this example tests]
The selected tuple has three coordinates in a rank-five differential
system. Applying the measure to all five values would give exponent
$4+\varepsilon$; the selected-value theorem gives $2+\varepsilon$.
This is a test of the selected dimension in a classical special-function
system. Near-optimal measures for these particular Bessel values also
follow from Zudilin's earlier theorem
\cite[Theorem~III]{Zudilin1996}, with one order parameter $\lambda=0$,
arguments $1,2$, and polynomial degree one. No new Bessel independence
or first sharp-measure claim is intended.
\end{remark}

\paragraph{Exact finite-height certificate.}
For a positive integer $B$, put
\[
 c_B=\min_{0<H(h)\le B}|\Lambda_{\rm Bes}(h)|H(h)^{5/2}.
\]
The program \texttt{bessel\_selected\_values.py} certifies
\[
 c_{10}=c_{100}=c_{1000}
 =1-J_0(1)-J_0(2)
 \approx0.0109115343007977804984550192474.
\]
In each box the scaled minimizer is uniquely $\pm(-1,1,1)$. In
particular, the following rational bound is certified for the full
stated range:
\begin{equation}\label{eq:bessel-finite-bound}
 |\Lambda_{\rm Bes}(h)|
 >\frac{10911}{10^6}H^{-5/2}
 \qquad(1\le H\le1000).
\end{equation}
The absolute minima, without the height factor, have different witnesses:
\[
\begin{array}{c|c|c}
B&\text{minimizer up to sign}&\min|\Lambda_{\rm Bes}|\\ \hline
10&(5,-8,5)&0.00212759675755407\ldots\\
100&(-60,67,39)&0.0000146141080499988\ldots\\
1000&(366,-684,703)&0.000000130639553448828\ldots
\end{array}
\]
The displayed decimals summarize exact rational intervals in the JSON
certificate.

For $x=1,2$, consecutive partial sums of
$\sum_{k\ge0}(-1)^k(x^2/4)^k/(k!)^2$ enclose $J_0(x)$:
the consecutive term ratio in absolute value is
$x^2/[4(k+1)^2]$, and the terms decrease to zero. The recorded run
uses last included indices $31$ and $38$, respectively, and rounds
outward to denominator $10^{70}$. These rational intervals certify
$J_0(1),J_0(2)>0$ and $J_0(1)+J_0(2)<1$.

Choose the sign so that $h_2>0$, or $h_2=0<h_1$, with pure integer
forms handled separately. For each pair $(h_1,h_2)$ the code certifies
the nearest integer $h_0$ by strict half-integer comparisons.
Positivity and the bound on the sum ensure
$|h_0|\le\max(|h_1|,|h_2|)$.
Every omitted non-nearest integer gives $|\Lambda_{\rm Bes}|>1/2$;
at height at least two its squared scaled value is greater than $8$.
All thirteen height-one sign classes are checked separately.
Thus $2002000$ nearest-integer decisions, with no ambiguities,
and $2002009$ distinct evaluated candidates cover all
$8012006000$ nonzero triples in the height-$1000$ box.

All comparisons use integers or fractions, with squared objective
$|\Lambda_{\rm Bes}|^2H^5$; exact integer square roots also supply
rational enclosures of the unsquared scaled value. Strict interval
separation proves the stated uniqueness. An independent check uses
direct factorial summation and enumerates all $9260$ nonzero triples
of height at most ten, recovering both different minimizing sign
classes and their uniqueness. Neither this finite scan nor
\eqref{eq:bessel-finite-bound} asserts the same numerical constant
beyond height $1000$.

\appendix
\section{Parameter dependence and gamma--zeta transfers}
\label{sec:parameters}

This appendix records dependence needed when a family of finite
$E$-values approximates other constants.  It strengthens the accounting
in the effectivity theorem and gives a fully specified test family.
An effective constant for each parameter and a useful asymptotic bound
for that constant are different conclusions.

\subsection{Uniform computation and quantitative dependence}
\label{subsec:parameter-uniformity}

Theorem~\ref{thm:main} gives one procedure for all valid certified inputs,
not a separate existence argument for each input.  Fix deterministic
versions of its algebraic algorithms, orders on the finite chart choices,
and a rule for selecting the first certified nonzero minor.  The output is
then a computable function of the full input description and the positive
rational $\varepsilon$.  The full description includes the differential
equations, initial values, selected coordinates, and the supplied
arithmetic bounds.  Different valid descriptions or certificates for the
same functions may give different output constants.

This uniform computable procedure is distinct from a proved asymptotic
upper bound for the size of its output in terms of a rescaling parameter
or input bit length.  No polynomial, exponential, or fixed iterated
exponential envelope of that kind is established here.  The general
procedure is not implemented in this repository; the executable examples
are the particular certificates described in Section~\ref{sec:examples}.

\subsection{Rescaling and elementary arithmetic operations}
\label{subsec:parameter-rescaling}

Let $F(z)=\sum_{m\geq0}a_mz^m/m!$ have certified bounds $C,D\geq1$.
Write a nonzero rational rescaling as $T=p/q$ in lowest terms, $q>0$, and
put $U_T=\max(1,\lceil|T|\rceil)$.  Then
\begin{equation}
\label{eq:parameter-rescaling-bounds}
 C_T=CU_T,\qquad D_T=Dq
\end{equation}
are valid bounds for $F(Tz)$.  Indeed its divided-power coefficients are
$T^ma_m$, and $q^m\operatorname{den}(a_0,\ldots,a_m)$ clears all
coefficients through index $m$.  Thus magnitude and denominator dependence
must be recorded separately, even when $|T|$ is small.

The differential system must also be transformed.  If $f'=A(z)f$, then
$f(Tz)'=TA(Tz)f(Tz)$.  In the desingularized notation,
\begin{equation}
\label{eq:parameter-system-rescaling}
 A(z)=z^{-i_0}S_0(z)
 \quad\Longrightarrow\quad
 S_{0,T}(z)=T^{1-i_0}S_0(Tz).
\end{equation}
The differential rank and polynomial matrix degree are unchanged by
nonzero dilation; the rational coefficient heights need not be.  If
$S_0(z)=\sum_a S_a z^a$, its new coefficient matrices are
$T^{a+1-i_0}S_a$.  A polynomial gauge expressing a selected function as
$\sum_\ell Q_\ell(z)f_\ell(z)$ likewise contributes the rational
coefficients $Q_\ell(T)$ at the new evaluation point.

For a scalar integer annihilating operator of order $r$, polynomial
coefficient degree at most $d$, and coefficient height $H_L$, the rescaled
operator can be chosen with the same order and degree bound and height
at most $H_L\max(|p|,q)^{r+d}$.  Indeed, in
$\sum_j p_j(pz/q)(q/p)^j\partial^j$, multiplication by $p^rq^d$
clears denominators; each coefficient acquires powers of $p,q$ whose
exponents sum to $r+d$.

Derivative order has its own contribution.  Direct coefficient comparison
gives the following safe bounds:
\begin{align}
 F^{(j)}(Tz)&:\quad C^{j+1}U_T,\quad D^{j+1}q,
 \label{eq:parameter-pre-derivative}\\
 \left(\frac{d}{dz}\right)^jF(Tz)&:\quad
 (CU_T)^{j+1},\quad(Dq)^{j+1}.
 \label{eq:parameter-post-derivative}
\end{align}
The distinction is the chain-rule factor $T^j$:
$(d/dz)^jF(Tz)=T^jF^{(j)}(Tz)$.

Polynomial multiplication can also be bounded explicitly.  If
$P\in\Q[z]$ has degree at most $L$, its coefficients have common
denominator $q_P$, and $S_P\geq1$ is an integer at least their sum of
absolute values, then
\begin{equation}
\label{eq:parameter-polynomial-multiplier}
 C_{PF}=S_P2^L C,\qquad D_{PF}=q_PD
\end{equation}
are valid.  Use
$[z^m/m!](PF)=\sum_j p_j(m)_ja_{m-j}$ and
$(m)_j\leq m^j\leq2^{Lm}$ for $m\geq1$; the constant coefficient is
immediate.  If the multiplier itself is rescaled, $P(Tz)$ has coefficient
sum at most $S_PU_T^L$ and common denominator dividing $q_Pq^L$.

For products, suppose a finite family has a simultaneous denominator
bound $D$ and a common growth bound $C$.  All its monomials of total
degree at most $L\geq1$ have simultaneous bounds
\begin{equation}
\label{eq:parameter-monomial-bounds}
 C_L=\max(C^L,LC,1),\qquad D_L=D^L.
\end{equation}
A product of $u\leq L$ factors has coefficient magnitude at most
$C^u(uC)^m$, by the multinomial formula; the common denominator is
cleared by the $L$th power of the original common denominator.  For
separately certified input functions, first combine their denominator
certificates, for example by their product.  Taking only the maximum of
individual denominator constants need not clear the whole family.

\subsection{Selected dimension, ambient rank, and auxiliary degree}
\label{subsec:parameter-dimensions}

Assume $n\geq1$ in the remainder of this section; for $n=0$ the output
is simply $c=1$.  The exponent $n+\varepsilon$ uses the $n+1$ selected independent values.
The rank $k$ of a containing differential system affects the auxiliary
construction and its constant, but does not replace $n$ in this exponent.
Similarly, in Corollary~\ref{cor:polynomial} the exponent is
$t-1+\varepsilon$, where $t$ is the rational dimension of the evaluated
monomial span.  Polynomial degree affects the number of monomials, their
arithmetic bounds \eqref{eq:parameter-monomial-bounds}, and the rational
coordinate transformations used to reduce to a basis.  Those rational
transformation matrices and their denominators must be retained in the
height calculation.  Explicitly, if the monomial values satisfy
$m_i=\sum_j r_{ji}v_j$ in the chosen independent basis, let $q_R$ clear
all $r_{ji}$ and put $K_R=\max(1,\max_j\sum_i|q_Rr_{ji}|)$.
A basis measure with exponent $\kappa=t-1+\varepsilon$ and constant $c$
then yields the rational constant $c/(q_RK_R^{\lceil\kappa\rceil})$
for the original polynomial coefficient height, whenever its value is
nonzero.  If a rank-$k$ closed system contains $1$ and the
selected functions, degree-at-most-$L$ products lie in its $L$th symmetric
power, of rank at most $\binom{k+L-1}{L}$.

There is a coarse uniform bound for the auxiliary degree search itself.
Let $v=nk$ be the number of adjoint variables and $0<\eta_H<1$ the Hilbert
ratio tolerance; in the final proof $\eta_H=\delta/n$.  Put
\begin{equation}
\label{eq:parameter-degree-cap}
 D_{\max}=\left\lceil\frac{8(v+1)^2}{\eta_H^2}\right\rceil.
\end{equation}
Some $2\leq D\leq D_{\max}$ satisfies
$\mathsf h(D-1)\geq(1-\eta_H)\mathsf h(D)$.  Otherwise, with $N=D_{\max}$,
$\mathsf h(N)>(1-\eta_H)^{-(N-1)}$, whereas $1\leq \mathsf h(j)\leq(j+1)^v$.
This is impossible because
\[
 \eta_H(N-1)\geq\eta_H N/2
 \geq\sqrt{2}(v+1)\sqrt N
 >v\sqrt{2N}\geq v\log(N+1).
\]
Here $-\log(1-\eta_H)\geq\eta_H$ and $\log x\leq\sqrt x$ suffice.
Thus fixed $n,k,\varepsilon$ give a rescaling-independent upper bound on
the searched degree and on the corresponding auxiliary ranks.  This does
not bound the heights of the quotient bases or the small nonzero minors.

\subsection{An exact dyadic encoding of the final constant}
\label{subsec:parameter-dyadic}

All the remaining dependence is passed through the integer $M_1$ in
\eqref{eq:explicit-M-one} and the $M_*$ of
Proposition~\ref{prop:effective-endgame}.  Use its notation
\[
 d=n+1,\qquad a=1-d\delta,\qquad b=(1+\delta)n,\qquad
 \gamma=\frac{(1+\eta)b}{a},
 \qquad U_0=2J_n,\quad U_1=2nJ_n.
\]
Here $\eta$ is the independent step margin in the endgame, and $J_n$
is its integer cofactor bound.  For an integer $u\geq1$, define
$\lambda_2(u)=\min\{j\geq0:2^j\geq u\}$; it is exactly the binary
bit length of $u-1$, with bit length zero for zero.  The integer
\begin{equation}
\label{eq:parameter-output-bits}
 \mathcal B(\mathcal I,\varepsilon)=
 \max\left\{
 \lambda_2(U_0)+\lceil M_*b\rceil\lambda_2(M_*),\quad
 \lambda_2(U_0)+\lceil\gamma\rceil\lambda_2(U_1)
 \right\}
\end{equation}
is a computable upper encoding of the inverse constant, where
$\mathcal I$ denotes the full certified input.  In fact
$2^{\mathcal B}\geq U_0 M_*^{\lceil M_*b\rceil}$ and
$2^{\mathcal B}\geq U_0 U_1^{\lceil\gamma\rceil}$, so
$2^{-\mathcal B}\leq c_{\mathrm{eff}}$.  Consequently the theorem holds
with $c=2^{-\mathcal B}$.  Formula~\eqref{eq:parameter-output-bits} uses
only exact integer operations and rational ceilings; no floating-point
logarithm is used to certify the constant.

\subsection{The dependency ledger still required for a family estimate}
\label{subsec:parameter-bottlenecks}

For a moving family, the following dependencies should remain visible:
\begin{enumerate}[leftmargin=*,label=\textup{(\arabic*)}]
\item The rescaled operator and arithmetic certificates depend on the
numerator and denominator of $T$, derivative orders, polynomial degrees,
and the heights of the selected rational combinations.
\item The degree cap \eqref{eq:parameter-degree-cap} depends on
$n,k,\varepsilon$.  Within it, the orbit and submodule charts require
right-factor bounds and exact elimination.  The computed quotient bases,
canonical module, and gauge matrices have their own coefficient heights.
\item Value-relation computations determine the rational equations of
the rank strata and the nonzero reduction minor.  Their finite output
degrees and coefficient heights are not estimated asymptotically here.
\item The certified lower bound $\ell_0\leq|\delta_0(1)|$ controls the disk
radius and the reciprocal factors in the analytic estimates.  Its
approximation search terminates for each input, but no uniform separation
rate in $T$ is supplied.  Adjacent norm bounds, the multiplicity constant,
and the order loss also depend on the computed system and bases.
\item Finally $\varepsilon$ enters $\delta$, the degree tolerance, $Q$,
the positive absorption margins $\sigma_H,\sigma_E$, and the independent
step margin $\eta$.  The threshold compares
$M^{\sigma_H}$ with $G_H$ and $M^{\sigma_E}$ with $G_E$ by exact rational
power inequalities.  Thus its effect is substantially more than the
explicit $H^{-\varepsilon}$ in the result.
\end{enumerate}

An explicit, uniformly certified rational family therefore gives a single
terminating procedure for $\mathcal B(T,\varepsilon)$.  Bounding the last
three items by a specified function of the numerator, denominator, or
size of $T$ would give an additional quantitative family theorem.  Such
an envelope is not inferred from uniform computability or from finite
scans at selected values of $T$.

\subsection{A parameterized polyexponential family}
\label{subsec:polyexponential-family}

For integers $s\geq1$ define
\[
 \mathcal E_s(z)=\sum_{n\geq1}\frac{z^n}{n!\,n^s},
 \qquad \mathcal E_0(z)=\euler^z-1.
\]
These definitions fix the normalization; in particular $\mathcal E_s(0)=0$.
Termwise differentiation of the absolutely convergent series gives
\begin{equation}\label{eq:polyexp-chain}
 z\mathcal E_s'(z)=\mathcal E_{s-1}(z)\qquad(s\geq1).
\end{equation}
Our selected tuple is
\[
 \theta(T)=\bigl(1,\mathcal E_3(-T),\mathcal E_5(-T)\bigr),\qquad T\in\Q\setminus\{0\}.
\]
Positive integer $T$ is the principal test family below.

\begin{lemma}[Certified arithmetic data]
\label{lem:polyexp-arithmetic}
Write $T=a/b$ in lowest terms, with $b>0$, and set
\[
 C_T=\max\{1,\lceil|T|\rceil\},\qquad D_T=1024b.
\]
The seven functions
\[
 1,\ \euler^{-Tz},\ \mathcal E_1(-Tz),\ldots,\mathcal E_5(-Tz)
\]
simultaneously have the certified coefficient bound $C_T$ and
common-denominator bound $D_T$ of Definition~\ref{def:certified-input}.
For $\mathcal E_s(-Tz)$ alone one may use $D_{T,s}=4^s b$.
\end{lemma}

\begin{proof}
The divided-power coefficients of $\mathcal E_s(-Tz)$ are zero at $n=0$ and
$(-T)^n/n^s$ at $n\geq1$.  Their magnitudes are at most $C_T^n$.
The exponential has coefficients $(-T)^n$, and the constant function
causes no additional denominator.

Put $L_N=\operatorname{lcm}(1,\ldots,N)$ and $L_0=1$.  We record an
elementary uniform bound.  If $N\geq2$ and $k=\lceil N/2\rceil$, then
\[
 L_N/L_k\ \text{divides}\ \binom{N}{\lfloor N/2\rfloor}
       \leq2^{N-1}.
\]
For the divisibility, each new prime power lies in $(k,N]$, and its prime
contributes a factor to the binomial coefficient by the factorial
valuation formula.  There is at most one new power for each prime.
The binomial bound follows by induction from Pascal's rule.  Induction
now gives $L_N\leq4^{N-1}$ for $N\geq1$: the required inequality is
$2(k-1)+N-1\leq2(N-1)$.  In particular $L_N\leq4^N$.
The common denominator through index $N$ of the entire seven-function
packet divides
\[
 b^N L_N^5\leq(1024b)^N.
\]
Replacing $5$ by $s$ proves the last assertion.
\end{proof}

The exact rational system is especially small.  Put
\[
Y_T=(1,\euler^{-Tz},\mathcal E_1(-Tz),\ldots,\mathcal E_5(-Tz))^{\mathsf t}.
\]
Then
\begin{equation}\label{eq:polyexp-seven-system}
 zY_T'=S_T(z)Y_T,\qquad
 S_T(z)=
 \begin{pmatrix}
 0&0&0&0&0&0&0\\
 0&-Tz&0&0&0&0&0\\
 -1&1&0&0&0&0&0\\
 0&0&1&0&0&0&0\\
 0&0&0&1&0&0&0\\
 0&0&0&0&1&0&0\\
 0&0&0&0&0&1&0
 \end{pmatrix}.
\end{equation}
Its only possible finite singularity is $0$, which is regular singular;
the residue is nilpotent and all its eigenvalues are zero.  If
$A=\max\{|a|,b\}$, the integer polynomial matrix $bS_T$ has degree at
most one and coefficient height at most $A$.  For positive integer $T$,
the packet therefore has rank $7$, coefficient bound $T$, denominator
bound $1024$, and polynomial-matrix height $T$.

\begin{lemma}[Functional and value independence]
\label{lem:polyexp-independence}
For every $T\ne0$, the seven functions in
\eqref{eq:polyexp-seven-system} are linearly independent over $\C(z)$.
For every nonzero algebraic $T$, the seven values
$1,\euler^{-T},\mathcal E_1(-T),\ldots,\mathcal E_5(-T)$ are linearly independent over $\Qbar$.
In particular, $\theta(T)$ is independent over both $\Q$ and $\Qbar$.
\end{lemma}

\begin{proof}
It suffices first to consider the unscaled functions.  Suppose
\[
 P_0(z)+P_e(z)\euler^z+\sum_{s=1}^5P_s(z)\mathcal E_s(z)=0,
 \qquad P_0,P_e,P_s\in\C[z].
\]
Write $P_s=\sum_k p_{s,k}z^k$, and similarly for $P_e$.
For every integer $n$ larger than all the polynomial degrees,
comparison of divided-power coefficients gives
\[
 \sum_{s=1}^5\sum_k p_{s,k}\frac{(n)_k}{(n-k)^s}
       +\sum_k p_{e,k}(n)_k=0,
 \qquad (X)_k=X(X-1)\cdots(X-k+1),\quad (X)_0=1.
\]
Thus the corresponding rational function of $X$ vanishes identically.
At $X=k$, its pole of highest order first forces $p_{5,k}=0$, since
$(k)_k=k!\ne0$.  Descending through the pole orders gives
$p_{s,k}=0$ for every $s,k$; terms with another index have no pole at
$X=k$.  The remaining falling-factorial polynomials are independent,
so $P_e=0$, and then $P_0=0$.  Clearing denominators proves independence
over $\C(z)$.  Nonzero linear rescaling preserves this independence.

The arithmetic lemma and the system show that the unscaled functions
are strict rational $E$-functions. The system is ordinary at the
nonzero algebraic point $-T$. Beukers's Corollary~1.4
\cite{Beukers} therefore transfers the functional linear independence
just proved to linear independence of the values over $\Qbar$.
\end{proof}

This system already has the singularity structure required by the main
construction, so no initial desingularization is needed.  On
$|z-1|\leq1/2$, its connection matrix has maximum row-sum norm at most
$\max(|T|,4)$.  A logarithmic Frobenius fundamental matrix at zero has no
negative powers, because the residue is nilpotent with all exponents
zero.  Thus $\mu=0$ is a permissible lower bound in the computation of
$c_2$, and $c_2=\operatorname{ord}_0\delta_0$ suffices for this family.
For $n=2,k=7$, \eqref{eq:parameter-degree-cap} specializes to
$D\leq\lceil7200/\delta^2\rceil$, independently of $T$.

The differential closure of the selected three functions has rank
exactly $7$.  Indeed, repeated application of $z\partial_z$ to
$\mathcal E_5(-Tz)$ produces $\mathcal E_4(-Tz),\ldots,\mathcal E_1(-Tz)$ and $\euler^{-Tz}-1$.
Together with $1$ these give every function in the independent packet.
This makes the family a selected-value test with a larger differential
closure, for every nonzero rational parameter.

\begin{corollary}[A uniform algorithm in the parameter]
\label{cor:polyexp-effective-family}
There is a single terminating algorithm which, on input
$T\in\Q\setminus\{0\}$ and rational $\varepsilon>0$, returns
$c(T,\varepsilon)\in\Q_{>0}$ such that
\[
 |h_0+h_1\mathcal E_3(-T)+h_2\mathcal E_5(-T)|
 \geq c(T,\varepsilon)\,H^{-2-\varepsilon},
 \qquad h\in\Z^3\setminus\{0\},\quad H=\max_i|h_i|.
\]
\end{corollary}
\begin{proof}
The displayed series, system, and arithmetic bounds give certified input
data effectively from the numerator and denominator of $T$.
Lemma~\ref{lem:polyexp-independence} verifies the independence hypothesis
for every such parameter.  Apply Theorem~\ref{thm:main} with $n=2$.
\end{proof}

The constant is allowed to depend on $T$; the uniform assertion concerns
the single algorithm.  A constant valid for all integers $1\leq T\leq B$
is obtained by taking the minimum of its finitely many outputs.  No
numerical value of $c(T,\varepsilon)$ is computed in this subsection.

\subsection{Sharper product bounds for a common parameter}
\label{subsec:parameter-bookkeeping}

For the parameterized packet sharper bookkeeping is available.  Every
monomial of degree at most $q\geq1$ in its seven functions simultaneously
has bounds
\[
 C_{T,q}=\max\{1,\lceil q|T|\rceil\},\qquad
 D_{T,q}=b\,4^{5q}.
\]
All terms of a divided-power convolution of total index $N$ carry the
same factor $(-T)^N$; their remaining denominator divides $L_N^{5q}$.
The multinomial theorem bounds their magnitudes by $(q|T|)^N$.
The vector of degree-$q$ monomials satisfies the $q$th symmetric-power
system of \eqref{eq:polyexp-seven-system}, of dimension $\binom{q+6}{6}$;
its differential span has rank at most this number.
In these monomial coordinates the polynomial matrix $bS_T^{[q]}$ has
degree at most one and coefficient height at most $q\max\{|a|,b\}$.
The constant coordinate allows monomials of lower degree to be included
by padding with factors of $1$.

\subsection{An exact incomplete-gamma identity}
\label{subsec:gamma-identity}

Use the normalization of $\mathcal E_r$ in
Subsection~\ref{subsec:polyexponential-family}, also with
$\mathcal E_0(z)=\euler^z-1$.
Write $\gamma_E$ for Euler's constant.  All logarithms of positive real
numbers in this section are real logarithms.

\begin{proposition}[Exact identity and signed tail]
\label{prop:gamma-exact}
For every $T>0$ and integer $r\geq0$,
\begin{align}
 \mathcal E_r(-T)&=-[u^r]\bigl(T^u\Gamma(1-u)\bigr)+R_r(T),
 \label{eq:gamma-exact}\\
 R_r(T)&=\frac{(-1)^r}{r!}
       \int_T^\infty \euler^{-t}\log(t/T)^r\,dt,
 &|R_r(T)|&\leq \euler^{-T}T^{-r}.
 \label{eq:gamma-tail}
\end{align}
In particular, $(-1)^rR_r(T)>0$.
\end{proposition}

\begin{proof}
For $|u|<1$, absolute convergence permits summation and integration:
\begin{align*}
 \sum_{r\geq0}\mathcal E_r(-T)u^r
 &=\sum_{n\geq1}\frac{(-T)^n}{n!}\frac{n}{n-u}
 =-T^u\int_0^T \euler^{-t}t^{-u}\,dt\\
 &=-T^u\Gamma(1-u)
       +\int_T^\infty \euler^{-t}(t/T)^{-u}\,dt.
\end{align*}
Extracting coefficients proves the identity.  With $t=T+s$, the inequality
$\log(1+s/T)\leq s/T$ gives
\[
 |R_r(T)|\leq\frac{\euler^{-T}}{r!T^r}
       \int_0^\infty \euler^{-s}s^r\,ds=\euler^{-T}T^{-r}.
\]
Positivity follows directly from the integral, including when $r=0$.
\end{proof}

The gamma expansion, equivalently \cite[Eq.~5.7.3]{DLMFgamma}, is
\[
 \log\Gamma(1-u)=\gamma_Eu+
       \sum_{k\geq2}\frac{\zeta(k)}{k}u^k\qquad(|u|<1).
\]
Set $L_T=\log T+\gamma_E$ and
$\mathcal A_r(T)=[u^r]T^u\Gamma(1-u)$.  Direct expansion gives
\begin{align}
 \mathcal A_3(T)
 &=\frac{L_T^3}{6}+\frac{\pi^2L_T}{12}
       +\frac{\zeta(3)}3,
 \label{eq:gamma-a3}\\
 \mathcal A_5(T)
 &=\frac{L_T^5}{120}+\frac{\pi^2L_T^3}{72}
       +\frac{\zeta(3)L_T^2}{6}+\frac{\pi^4L_T}{160}
       +\frac{\pi^2\zeta(3)}{36}+\frac{\zeta(5)}5.
 \label{eq:gamma-a5}
\end{align}
Thus $\mathcal E_3(-T)=-\mathcal A_3(T)+R_3(T)$ and
$\mathcal E_5(-T)=-\mathcal A_5(T)+R_5(T)$, with both tails negative.
The coefficient $\pi^4/160$ in \eqref{eq:gamma-a5} contains both
$\zeta(4)/4$ and $\zeta(2)^2/8$; omitting the second contribution changes
the formula.

\subsection{What a pointwise measure transfers}
\label{subsec:gamma-comparison}

Fix $\varepsilon>0$ and write $\kappa=2+\varepsilon$.  Suppose that, at
an admissible rational $T>0$, a positive constant $c(T)$ has been certified
such that every nonzero $h=(h_0,h_1,h_2)\in\mathbb Z^3$, of height
$H=\max(1,|h_0|,|h_1|,|h_2|)$, satisfies
\[
 |h_0+h_1\mathcal E_3(-T)+h_2\mathcal E_5(-T)|
       \geq c(T)H^{-\kappa}.
\]
In particular, this premise includes linear independence of that tuple.
The exact identity implies
\begin{align}
 |h_0-h_1\mathcal A_3(T)-h_2\mathcal A_5(T)|
 &\geq c(T)H^{-\kappa}-H\Delta_{\rm raw}(T),
 \label{eq:gamma-transfer-raw}\\
 \Delta_{\rm raw}(T)&=|R_3(T)|+|R_5(T)|
       \leq \euler^{-T}(T^{-3}+T^{-5}).\notag
\end{align}
The factor $H$ cannot be discarded: the maximum of
$|h_1R_3+h_2R_5|$ over $|h_1|,|h_2|\leq H$ is exactly
$H\Delta_{\rm raw}(T)$, attained when $h_1=h_2=H$.
Consequently the right-hand side of \eqref{eq:gamma-transfer-raw} is
positive exactly when
\[
 H^{3+\varepsilon}\Delta_{\rm raw}(T)<c(T).
\]
A directly checkable sufficient condition preserving half the lower bound
is
\begin{equation}
 2H^{3+\varepsilon}\euler^{-T}(T^{-3}+T^{-5})\leq c(T).
 \label{eq:gamma-half-comparison}
\end{equation}
These are comparisons for the displayed triangle-inequality estimate,
not necessary conditions for the target form itself to be nonzero.

The target in \eqref{eq:gamma-transfer-raw} is a form in
$1,\mathcal A_3(T),\mathcal A_5(T)$.  It retains powers of
$\gamma_E+\log T$, even zeta values, and products such as
$\pi^2\zeta(3)$.  It is not a form in $1,\zeta(3),\zeta(5)$ alone.
Differentiating in $\log T$, or applying a finite difference that kills
constants, deletes the pure terms $\zeta(3)/3$ and $\zeta(5)/5$ in the
respective formulas.  Choosing $T$ to prescribe its logarithm does not automatically
preserve the rational-argument hypothesis of the E-value theorem.

\subsection{Rational cumulants isolate the zeta values}
\label{subsec:gamma-cumulants}

Define the rational polynomial
\[
 K_r(X_1,\ldots,X_r)=[u^r]
       \log\left(1+\sum_{j=1}^rX_ju^j\right)
\]
and the rational-coefficient E-function
\[
 \mathcal Z_r(z)=rK_r(-\mathcal E_1(z),\ldots,-\mathcal E_r(z)).
\]
Here the logarithm is a formal power series: coefficient extraction gives
a finite polynomial, so no analytic logarithm of an E-function is taken.
The E-function assertion uses closure under sums and products.  In particular,
\begin{align*}
 K_3&=X_3-X_1X_2+X_1^3/3,\\
 K_5&=X_5-X_1X_4-X_2X_3+X_1^2X_3+X_1X_2^2
             -X_1^3X_2+X_1^5/5.
\end{align*}
For an integer $T\geq1$, the pair
$(\mathcal Z_3(-Tz),\mathcal Z_5(-Tz))$ has simultaneous arithmetic
certificates $C=\max(31,5T)$ and $D=1024$.
Indeed, written in the $\mathcal E_j$, the integer polynomials
$3K_3(-\mathcal E_1,\ldots)$ and $5K_5(-\mathcal E_1,\ldots)$ have
absolute coefficient sums $7$ and $31$.  Every monomial in the $r$th
polynomial has weighted degree $r$ when $\mathcal E_j$ has weight $j$.
Consequently its divided-power coefficients through index $m$ have
denominators dividing $\operatorname{lcm}(1,\ldots,m)^r$.
The multinomial formula bounds the coefficient at index $m$ by
$(2^r-1)(rT)^m$.  Using
$\operatorname{lcm}(1,\ldots,m)\leq4^m$ gives the stated common
certificates, including index zero.  These certificates make no assertion
about independence of the values.  A containing differential system is
provided by the fifth symmetric power of the seven-function packet,
with dimension $\binom{11}{5}=462$ before any functional relations are
removed.  Its rank and independence questions are separate from those
of the original seven-function system.
Since $\mathcal A_0(T)=1$, the gamma expansion gives, for $r\geq2$,
$rK_r(\mathcal A_1(T),\ldots,\mathcal A_r(T))=\zeta(r)$.
Thus the cumulants remove $\gamma_E+\log T$ and all lower-weight product
terms while retaining $\zeta(r)$.

\begin{proposition}[Explicit normalized tails]
\label{prop:gamma-cumulant-tail}
For $T\geq1$, put $B_T=\log T+5$.  For every integer $r\geq2$,
\[
 |\mathcal Z_r(-T)-\zeta(r)|
       \leq r^2(2B_T)^{r-1}\frac{\euler^{-T}}{T}.
\]
In particular the sum of the errors for $r=3,5$ is at most
\begin{equation}
 \Delta_{\rm norm}(T)=
       (36B_T^2+400B_T^4)\frac{\euler^{-T}}{T}.
 \label{eq:gamma-normalized-tail}
\end{equation}
\end{proposition}

\begin{proof}
The positive coefficients $a_j=[u^j]\Gamma(1-u)$ satisfy
$a_j\leq 2^j\Gamma(1/2)<2^{j+1}\leq4^j$ for $j\geq1$.
Multiplication by $\exp(u\log T)$ therefore gives
$0\leq\mathcal A_j(T)\leq(\log T+4)^j$.
By \eqref{eq:gamma-tail}, the segment joining
$(\mathcal A_j(T))_{j=1}^r$ to $(-\mathcal E_j(-T))_{j=1}^r$ has
coordinates bounded in absolute value by $B_T^j$.
On this segment,
\[
 \frac{\partial K_r}{\partial X_j}
 =[u^{r-j}]\left(1+\sum_{k=1}^rX_ku^k\right)^{-1},
 \qquad
 \left|\frac{\partial K_r}{\partial X_j}\right|
       \leq(2B_T)^{r-j}.
\]
Indeed, for degree $m\geq1$, the reciprocal expansion has
$2^{m-1}$ ordered compositions of $m$, each contributing at most $B_T^m$;
the degree-zero coefficient is $1$.
The polynomial mean-value identity and \eqref{eq:gamma-tail} now give
\[
 |\mathcal Z_r(-T)-\zeta(r)|
 \leq r\sum_{j=1}^r \euler^{-T}T^{-j}(2B_T)^{r-j}
 \leq r^2(2B_T)^{r-1}\euler^{-T}/T.
\]
\end{proof}

A measure for $(1,\mathcal E_3(-T),\mathcal E_5(-T))$ does not itself
give a measure for $(1,\mathcal Z_3(-T),\mathcal Z_5(-T))$.
The latter tuple requires its own independence certificate and constant
$c_{\rm norm}(T)$.  If these are available, the comparison
$2H^{3+\varepsilon}\Delta_{\rm norm}(T)\leq c_{\rm norm}(T)$ gives
\[
 |h_0+h_1\zeta(3)+h_2\zeta(5)|
       \geq\tfrac12c_{\rm norm}(T)H^{-2-\varepsilon}.
\]
No independence assertion for the normalized tuple is made here.

\subsection{The missing uniform estimate}
\label{subsec:gamma-uniformity}

For a family of these triangle-inequality arguments, with certified error
$\Delta(T)$ and constant $c(T)$, comparison is possible at every height
if and only if $c(T)/\Delta(T)$ is unbounded along the admissible parameters.
This statement concerns the uniform bounds just displayed, not all possible
methods of studying the limiting constants.  Computability of each positive
$c(T)$ does not imply this unboundedness.
Writing $b(T)=-\log c(T)$ and $\Delta(T)=\euler^{-T}f(T)$, the half-bound test is
\[
 T-b(T)-\log f(T)\geq(3+\varepsilon)\log H+\log2.
\]
For example, a bound $b(T)\leq aT+C\log(T+2)+C$, with known
$0\leq a<1$ and $C$, is sufficient for the error bounds above, while a
supplied bound $c(T)=\euler^{-T^2}$ does not pass this test for arbitrarily
large heights.  If all sufficiently large integers are admissible, the
former rate yields a normalized power-measure exponent arbitrarily larger
than $(2+\varepsilon+a)/(1-a)$, by taking $T$ proportional to $\log H$.
Pointwise effectiveness alone supplies no such rate.
Indeed, if a fixed nonzero integer relation of height $H_*$ held among
$1,\zeta(3),\zeta(5)$, any valid normalized-family constants would satisfy
$c_{\rm norm}(T)\leq H_*^{3+\varepsilon}\Delta_{\rm norm}(T)$.
Proving unboundedness of their ratio would therefore already exclude
every such relation; it is substantive additional arithmetic input.

\subsection{Exact finite tests of the moving family}
\label{subsec:parameter-finite-tests}

The program \texttt{polyexponential\_family.py} uses rational alternating
Taylor enclosures for $\mathcal E_1(-T),\ldots,\mathcal E_5(-T)$.
It evaluates the two cumulant polynomials by rational interval arithmetic
and checks both triples through height $100$.  Every sign class of height
one is checked; the remaining triples are covered by certified
nearest-integer decisions for $(h_1,h_2)$, as explained in the code.
Each test covers all $8{,}120{,}600$ nonzero triples in its box.

For $\theta=(1,a,b)$, let
$c_{100}(\theta)=\min_{0<H(h)\leq100}|h\cdot\theta|H(h)^{5/2}$.
The following are decimal summaries of certified intervals, not outputs
of the general all-height algorithm:
\begin{center}
\begin{tabular}{rcc}
\toprule
$T$ & $c_{100}(1,\mathcal E_3(-T),\mathcal E_5(-T))$
    & $c_{100}(1,\mathcal Z_3(-T),\mathcal Z_5(-T))$\\
\midrule
1  & $0.01497731990$ & $0.08059163988$\\
2  & $0.15165997772$ & $0.03334240659$\\
4  & $0.09322487820$ & $0.03598053563$\\
8  & $0.53061507783$ & $0.03701663165$\\
16 & $1$             & $0.03692783070$\\
32 & $1$             & $0.03692775514$\\
64 & $0.71230661005$ & $0.03692775514$\\
\bottomrule
\end{tabular}
\end{center}

For an exact tail comparison the code uses
$\euler^{-T}< (\sum_{j=0}^{12}1/j!)^{-T}$ and
$\log T\leq\lceil\log_2T\rceil$, with the latter ceiling computed by
integer bit length.  At $T=32$, the normalized absolute minimum is
greater than $2.73075326809\cdot10^{-5}$ and the error of every
height-at-most-$100$ form is less than $1.584445416\cdot10^{-7}$.
Their exact rational difference is greater than $27/10^6$.
Consequently this calculation proves the finite statement
\[
 |h_0+h_1\zeta(3)+h_2\zeta(5)|>\frac{27}{10^6}
 \qquad(0<H(h)\leq100).
\]
At $T=64$ the certified difference is greater than
$2.73075327545\cdot10^{-5}$.

The finite computations require no independence assumption for the
normalized tuple; they certify nonvanishing only in the stated boxes.
An independent check recomputed the cumulants by
$\mathcal Z_r=rA_r-\sum_{j<r}\mathcal Z_jA_{r-j}$ and enumerated all
$3374$ nonzero triples through height $7$, at $T=1,4,32$, obtaining the
same minima in all six raw and normalized cases.  No all-height
$c(T,\varepsilon)$, growth envelope, or new all-height statement about
the limiting zeta values is inferred from these tests.

\section*{Reproducibility and scope of the computations}
\addcontentsline{toc}{section}{Reproducibility and scope of the computations}

The mathematical effectivity statement is an algorithm on valid
certified inputs. The accompanying exact-arithmetic software implements
two of its stages: the map from a rational differential matrix to a
permissible multiplicity constant, and the numerical threshold and
determinant endgame from supplied certified fixed-module bounds.
The canonical-module selection and all upstream analytic-certificate
computations are not implemented as a complete pipeline.

The software includes separate verifiers and deterministic certificates.
The baseline multiplicity examples comprise thirteen systems; the
optimized suite comprises twenty-one. Four numerical threshold examples
are explicitly conditional on their supplied bounds. The exponential
examples have written all-height proofs and finite arithmetic checkers.
The Bessel and moving-family scans certify only their stated finite
height ranges. None of the scans is used to infer an all-height
nonvanishing statement.

The source, executable checks, and detailed dependency records are
maintained in the project repository
\href{https://github.com/long-mathematics/effective-e-function-measures}
{\texttt{long-mathematics/effective-e-function-measures}}.
A separate reproducibility archive contains the code and recorded
certificates. The \TeX{} submission archive contains the complete
manuscript source and does not require those programs to compile.
The mathematical proofs do not depend on access to a private service.

\section*{AI provenance and verification status}
\addcontentsline{toc}{section}{AI provenance and verification status}

This work is entirely AI-generated. OpenAI ChatGPT and Codex developed
the mathematical arguments, wrote the manuscript and software, and
checked the primary sources. Anthropic Claude and Google Gemini supplied
additional review comments during development. The contributor reports
that no part of the mathematical contribution has been checked and
understood by a human.

The release audit consists of separate AI-assisted reviews of the
structural and algebraic arguments, the local multiplicity estimates,
and the quantitative construction, together with exact program checks
and a review of the cited interfaces. These checks do not constitute
external peer review or proof-assistant verification. In particular, the
Lean formalization reported in \cite{CFR} does not verify the additional
selection, descent, or effectivity arguments proved here.

\end{document}